\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage{courier}
\usepackage[scaled=.90]{helvet}
\usepackage{microtype}
\usepackage[a4paper,textwidth=156mm,top=26mm,bottom=26mm,headheight=26pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage[table]{xcolor}
\usepackage{booktabs,array,enumitem,titlesec,fancyhdr,tabularx,needspace}
\definecolor{ink}{HTML}{172C40}
\definecolor{teal}{HTML}{07665E}
\definecolor{slate}{HTML}{425C70}
\definecolor{rulec}{HTML}{9EB3B6}
\usepackage[hypertexnames=false,colorlinks,linkcolor=teal,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Three-monomial equations with coprimality conditions},pdfauthor={Bogdan Grechuk and Eugene Go},pdfkeywords={Diophantine equations, coprimality, Pell equations, powerful numbers, effective abc},pdfsubject={Valuation monoids, mixed squares and a local-to-global theorem}}
\setlist{itemsep=3pt,topsep=5pt,parsep=1pt,leftmargin=1.62em}
\renewcommand\headrulewidth{.4pt}
\renewcommand\headrule{\hbox to\headwidth{\color{rulec}\leaders\hrule height\headrulewidth\hfill}}
\newcommand{\headtype}[1]{{\sffamily\fontsize{8.4}{10}\selectfont\color{slate}#1}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand\headrulewidth{0pt}}

\titleformat{\section}{\color{ink}\sffamily\bfseries\fontsize{15}{18}\selectfont}{\color{teal}\thesection}{.62em}{}
\titleformat{\subsection}{\color{teal}\sffamily\bfseries\fontsize{11.8}{14}\selectfont}{\thesubsection}{.64em}{}
\titlespacing*{\section}{0pt}{14pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt}{4pt}
\newtheoremstyle{result}{7pt}{5pt}{\itshape}{}{\color{ink}\sffamily\bfseries}{.}{.48em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\PP}{\mathbb P}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\HH}{\mathcal H}
\newcommand{\g}{\gcd}
\newtheorem{proposition}{Proposition}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Norm}{\operatorname{Nm}}

\newcommand{\parray}[1]{\renewcommand\arraystretch{#1}}

\newcommand{\rays}{d_1=(1,0),\ d_2=(0,1),\ d_3=(-1,-1)}
\newcommand{\nn}{\mathbb{N}_0}
\newcommand{\F}{\mathcal F}
\newcommand{\GLtwo}{\operatorname{GL}_2}
\newcommand{\lref}[1]{Lemma~\ref{#1}}
\newcommand{\sref}[1]{Section~\ref{#1}}

\newcommand{\NN}{\nn}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\C}{\mathbb C}

\newcommand{\Uc}{\mathcal U}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\disc}{\operatorname{disc}}

\newcommand{\Nm}{\operatorname{Nm}}
\newtheorem{corollary}{Corollary}
\newcommand{\Ic}{\mathcal I}
\newcommand{\Sc}{\mathcal S}
\newcommand{\Qbar}{\overline{\Q}}

\newcommand{\pageguide}[2]{\hyperref[#1]{#2}\dotfill\pageref{#1}\par}
\newcommand{\stage}[1]{\par\Needspace{5\baselineskip}\smallskip\noindent
  {\sffamily\bfseries\color{ink}#1}\par\nobreak\smallskip\noindent\ignorespaces}
\newtheorem{auxlemma}{Lemma}[section]

\AddToHook{cmd/subsection/before}{\Needspace{6\baselineskip}}
\numberwithin{equation}{section}
\title{Three-monomial equations with coprimality conditions}
\author{Bogdan Grechuk \and Eugene Go}
\date{23 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{opening}
  \noindent{\color{ink}\bfseries\fontsize{24}{28}\selectfont
  Three-monomial equations\\with coprimality conditions\par}
  \vspace{5pt}\noindent{\large\color{ink}\def\and{\enspace and\enspace}\@author\par}
  \vspace{8pt}}
\makeatother
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\maketitle

\begin{abstract}
For an equation with three monomials, we decide whether the set of integer solutions is empty and whether it is finite. We allow any finite list of coprimality
conditions on the original variables. We list the solutions in finite
cases and give explicit descriptions in infinite cases. The algorithm uses effective $abc$ in the hyperbolic case and the rank formula for elliptic curves in the pure elliptic case.
For mixed squares we prove a local-to-global theorem with simultaneous
approximation, using a construction of Pell units and smooth quadratic
values. Changing contact orders on covers gives an infinitude theorem
for pairwise coprime variables. Finally, sharper height estimates and
finite computations determine the full integer solution sets of all twelve
three-monomial equations left open in the first author's book.
\end{abstract}

\begingroup\small\setlength{\parindent}{0pt}
\par
\endgroup

\section{Introduction}\label{results}

\subsection{The problem and the main theorem}

Let $n$ be a positive integer. We write $\Z$ for the integers,
$\Z_{>0}$ for the positive integers and $\nn=\{0,1,2,\ldots\}$.
An exponent vector is a tuple
$\alpha=(\alpha_1,\ldots,\alpha_n)\in\nn^n$. Its $j$th entry
$\alpha_j$ specifies the exponent of the variable $x_j$. For
$x=(x_1,\ldots,x_n)\in\Z^n$ we write
\[
                  x^\alpha=\prod_{\substack{1\le j\le n\\ \alpha_j>0}}
                       x_j^{\alpha_j}.
\]
We omit factors of
exponent zero, so that the expression is defined even when some
coordinates vanish. The empty product is $1$.

A \emph{three-monomial equation} is an equation of the form
\begin{equation}\label{eq:main}
             a_1x^{\alpha_1}+a_2x^{\alpha_2}+a_3x^{\alpha_3}=0 ,
             \qquad x\in\Z^n ,
\end{equation}
where $a_1,a_2,a_3$ are integers. Here the subscripts on the three
vectors index the terms. We write $\alpha_i=(\alpha_{i1},\ldots,\alpha_{in})$,
so that $\alpha_{ij}$ is the exponent of $x_j$ in term $i$.
A variable may occur in several terms, and the zero exponent vector
gives a constant term.

We also allow coprimality requirements on the original coordinates.
Given a finite list $\Ic$ of nonempty subsets of $\{1,\ldots,n\}$,
we impose
\begin{equation}\label{eq:gcd}
                  \gcd(|x_j|:j\in I)=1\qquad(I\in\Ic).
\end{equation}
We use the convention that $\gcd(0,\ldots,0)=0$. Thus a requirement
fails if all coordinates indexed by $I$ vanish. The empty list imposes
no restrictions. Taking just the full index set gives the primitive
solutions, and taking all pairs gives the pairwise coprime solutions.
We may also divide the variables into blocks and require coprimality
only between variables in different blocks.

\begin{theorem}\label{main}
There is an algorithm which takes as input the coefficients and
exponent vectors in \eqref{eq:main} and a list $\Ic$ as in
\eqref{eq:gcd}. One may also prescribe the signs of any coordinates
and require specified coordinates to vanish. For the resulting set
$\Sc$ of integer solutions the algorithm
\begin{enumerate}[label=\textup{(\roman*)}]
\item decides whether $\Sc$ is empty and whether it is finite,
\item lists every element of $\Sc$ if $\Sc$ is finite, and
\item describes $\Sc$ by finitely many explicit families if $\Sc$ is infinite.
\end{enumerate}
In \textup{(iii)} the families have effective parameter tests and finite
fibres, as specified in Section~\ref{shape}. In particular, a Pell family
may be indexed by an unbounded pair of coprime positive squarefree
integers $(a,b)$. For each pair a terminating calculation gives a finite
list of orbit representatives or individual solutions.
\end{theorem}

The distinction between deciding existence and describing all
solutions is important. For example, one could list the solutions
by going through all integer tuples in order of increasing size.
Such a search would never tell us that the equation has no solution,
or that we have just found the last one. Our algorithm makes both
decisions before it uses any unbounded family to describe the answer.

The families in Theorem~\ref{main} have a specific form. In the
case of three nonzero terms we first describe rational numbers
which encode their ratios. Depending on the equation, we obtain them from products of
powers, from Pell equations, from rational parametrizations of conics,
or from the group of rational points on an elliptic curve.
A final monomial substitution recovers the original coordinates.
If only two terms survive, we can go straight to this last step.
The parameter restrictions are effective, and any particular solution
is represented only finitely many times. Section~\ref{shape} states
precisely what the descriptions allow.

Grechuk, Grechuk and Wilcox \cite[Theorem~3.3]{GGW} reduced the
unrestricted problem to primitive solutions of finitely many equations
whose monomials use disjoint sets of variables. To impose
\eqref{eq:gcd} we need to remember which variables account for a
prime factor of a monomial. For instance, the solution
$(w,u,v)=(4,2,1)$ of
\[
                           w^2-u^3v^2=8
\]
is primitive, although $\gcd(w,uv)=2$. The method of
Section~\ref{ratios} keeps this information throughout the reduction.

\subsection{Why mixed squares arise}

The last example also illustrates a difficulty that survives even
when the terms have no variables in common. Suppose that we seek
positive integers $w,u,v$ with
\[
                            w^2-u^3v^2=C
\]
for a given nonzero integer $C$. Fixing $u$ gives a familiar problem.
Indeed, with $q=uv$ we have $w^2-uq^2=C$ and the extra divisibility
condition $u\mid q$. For nonsquare $u$ this is a Pell equation
with a congruence condition.

How many such Pell equations would we have to try? If all of
them were insoluble, trying one value of $u$ after another would
never tell us when to stop. The difficulty is that we have no
a priori bound on the squarefree part of $u$.

Two positive integers are in the same \emph{square class} if
their quotient is the square of a rational number. Each class
has a unique squarefree representative, obtained by retaining
one copy of each prime of odd order. In our example, $u^3v^2$
and $u$ belong to the same class, so choosing the squarefree
part of $u$ amounts to choosing the square class of the second
term.

The same difficulty arises if both terms are squares multiplied
by odd powers. We call these products \emph{mixed squares}.
Theorem~\ref{mixed} reduces the choice of the two square classes
to finitely many local tests. When the tests succeed, one choice
of the two classes suffices to produce infinitely many solutions.

We denote the rational, real and complex numbers by $\Q,\R$
and $\C$, respectively. For a ring $R$ we write $R^\times$ for
its group of units. For a prime $p$ we write $\Q_p$ for the field of $p$-adic numbers,
$\Z_p$ for its ring of integers and $\Z_p^\times$ for the units
in that ring. By a local solution at $p$ we mean a solution in
$\Z_p$, allowing zero coordinates.

\begin{theorem}[Mixed squares]\label{mixed}
Let $A$ and $B$ be positive integers and $C$ a nonzero integer.
Let $r$ be an odd integer at least three, and let $s$ be either
zero or an odd integer at least three.
Consider
\begin{equation}\label{eq:mixed}
  BY^2V^s-AX^2U^r=C,
\end{equation}
where $V=1$ if $s=0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \eqref{eq:mixed} has a solution $(X,Y,U,V)\in\Zp^4$ for every prime $p$, then it has
infinitely many solutions in positive integers, all with the same $U$ and $V$.
\item If for every prime $p$ it has a solution in $\Zp^4$ in which at least one of $XU,YV$ is a unit, then it has infinitely many
positive integer solutions with $\gcd(XU,YV)=1$ and fixed $U,V$.
\item Both local conditions hold at every prime $p\nmid ABC$, and at the primes dividing
$ABC$ they are decided by a finite computation.
\end{enumerate}
In \textup{(a)} and \textup{(b)}, fix local solutions satisfying the respective hypothesis
at any finite set of primes and a precision $p^{n_p}$ at each of them. One may require
$(X^2U^r,Y^2V^s)$ to agree with the corresponding local pair modulo $p^{n_p}$ at every
specified prime. The common values of $U$ and $V$ may be chosen squarefree.
\end{theorem}

The approximation assertion concerns the two monomial values.
For example, it allows a prescribed congruence for $X^2U^r$ even
though the construction must choose a single global squarefree $U$.
The proof will explain why it is useful to have this freedom.

Recall that a positive integer is \emph{powerful} if every prime
dividing it occurs with exponent at least two. Every integer
$e\ge2$ is a sum of a nonnegative multiple of two and a nonnegative
multiple of three. Consequently the powerful numbers are exactly the
integers $u^3v^2$ with $u,v>0$. Taking $A=B=1$, $r=3$ and $s=0$
in Theorem~\ref{mixed}(b) recovers the representation of every
nonzero integer as the difference of a square and a coprime
powerful number in infinitely many ways \cite{McD,VE}.
Indeed, at a prime dividing $C$ we may take $Y=1$. Then $1-C$
is a unit and, like every unit $a$, has the representation
$a=(a^{-1})^2a^3$. Part~(c) takes care of all other primes.
For related results on powerful values of quadratic polynomials
see \cite{DKDL}.

\subsection{When the variables are pairwise coprime}

To see how pairwise coprimality affects the possible prime orders,
consider a term $x^a u^b$ with positive exponents $a,b$ and
$\gcd(x,u)=1$. A prime dividing this term divides exactly one of
$x$ and $u$, so its order in the product is a multiple of $a$ or
of $b$. The smallest possible positive order is therefore
$\min(a,b)$, while the greatest common divisor of all possible
positive orders is $\gcd(a,b)$.
These two numbers play quite different roles. The first helps
determine which curve to use. The second tells us how far we can
change orders on that curve. The following consequence of the
proof of Theorem~\ref{main} makes this distinction precise.

\begin{corollary}[Pairwise coprime variables]\label{coprime}
Let $T_1,T_2,T_3$ be monomials with coefficient one in three
pairwise disjoint nonempty blocks of variables, each variable
occurring with positive exponent. Denote by $m_i$ the least
exponent in $T_i$ and by $g_i$ the greatest common divisor of
its exponents. Suppose that
\[
                \frac1{m_1}+\frac1{m_2}+\frac1{m_3}\ge1
              \qquad\text{and}\qquad
                g_i=1\ \text{for some }i.
\]
Then $T_1+T_2=T_3$ has infinitely many solutions in pairwise
coprime positive integers.
\end{corollary}

For example, in the equation $x^3u^4+y^3=z^3$ we have
$m_1=m_2=m_3=3$ and $g_1=\gcd(3,4)=1$. Corollary~\ref{coprime}
therefore gives infinitely many solutions in pairwise coprime
positive integers. In Section~\ref{examples} we show that there
are infinitely many such solutions even when we fix $u=7$.

\subsection{Arithmetic ingredients and applications}

Two results announced in December 2026 enter the proof of
Theorem~\ref{main}. We give the precise forms used here.
Sutherland \cite{SuthABC,SuthBSD} reports successful Lean kernel
and statement comparison checks for both formal theorems.
We spell out how their statements give the arithmetic inputs we need.

\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.2em]
\item \textbf{Effective $abc$ \cite{ABC,SuthABC}.}
For positive coprime $a,b$ with $a+b=c$ we use
$c\le K_0\,\rad(abc)^{83/82}$, where $\rad$ denotes the product of
the distinct prime factors. In \texttt{explicit\_abc\_bound} take
$\delta=1/82$. The definition of the cutoff gives
\[
 W=2^{5\,376\,000},\qquad D_*=2^{W^{50}},\qquad
 H_*=2^{D_*^3},\qquad K_0=3^{H_*}.
\]
Indeed $\delta/(1+2\delta)=1/84$. This supplies an explicit integer
for the termination argument. The searches for the twelve examples
do not use this enormous number.
\item \textbf{Rank equality \cite{BSD,SuthBSD}.}
For an elliptic curve $E$ over $\Q$, let $L(E,s)$ be its
$L$-function. We use the equality
\[
                    \rank E(\Q)=\ord_{s=1}L(E,s)
\]
between the rank of the group of rational points and the order
of vanishing of the $L$-function at $s=1$. The formal statement
\texttt{weakBSD} gives the order of a meromorphic continuation and
the $\Z$-rank of the group of points. To identify the continuation,
put $T=p^{-s}$. On a minimal model the reciprocal Euler factor at a
prime of good reduction is $1-a_pT+pT^2$, with
$a_p=p+1-\#\widetilde E(\mathbb F_p)$, where $\widetilde E$ denotes the
reduced curve. At split multiplicative, nonsplit multiplicative and
additive primes the respective factors are $1-T$, $1+T$ and $1$.
These are the factors in the formal definition \cite{SuthBSD}.
By modularity \cite{BCDT} they agree, including at bad primes, with
those of the associated weight-two newform. The two functions thus agree
for $\Re s>3/2$, and uniqueness of continuation identifies their
orders at $1$. We need the equality
only for curves $Y^2=X^3+cX$ or $Y^2=X^3+c$, $c\in\Q^\times$.
\end{enumerate}
The role of the two results is different. In Section~\ref{decisions},
effective $abc$ turns a restriction on prime exponents into a
finite search. In Section~\ref{pureell}, the rank formula supplies the upper
bound which tells us when a search for independent rational points
has found enough of them. The mixed-square theorem needs neither result. Its analytic
ingredient is a statement about smooth values of a quadratic
polynomial along arithmetic progressions. Section~\ref{avoidance}
explains why uniformity in the progression matters, and
Appendix~\ref{app:smooth} supplies a proof.

\Needspace{9\baselineskip}
There is also a practical question. Can one carry out the finite
searches for particular equations? The constant $K_0$ above gives
a stopping rule of little numerical use. In Section~\ref{sec:twelve}
we turn to the small equations studied in \cite{GrechukBook}
and listed in \cite[Tables~9, 11 and~12]{GrechukList}.
Several apparently different equations there ask how close a
powerful number can be to a cube or a fourth power. We use a
spectral height inequality \cite{Spectral} to obtain much smaller
bounds. The twelve complete solution sets are collected in
Table~\ref{tab:twelve} on page~\pageref{tab:twelve}.
The \href{https://github.com/II-eugene-II/three-monomial-equations/blob/aa94b6239a482f5b8878b8417973b2cacc4a02b8/Three-Monomial-Equations-Supplement-v1.0.zip}{computational supplement}~\cite{GrechukGoComputations}
contains the programs and records of the finite searches used in
the proofs of Theorems~\ref{thm:gaps} and~\ref{thm:twelve}.

\Needspace{18\baselineskip}
\stage{Guide to the proof}
The common reduction occupies Section~\ref{ratios}. After the
classification on page~\pageref{classification}, the reader can go
directly to the relevant case. Sections~\ref{three} and~\ref{ell}
belong together, as each proves one part of the same lemma.

\begingroup\small\setlength{\parindent}{0pt}
\pageguide{ratios}{From the original variables to one rational number}
\pageguide{decisions}{Finite searches and a free order of contact}
\pageguide{mixpart}{Mixed squares and the construction of a Pell unit}
\pageguide{three}{Changing orders on spherical covers}
\pageguide{ell}{Elliptic curves and the completion of the algorithm}
\pageguide{examples}{Pairwise coprimality and the example with $u=7$}
\pageguide{sec:twelve}{Small gaps and the twelve equations}
\pageguide{app:smooth}{Appendix A. Smooth quadratic values}
\pageguide{app:searches}{Appendix B. Explicit heights and finite searches}
\endgroup

\par\ifdim\pagetotal>.64\textheight\clearpage\else\Needspace{15\baselineskip}\bigskip\fi

\section{From integer solutions to rational ratios}\label{ratios}

Consider the equation
\[
                         x^2+xy=6y^2
\]
in positive integers. Factoring the difference of the two sides
gives $(x-2y)(x+3y)=0$, so the solutions are $(x,y)=(2s,s)$ for
$s\ge1$. At every solution the three terms have magnitudes in
the ratio $4:2:6=2:1:3$. Thus the single fraction $2/3$ records
the first term as a proportion of the third, and $1-2/3$ records
the second. Requiring $\gcd(x,y)=1$ leaves the same fraction, but
only one solution above it.

This example suggests two separate questions. Which rational
numbers can arise as ratios of terms? For a given ratio, which
tuples of integers give rise to it? We call such a tuple a
\emph{lift} of the ratio. We shall solve the lifting problem here,
including the question of whether a given ratio has infinitely
many lifts. Most of the rest of the paper is devoted to finding
the ratios themselves.

\subsection{Signs, zeros and the support of a prime}

We begin by choosing for each variable one of the three possibilities
zero, positive or negative. There are at most $3^n$ such patterns.
Substitute the zeros, absorb the signs into the coefficients and
combine terms with the same exponent vector. Delete each zero
coordinate from the sets $I$ in \eqref{eq:gcd}. If some $I$ becomes
empty, the pattern is impossible. If no variables remain, evaluate
the equation directly.

For the rest of this section we work with one of the remaining
patterns. We renumber the nonzero coordinates, write $n$ for their
number and use $x_j$ for their positive magnitudes. A variable
which has disappeared from the equation must still be kept, since
it may occur in a coprimality condition or may itself account for
infinitely many solutions.

For a prime $p$ and $a\in\Q^\times$, let $v_p(a)$ be the exponent
of $p$ in $a$, normalized by $v_p(p)=1$. Put $v_p(0)=+\infty$.
The vector
\[
                 z_p=(v_p(x_1),\ldots,v_p(x_n))\in\nn^n
\]
records exactly which variables $p$ divides, and to what order.
Its support is the set of indices of its positive entries.
Condition \eqref{eq:gcd} fails precisely when, for some $p$, this
support contains one of the prescribed sets $I$.

Call a set $J\subseteq\{1,\ldots,n\}$ \emph{allowed} if it contains
no such $I$. Define
\[
 F_J=\{z\in\nn^n:z_j=0\text{ for }j\notin J\},\qquad
 \F=\bigcup_{J\ {\rm allowed}}F_J.
\]
We call $F_J$ a face because its entries outside $J$ are fixed at
zero and all other entries are free. The coprimality conditions
are now equivalent to $z_p\in\F$ for every $p$. In the pairwise
coprime case these faces are just the coordinate axes and the
origin. For ordinary primitivity every proper subset of the
coordinates is allowed.

\subsection{How one rational number records three terms}

Suppose that three terms survive. If all three have the same sign,
their sum cannot vanish, so we discard this case. We may therefore
assume that both signs occur.
Write their coefficients as $\eta_i c_i$, with $\eta_i\in\{-1,1\}$
and $c_i>0$. Divide the three positive magnitudes $c_ix^{\alpha_i}$
by their common greatest common divisor, and denote the quotients
by $T_1,T_2,T_3$. Then
\[
                   \eta_1 T_1+\eta_2 T_2+\eta_3 T_3=0.
\]
Any prime dividing two of the $T_i$ would divide the third as well.
Hence the three quotients are pairwise coprime. This is where the
assumption of three terms is especially useful.

Set
\[
       t=-\frac{\eta_1T_1}{\eta_3T_3},\qquad
       1-t=-\frac{\eta_2T_2}{\eta_3T_3}.
\]
The signs determine an interval $I$ for $t$. The following table
also records which term is the sum of the other two in absolute
value.
\[
\begin{array}{c|cc|c}
 I &\sgn(t)&\sgn(1-t)&\text{largest magnitude}\\ \hline
 (-\infty,0)&-&+&T_2\\
 (0,1)&+&+&T_3\\
 (1,\infty)&+&-&T_1
\end{array}
\]
Conversely, if $t=u/v\in I$ is in lowest terms with $v>0$, then
\[
                  (T_1,T_2,T_3)=(|u|,|v-u|,v).
\]
We have therefore lost only the common factor by recording $t$.

Consider a prime $p$ dividing $T_1$. Then $t$ has positive valuation
$h=v_p(T_1)$, while $1-t$ is a unit. We say that $t$ has
\emph{contact of order $h$ with $0$ at $p$}. We use similar language
at $1$ and $\infty$, taking $t-1$ and $1/t$ as the corresponding
local coordinates. We call $0,1,\infty$ the three \emph{marked
points}, in that order. The four possibilities are
\[
\begin{array}{c|c|c}
 \text{divisibility}&(v_p(t),v_p(1-t))&\text{point of contact}\\ \hline
 p^h\parallel T_1&(h,0)&0\\
 p^h\parallel T_2&(0,h)&1\\
 p^h\parallel T_3&(-h,-h)&\infty\\
 p\nmid T_1T_2T_3&(0,0)&\text{none}.
\end{array}
\]
Here $p^h\parallel T_i$ means that $v_p(T_i)=h>0$.
Thus the valuation pair lies on one of three rays with direction
vectors $\rays$.

The same pair can be computed before the common factor is removed.
Let $D$ be the $2$ by $n$ matrix with rows $\alpha_1-\alpha_3$
and $\alpha_2-\alpha_3$, and put
\[
                 b_p=\binom{v_p(c_1/c_3)}{v_p(c_2/c_3)} .
\]
Writing the valuation vectors as columns, the condition at $p$ becomes
\begin{equation}\label{local}
        \binom{v_p(t)}{v_p(1-t)}=h d_i=b_p+Dz_p,
        \qquad h\in\nn,\quad z_p\in\F .
\end{equation}
We identify the $d_i$ with columns in this equality.
When $h=0$ the index $i$ is immaterial. When $h>0$ there is a
single indicated ray. In particular, one should not impose further
zero-order tests on the other two rays.

\stage{Why the local equations suffice}
Suppose a rational $t\in I$ passes \eqref{local} at every prime.
Where $b_p=0$ and there is no contact we may take $z_p=0$.
There are only finitely many other primes. Choose a solution $z_p$
at each of them and define $x_j=\prod_p p^{z_{p,j}}$.
The two positive ratios of term magnitudes have the same prime
valuations as $|t|$ and $|1-t|$, respectively. Positive rationals
with the same valuations at all primes are equal. The interval
$I$ supplies the signs, and $z_p\in\F$ gives all the required
coprimalities. This proves that $t$ has a lift.

\subsection{Determining which orders are possible}\label{orders}

Choose a finite set $S$ of primes containing $2,3$ and every
prime dividing $c_1c_2c_3$. We call the primes in $S$
\emph{exceptional} and the others \emph{ordinary}. At ordinary
primes $b_p=0$, so the same three sets of orders apply everywhere.
For $i=1,2,3$ define
\[
 \begin{aligned}
 H_i&=\{h\in\nn:\ hd_i=Dz\text{ for some }z\in\F\},\\
 H_{p,i}&=\{h\in\nn:\ hd_i=b_p+Dz\text{ for some }z\in\F\}
                              &&(p\in S).
 \end{aligned}
\]
Henceforth a \emph{ratio problem} means the task of finding all
$t\in\Q\cap I$ whose orders satisfy these tests. We call such a
ratio \emph{admissible}. We may enlarge $S$ at any stage by copying
$H_i$ to $H_{p,i}$ at each newly exceptional prime. This leaves
the admissible ratios unchanged.

In the example $x^3u^4+y^3=z^3$ with pairwise coprime positive
variables, the three term magnitudes already have common divisor
one. A prime dividing $x^3u^4$ divides just one of $x,u$, and
therefore
\[
           H_1=3\nn\cup4\nn,\qquad H_2=H_3=3\nn .
\]
Here $a\nn$ denotes the nonnegative multiples of $a$.
If we drop the coprimality of $x$ and $u$ while keeping all the
other pairwise requirements, the first set becomes
\[
      3\nn+4\nn=\{3i+4j:i,j\in\nn\}.
\]
For example, order seven becomes possible, by taking $i=j=1$. This is why we work
on the separate faces $F_J$ before taking their union.

\stage{The linear calculation}
On any one face we have a system of linear equations in nonnegative
integers. We use the semilinearity theorem of Ginsburg and Spanier
\cite[Theorem~1.3]{GS}. In the form needed here it says that the
solutions of $Dz=b$ on $F_J$ are a finite union of sets
\[
                     z^0+\nn u_1+\cdots+\nn u_l .
\]
The vectors $z^0$ are called bases and the $u_j$ periods.
Such a description can be computed. For instance, enumerate finite
lists of bases and periods and test each proposed description for
equivalence to the given system by the decision procedure for
Presburger arithmetic. The theorem guarantees that a list will
eventually pass.

Each base solves the given system, and subtraction shows that
each period lies in $K_J=F_J\cap\ker D$. Conversely, adding any
element of $K_J$ to a base preserves the system and the face.
Thus we may use the entire homogeneous set $K_J$ at each base.
It is a finitely generated additive monoid, that is, the set of
all nonnegative integer combinations of a finite list of vectors.
To find generators, apply the same calculation with $b=0$ and take
all bases and periods in the resulting description.

For implementation there is a direct alternative. Compute a Hilbert
basis, that is, the minimal additive generating set, of
\[
                 \{(z,t)\in F_J\times\nn:Dz=tb\}
\]
using, for example, the methods of \cite{Pottier,Normaliz}.
A sum with last coordinate one contains exactly one generator with
last coordinate one. All its other summands have last coordinate
zero. Dropping the last coordinate therefore gives the bases and
the periods in a single calculation.

Apply this argument with $h$ as an extra nonnegative coordinate
in \eqref{local}, and then project onto that coordinate.
Each $H_i$ is a finite union of finitely generated additive monoids.
In particular,
\begin{equation}\label{multiples}
             h\in H_i\quad\Longrightarrow\quad h\nn\subseteq H_i .
\end{equation}
Addition of elements from different monoids is not justified,
as the example of order seven shows. Each $H_{p,i}$ is a finite
union of translates of monoids whose periods come from the
corresponding homogeneous system. If $H_i=\{0\}$, those periods
all have $h$-coordinate zero, so $H_{p,i}$ is finite.

\stage{Turning the order sets into finite tests}
A finitely generated submonoid of $\nn$ can be written as a finite
union of arithmetic progressions, allowing singletons. To see this,
choose a positive generator $a$, unless the monoid is just $\{0\}$.
Form a graph whose vertices are the residues modulo $a$. For each
positive generator $b$ draw an edge from $r$ to $r+b$ of length $b$.
The shortest path from zero to a reachable residue $r$ has length
$w_r$, the least element of the monoid in that residue class.
Since $a$ is itself available, the whole class in the monoid is
$w_r+a\nn$. Translating these progressions gives a finite test
also for every $H_{p,i}$.

\subsection{Recovering all lifts}\label{lifting}

Fix an admissible ratio and put $P=S\cup\{p:p\mid T_1T_2T_3\}$.
For each $p\in P$ solve $Dz_p=hd_i-b_p$ on every allowed face.
Choose one of the resulting bases $z_p^0$ and put $z_p^0=0$
for $p\notin P$. Let $u_1,\ldots,u_l$ be the union of the lists
of nonzero generators of the $K_J$ over all allowed faces.
Write $z_{p,j}^0$ and $u_{k,j}$ for the $j$th entries of $z_p^0$
and $u_k$, respectively. For every choice of bases take
\begin{equation}\label{lift}
     x_j=\left(\prod_{p\in P}p^{z_{p,j}^0}\right)
                   \prod_{k=1}^l s_k^{u_{k,j}},\qquad
                   s_1,\ldots,s_l\in\Z_{>0},
\end{equation}
and retain the tuples satisfying \eqref{eq:gcd} in the chosen pattern.

Indeed, in any lift we can decompose $z_p$ on a face containing it
as a base plus a nonnegative combination of generators. If the
coefficient of $u_k$ at $p$ is $a_{p,k}$, taking
$s_k=\prod_p p^{a_{p,k}}$ gives \eqref{lift}. Conversely the
parameters change none of the term ratios, since $Du_k=0$.
A prime might divide parameters belonging to incompatible faces.
The final gcd tests exclude exactly the resulting violations.

This description gives a useful finiteness criterion. An admissible
ratio has infinitely many lifts if and only if
\[
                           \F\cap\ker D\ne\{0\}.
\]
In fact, any nonzero vector in this intersection can be used at
a fresh prime outside $P$. Varying that prime gives distinct lifts.
If the intersection is trivial, every $z_p$ must be a base, and
$z_p=0$ outside $P$. With $B_p$ the set of distinct feasible bases
at $p$, there are exactly $\prod_{p\in P}|B_p|$ lifts. Even in
the infinite case any fixed lift has only finitely many parameter
representations, since each $u_k$ has a positive entry and hence
some $x_j$ bounds $s_k$.

For $x^2+xy=6y^2$ the homogeneous equations say that
$v_p(x)=v_p(y)$. The generator $(1,1)$ gives the parameter $s$
at the start of the section. Pairwise coprimality removes this
generator because its two entries are positive. The criterion
therefore detects the change from infinitely many lifts to one.

\stage{Patterns with fewer terms}
If just two terms remain, they must have opposite signs. Equality
of their magnitudes is equivalent to
\[
             (\alpha_1-\alpha_2)z_p=v_p(c_2/c_1)
                         \qquad\text{for every }p .
\]
The same calculation now has only one row and needs no ratio.
One nonzero term cannot vanish. If all terms disappear we have an
identity, so the matrix has no rows and only the gcd tests remain.
These observations cover every pattern omitted above, including
variables which no longer occur in the equation.

\subsection{Deciding and approximating local conditions}\label{localdecision}

Several times we shall need to decide whether a specified set of
local requirements can be met at a fixed prime. The requirements
are open conditions in the relative topology of a line or curve,
given by first-order formulas in the language of fields with
rational parameters. We use the decision procedures for $\Q_p$
\cite{AK,AKII} and for the real field \cite{Tarski}.

For clarity, consider the order tests just obtained. For $a\ne0$,
the condition $v_p(a)\equiv b\bmod d$ means that
$a=p^b u y^d$ for a unit $u$ and $y\in\Q_p^\times$.
The inequality $v_p(a)\ge j$ means that $p^{-j}a\in\Z_p$.
The valuation ring itself is definable. For $p$ odd, $x\in\Z_p$
if and only if $1+px^2$ is a square in $\Q_p$. For $p=2$ use
$1+8x^2$. The forward implication follows from Hensel's lemma.
If $v_p(x)<0$, the expression has odd valuation except when
$p=2$ and $v_2(x)=-1$, in which case it is $3\bmod4$.
Thus all the progressions above can be tested by field formulas.

Valuations are locally constant away from zeros and poles. Once
an open test has succeeded, we may need a whole neighbourhood
on which it continues to hold. Enumerate balls with rational
centres in an affine chart, and use field decision to test that
each ball meets the variety and that the entire intersection
passes the test. Openness ensures that we eventually find such
a ball. This argument also works when the local point itself
has no rational coordinates.

\subsection{Which method applies?}\label{shape}\label{classification}

For each marked point put
\[
 m_i=\min(H_i\setminus\{0\}),\qquad
 \sigma=\frac1{m_1}+\frac1{m_2}+\frac1{m_3},
 \qquad \min\varnothing=\infty,\quad \frac1\infty=0.
\]
The triple $(m_1,m_2,m_3)$ is the \emph{signature}. The
\emph{height} of a ratio in this section and the next is the
largest of its three reduced terms $T_1,T_2,T_3$. A direction
is \emph{active} if $m_i$ is finite. Otherwise $T_i$ is supported
on $S$ and its possible values form a finite set, as we saw in
Section~\ref{orders}. An active direction is \emph{pure} if
$H_i=m_i\nn$. We call the problem pure when all active directions
are pure. For example, $3\nn\cup4\nn$ has minimum three and
is not pure.

Call the problem \emph{bounded} if at most one direction is active,
or if exactly two are active and the remaining term is the largest.
In the second case the two varying terms sum to a member of a
finite set. This explains why it is useful to check boundedness
before looking at $\sigma$.

Use the first applicable row of the following table. Every decision
in the table concerns the ratios. Section~\ref{lifting} then gives
the decision for the original solutions.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}c>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}X l@{}}
\toprule
 & Condition & Decision on ratios & Section\\
\midrule
A & Bounded & Enumerate a finite set & \ref{decisions}\\
B & $\sigma<1$ & Bound the height by effective $abc$ & \ref{decisions}\\
C & Some $m_i=1$ & Empty or infinite by a power-class test & \ref{decisions}\\
D & $(2,2,\infty)$ & Pell orbits and prescribed orders & \ref{mixpart}\\
E & $\sigma>1$ & Spherical covers, empty or infinite & \ref{three}\\
F & $\sigma=1$ & Elliptic curves and local tests & \ref{ell}\\
\bottomrule
\end{tabularx}
\end{center}

The transformations $t\mapsto1-t$ and $t\mapsto1/t$ interchange
two of the marked points at a time. For instance,
$1/t=v/u$ interchanges $T_1$ and $T_3$ while preserving $T_2$.
They generate all permutations of the three terms, transporting
the tests and the real interval with them. We can therefore read
the signatures in any order.

Here is why the table exhausts the possibilities. After A--C,
every finite minimum is at least two and $\sigma\ge1$.
If only two directions are active their minima must both be two.
With all three active, order the minima increasingly. If the
first is at least three, all three equal three. If it is two, the
second is at most four. Checking the possible third minima gives
\[
 \begin{array}{cl}
 \mathrm E&(2,2,k)\ (k\ge2),\quad (2,3,3),\ (2,3,4),\ (2,3,5),\\
 \mathrm F&(3,3,3),\quad (2,4,4),\quad (2,3,6).
 \end{array}
\]
We call the signatures in E \emph{spherical} and those in F
\emph{elliptic}. The names reflect the geometry of the curves used
in Sections~\ref{three} and~\ref{ell}. The inequality $\sigma<1$
in B is the \emph{hyperbolic} case.

\stage{The descriptions returned by the algorithm}
For each pattern we obtain finitely many individual ratios or
families of the following three kinds. We undo any permutation
of the marked points when we return to the original equation.
\begin{itemize}
\item Monomial products with integral exponents, with prime supports
and coprimalities as in \sref{minimum}.
\item Pell orbits with a fixed or variable pair of coprime squarefree
parameters, a representative from a computed finite list for that
pair, and an integral exponent as in \sref{pell}.
\item A fixed nonconstant rational function on the rational projective
line $\PP^1(\Q)=\Q\cup\{\infty\}$, or a map
from a specified elliptic curve evaluated on a translate of the group
generated by independent rational points.
\end{itemize}

All families are subject to the real and exceptional tests.
In E and F the construction may temporarily allow extra orders.
For a particular output ratio it suffices to check the original
ordinary conditions at the finitely many prime divisors of
$T_1T_2T_3$ outside $S$. In D the squarefree parameters may be
unbounded, but the calculation for each specified pair terminates.
In both situations we first decide existence and finiteness by a
separate argument. No decision is left to an unbounded search
through these parameters.

Finally apply \eqref{lift} and restore the original signs and zeros.
We shall verify that the families of ratios have finite fibres,
meaning that a given ratio arises from only finitely many parameter
tuples. For each such tuple, Section~\ref{lifting} shows that
any one integer solution above the ratio has only finitely many
representations. This proves the same property for the complete
description of the integer solutions.\par

\par\ifdim\pagetotal>.64\textheight\clearpage\else\Needspace{15\baselineskip}\bigskip\fi

\section{Finite searches and a free order of contact}\label{decisions}

The first three rows of the classification use only the arithmetic
of the three reduced terms. In A one or more terms take only
finitely many values. In B the whole triple is bounded for a
different reason, since large exponents force its radical to be
small. The outcome in C is quite different. Once the local tests
are compatible with a single global power class, one can vary a
parameter freely and obtain infinitely many ratios.

\subsection{When one of the terms takes only finitely many values}

Suppose direction $i$ is inactive. Every prime factor of $T_i$
then lies in $S$, and the possible positive orders at each such
prime form a finite set. Enumerate the candidates
\[
             T_i=\prod_{p\in S}p^{a_p},
             \qquad a_p\in\{0\}\cup H_{p,i}.
\]
There is a small point about zero in this formula. If $p\nmid T_i$,
it is still possible that $p$ divides a different term. In that
case \eqref{local} must be checked on the ray belonging to that
other term. Requiring $0\in H_{p,i}$ would incorrectly insist
that none of the terms is divisible by $p$.

For example, in $5x^2+y^2=9$ the valuation pair at five is
$(1+2v_5(x),2v_5(y))$. It never lies on the third ray, even
at the origin. Yet $x=1$, $y=2$ is a solution, with reduced
triple $(5,4,9)$. We need the candidate $v_5(T_3)=0$ in order
to find it.

If two terms are fixed, the signed relation determines the third.
If the largest term alone is fixed, there are only finitely many
ways to express it as a sum of two positive integers. In both
cases keep precisely the pairwise coprime triples in the given
interval which pass \eqref{local} at every relevant prime. This
settles row A.

\subsection{A bound in the hyperbolic case}

Let $H=\max_i T_i$ and $R=\prod_{p\in S}p$. If an ordinary
prime divides $T_i$, its exponent is at least $m_i$. Thus the
product of the distinct ordinary primes in $T_i$ is at most
$T_i^{1/m_i}$, with value one for an inactive direction.
Multiplying the three estimates gives
\[
                  \rad(T_1T_2T_3)\le R H^\sigma .
\]
The largest term is the sum of the other two, and they are coprime.
The effective $abc$ inequality of Section~\ref{results} therefore yields
\begin{equation}\label{hypbound}
                H^{1-(83/82)\sigma}\le K_0 R^{83/82}.
\end{equation}

Why does this particular exponent of the radical suffice for
\emph{all} the signatures in B? The sum of three reciprocal positive
integers below one is at most $41/42$, attained at $(2,3,7)$.
Indeed, in increasing order the first pairs $(2,3),(2,4),(3,3)$
require a third denominator at least $7,5,4$, respectively.
For the remaining pairs, a first denominator of two forces
the second to be at least five, giving at most $1/2+2/5=9/10$.
A first denominator of three with second at least four gives at
most $1/3+2/4$, and if the first is at least four the sum is at
most $3/4$. This also
covers infinite denominators. The exponent on the left of
\eqref{hypbound} is consequently at least $1/84$.

This proves finiteness and supplies a finite enumeration.
If $\sigma=u/v$ with $v>0$, one can carry out the comparison
as $H^{82v-83u}\le K_0^{82v}R^{83v}$ using only integer arithmetic.
Test the triples in the resulting box just as in A.

If all three directions are active and the gcds $g_i$ of their
positive orders satisfy $\sum1/g_i<1$, finiteness alone also follows
from Darmon--Granville \cite{DG}. Indeed write $T_i=a_iX_i^{g_i}$
by reducing the orders at $S$ modulo $g_i$. There are only finitely
many $a_i$ and the $X_i$ are pairwise coprime. The effective bound
also gives enumeration and covers ordinary sets with gcd one.
For instance, the positive orders in $3\nn\cup4\nn$ have minimum three but gcd
one. A bound on the sum of the reciprocals of the minima need
not give the corresponding bound for the gcds.

\subsection{A free direction and a global power class}\label{minimum}

In row C, at least two directions are active. Permute the terms
so that $m_2=1$ and $m_1$ is finite. By \eqref{multiples},
$H_2=\nn$. Thus an ordinary prime may divide $1-t$ to any order.
This removes one of the two restrictions on $t$ and $1-t$.
It remains to control the numerator and denominator of $t$.

\stage{Why a local test at one prime can be misleading}
Take $I=(1,\infty)$, $S=\{2,3\}$ and
$(H_1,H_2,H_3)=(2\nn,\nn,\{0\})$. Use these same tests at
three. At two ask for contact of order exactly $h>0$ with the
point $1$. In other words, set $H_{2,2}=\{h\}$ and
$H_{2,1}=H_{2,3}=\varnothing$.

The test at two alone is soluble for every $h$, as we see by
taking $t=1+2^h$. A global ratio, however, must be an odd
integer square. Indeed $v_2(t)=0$ and all its other valuations
are nonnegative and even. Every odd square is $1$ modulo eight,
so neither $h=1$ nor $h=2$ is possible. For $h=3$ we do have infinitely many
ratios, for instance $t=(8n+3)^2$ with $n\in\nn$.

The obstruction in this example comes from the fact that all
ordinary valuations of $t$ must be even. In general, we first
find the power that replaces the square in this argument.

List the positive generators of the individual monoids at zero and
the negatives of those at infinity as $e_1,\ldots,e_r$. Retain
the monoid label, including its direction, on each entry.
Put $g=\gcd(|e_j|:1\le j\le r)>0$ and let $\epsilon$ be the sign
prescribed by the real interval $I$.

\stage{The finite test}
Two nonzero elements of a field $K$ are in the same $g$-th
power class if their quotient belongs to
$K^{\times g}=\{z^g:z\in K^\times\}$. Every ordinary
valuation of an admissible $t$ is divisible by $g$. For $p\in S$
choose $0\le b_p<g$ with $b_p\equiv v_p(t)\bmod g$. It follows
that $t/t_0$ is a positive rational $g$-th power, where
\[
                        t_0=\epsilon\prod_{p\in S}p^{b_p}.
\]
There are only finitely many candidates for $t_0$. For each one
and for every $p\in S$ test whether there is a
$t_p\in t_0\Q_p^{\times g}$ different from one which passes the
given local test at $p$. This is decidable by
Section~\ref{localdecision}. Necessity follows from the preceding
argument. To prove sufficiency we must realize the chosen power
class without mixing orders from different monoids at ordinary
primes.

\stage{Realizing the local choices}
Suppose a single $t_0$ passes all the tests. The preimage of each
test under $z\mapsto t_0z^g$ is open in $\Q_p^\times$, so by
density we may choose $z_p\in\Q^\times$ for which $t_p=t_0z_p^g$
passes. We separate the prescribed valuations from the unit parts
by putting
\[
        D_1=\prod_{p\in S}p^{v_p(z_p)},\quad A=t_0D_1^g,
             \quad u_p=z_p/D_1 .
\]
Then $t_p=Au_p^g$ and $u_p$ is a unit at $p$. Choose an integer
$N\ge1$ such that $N+v_p(A)>v_p(1-t_p)$ for every $p\in S$.
If $t/A\equiv u_p^g\bmod p^N$, this choice ensures that $t$
and $1-t$ have the same respective valuations as $t_p$ and $1-t_p$.

Choose integers $c_j$ with $\sum_j c_je_j=g$. We shall use the last
factor to meet the real condition, so order the list with $e_r>0$
for $I=(1,\infty)$ and $e_r<0$ for $I=(0,1)$. The latter choice
is possible because if the denominator direction were inactive in
$(0,1)$, we would already have been in row A. Either sign works
for $I=(-\infty,0)$.
Successively choose
positive integers $w_j$ by the Chinese remainder theorem (CRT), imposing
\[
 w_j\equiv u_p^{c_j}\pmod{p^N}\quad(p\in S),\qquad
 w_j\equiv1\pmod{\prod_{i<j}w_i}.
\]
These moduli are pairwise coprime at each step, since all earlier $w_i$ are prime to $S$.
For $t=A\prod_jw_j^{e_j}$ we have
$t/A\equiv\prod_ju_p^{c_je_j}=u_p^g\pmod{p^N}$ at every $p\in S$.
At an ordinary prime $q$ dividing some $w_j$, only this factor contributes to $v_q(t)$,
so the order is $|e_j|v_q(w_j)$ in the corresponding direction, allowed by
\eqref{multiples}. Elsewhere outside $S$ only contact with $1$ is possible.

Fixing $w_1,\dots,w_{r-1}$ leaves $w_r$ free in a positive arithmetic progression.
With $B=A\prod_{j<r}w_j^{e_j}$, the choice of sign of $e_r$ ensures that $Bw_r^{e_r}$
lies in $I$ for all sufficiently large $w_r$ in this progression. Starting at the first
such term gives the claimed sequence, whose values are distinct since $e_r\ne0$.

\stage{Describing all ratios}
The progression proves infinitude. To recover all the admissible
ratios, allow more general parameters and write
\[
            t=\epsilon\prod_{p\in S}p^{a_p}\prod_{j=1}^r s_j^{e_j},
     \quad a_p\in\Z,\qquad s_j\in\Z_{>0},\quad
            \gcd\left(s_j,\prod_{p\in S}p\right)=1 .
\]
Impose $\gcd(s_i,s_j)=1$ whenever $e_i,e_j$ belong to different
labelled monoids, and retain the real and exceptional tests.
An ordinary prime dividing some parameter now contributes to
just one monoid. Conversely, for each ordinary prime dividing the
numerator or denominator of $t$, choose one monoid containing its
order and express the order as a combination of the positive
generators. The coefficients give the exponents of this prime in
the corresponding $s_j$. There are only finitely many such choices
for each prime, and the exponents $a_p$ are forced. This proves
both coverage and finiteness of the fibres.

\par\ifdim\pagetotal>.64\textheight\clearpage\else\Needspace{15\baselineskip}\bigskip\fi

\section{Mixed squares and Pell equations}\label{mixpart}

We have reached row D of the classification. Two directions have
minimum two, and the third is inactive. Place the inactive term
last. We have already treated the case in which it is the largest,
so the other two terms have a fixed, nonzero difference. For
each candidate for $T_3$ write
\[
                     T_2-T_1=C,\qquad |C|=T_3,
\]
choosing the sign of $C$ according to the original interval.
The corresponding ratio is $t=-T_1/C$.

At a prime in $S$ require that $T_1,T_2$ be nonzero $p$-adic
integers, at least one a unit, and apply \eqref{local} to the
ratio. At any other prime the two terms are automatically coprime
since their difference has all its prime factors in $S$.
Moreover, both $H_1$ and $H_2$ contain every even order.

The last observation suggests separating the squarefree parts of
the two terms. For fixed squarefree parts we obtain a Pell equation.
That calculation already gives a complete answer if all ordinary
orders are even. If odd orders are allowed, the squarefree parts
can involve primes of arbitrarily large size. We shall then use
one carefully chosen Pell equation to settle existence and
infinitude, while keeping the fixed-class calculation for the
description of \emph{all} solutions.

\subsection{A simultaneous approximation principle}\label{simultaneous}

The same elementary observation about multiples of a point will
be used twice, first for powers of a Pell unit and later for
multiples of a rational point on an elliptic curve. In each case
a local logarithm turns the group law near the identity into
addition in $\Z_p$.

\begin{lemma}[Simultaneous approximation]\label{density}
Let $Q$ belong to an abelian group with homomorphisms into local
topological groups at finitely many primes $p$. Write $[m]Q$ for
the $m$-fold multiple, and use the same notation for its local images.
Suppose that at each $p$ an open subgroup $U_{p,2}$ is identified
by a topological group isomorphism $\log_p$ with $p^2\Z_p$.
Write $U_{p,j}$ for the inverse image of $p^j\Z_p$, $j\ge2$.

Assume that a common positive multiple $[M]Q$ lies in $U_{p,2}$
and has nonzero logarithm at every such $p$. Put
$d_p=v_p(\log_p([M]Q))$. Then the sequence $[mM]Q$, $m\ge1$,
is dense in $\prod_p U_{p,d_p}$. If $[M]Q$ also has dense multiples
in a real circle group, the conclusion holds with this circle as
an additional factor. Every nonempty open box is visited at arbitrarily
large indices.
\end{lemma}

\begin{proof}
Write $\log_p([M]Q)=p^{d_p}u_p$ with $u_p$ a unit.
Approximating $p^{d_p}b_p$ to precision $p^{d_p+j}$ amounts to
the congruence $m u_p\equiv b_p\bmod p^j$. The Chinese remainder
theorem combines any finite collection of such requirements into
one arithmetic progression for $m$. On a circle a dense cyclic
subgroup is generated by an irrational rotation. Along any
arithmetic progression with positive step the rotation remains
irrational, so we can meet the real condition as well.
\end{proof}

\subsection{Solving the problem for fixed square classes}\label{pell}

Write $T_1=ax^2$ and $T_2=by^2$, where $a,b$ are squarefree
positive integers and $x,y>0$. Here $x$ and $y$ denote square
roots of the square parts of the reduced terms. Since the terms
are coprime, so are $a,b$. For fixed $a,b$ the only primes
requiring a test are those in $S$ and those dividing $ab$.
On multiplying $by^2-ax^2=C$ by $b$ we obtain
\begin{equation}\label{eq:pell}
              (by)^2-\Delta x^2=bC,\qquad \Delta=ab .
\end{equation}
If $\Delta$ is a square, the left side factors over $\Z$. Test
the finitely many pairs of signed divisors of $bC$ as the two
factors and keep the positive integral solutions meeting the
local conditions.

\stage{Finding the orbits}
Suppose $\Delta$ is nonsquare. In $\Z[\sqrt\Delta]$ write
$\bar z=r-s\sqrt\Delta$ for the conjugate of $z=r+s\sqrt\Delta$
and $\Norm(z)=z\bar z$ for its norm. Find a unit
$\lambda>1$ of norm one by the ordinary Pell algorithm \cite{Pell}.
The number $z=by+x\sqrt\Delta$ has norm $bC$.
Multiplication by $\lambda$ or $\lambda^{-1}$ preserves both the
norm and divisibility of the rational coefficient by $b$, since
$b\mid\Delta$.

Each positive $z$ has a unique translate $z_0=z\lambda^k$ in
$[1,\lambda)$. There $|\bar z_0|=|bC|/z_0\le|bC|$. Both integral
coefficients of $z_0$ are bounded, by taking the sum and difference
of $z_0$ and $\bar z_0$. We can therefore list all representatives.
For each one, the remaining question is whether some
$z_0\lambda^k$ passes all local tests simultaneously.

\stage{Testing a whole orbit}
At a tested prime $p$ put $\mathcal O_p=\Z_p[T]/(T^2-\Delta)$,
writing $T$ also for the image of the indeterminate. This algebra
has basis $1,T$ over $\Z_p$ even when $\Delta$ is a square in
$\Q_p$. Conjugation sends $T$ to $-T$. For $j\ge2$ the logarithm
identifies the norm-one subgroup of $1+p^j\mathcal O_p$ with
$p^j\Z_p T$.

Here is a verification that also covers $p=2$. If $z\in p^j\mathcal O_p$,
the terms $z^m/m$ and $z^m/m!$ for $m\ge2$ belong to
$p^{j+1}\mathcal O_p$, since $v_p(m!)\le(m-1)/(p-1)$.
Their orders tend to infinity with $m$. Hence the logarithm and
exponential converge and are inverse by the formal series identities.
The congruence $\log(1+z)\equiv z\bmod p^{j+1}\mathcal O_p$
shows that they preserve exact depth. Finally
$\log(u\bar u)=\log u+\overline{\log u}$, and the trace of
$r+sT$ is $2r$. The trace vanishes exactly when $r=0$,
which proves the assertion about norm one.

Choose $M>0$ for which $\lambda^M\equiv1\bmod p^2\mathcal O_p$
at every tested prime. This is possible by finiteness of the unit
groups modulo $p^2$. The minimum of the valuations of the two
coefficients of $\lambda^M-1$ is the depth $d_p$ of its logarithm.
It is finite because $\lambda>1$.

Every exponent has a unique expression $i+Mj$ with
$0\le i<M$ and $j\in\Z$. For fixed $i$ the factor $\lambda^{Mj}$
is the only part that varies. For this $i$ and each tested prime
ask whether
\[
                 z_0\lambda^i u,\qquad
                 u\in1+p^{d_p}\mathcal O_p,\qquad u\bar u=1,
\]
can satisfy the local requirements. This is a field formula in
the two coefficients of $u$. The same $i$ must work at every
prime. By Lemma~\ref{density}, simultaneous success is equivalent
to success for arbitrarily large exponents $i+Mj$. Indeed the
conditions are open, and for $z=z_0\lambda^{i+Mj}$ large both
coefficients are positive, since $\bar z=bC/z$ tends to zero.

This decides the orbit. For its full description take every
integer exponent giving positivity and passing the tests.
A fixed ratio determines $T_1,T_2$ through their difference $C$,
hence determines $a,b,x,y$. Within any one orbit there is at
most one exponent giving those values.

If $H_1=H_2=2\nn$, all prime factors of $a,b$ belong to $S$.
The finite list of such pairs and the preceding calculation settle
the pure case of row D. We now turn to the case in which one of
the two order sets contains an odd number.

\subsection{Choosing the square classes}\label{prescribing}

Interchanging the terms if necessary, suppose that $H_1$ contains
an odd order $r$. The main idea can be seen by trying to construct
a number of the form $FQ^2$. If $v_p(F)=e$ is even then the
order of $FQ^2$ is already allowed. If $e$ is odd, choose an odd
multiple $h$ of $r$ with $h\ge e$. To make the order exactly $h$
we need only arrange that
\[
                            v_p(Q)=(h-e)/2 .
\]
There are finitely many primes where this adjustment is needed.
We shall make $Q$ the second coefficient of a point moving along
a Pell orbit. The next lemma gives us a unit whose powers give
enough freedom at all those primes at once.

\begin{lemma}[Choice of a unit]\label{seed}
Let $B$ be a positive integer and $C$ a nonzero integer. Let $S'$ be a finite initial segment of
the primes containing $2,3$ and all primes of $BC$. Given a positive
integer $w_*$ with $Bw_*^2\ne C$, one can find $w_0>0$ with
$w_0^2$ arbitrarily close to $w_*^2$ at $S'$, such that
$D_0=(Bw_0)^2-BC$ is positive nonsquare and there exist positive integers $L,T$ satisfying
\[
   L^2-D_0T^2=1,\qquad
   p\mid D_0,\ p\notin S'\ \Longrightarrow\ p\nmid T .
\]
\end{lemma}

A finite initial segment of the primes consists of all primes
up to some bound. We use this property of $S'$ to
preserve congruences at $S'$ independently of the adjustments
outside it. We prove Lemma~\ref{seed} in Section~\ref{makeunit}.
First we show exactly what we can do with the unit.

We include coefficients $A,B$ in the next proposition so that
it applies both to the ratio problem and to Theorem~\ref{mixed}.

\begin{proposition}[Prescribed orders]\label{prescribed}
Let $A,B$ be positive integers and $C$ a nonzero integer.
Let $S$ be a finite set of primes containing $2,3$ and all prime
factors of $ABC$. Consider the positive integer solutions of
\[
                                  Bn-Am=C .
\]
At each $p\in S$ impose an open local condition $\Uc_p$ on
nonzero integral values of $(m,n)$, given as in
Section~\ref{localdecision}. At $p\notin S$ require
$v_p(m)\in H_1$ and $v_p(n)\in H_2$, where both sets contain
$2\nn$ and satisfy \eqref{multiples}. Suppose we are given an odd
$r\in H_1$ and either an odd $s\in H_2$ or the information that
$H_2=2\nn$.

For each squarefree $b>0$ supported on $S$, test whether at every
$p\in S$ the pair $((Bn-C)/A,n)$ can belong to $\Uc_p$ with
\[
 n=\begin{cases}
 bw^2 & \text{if }H_2=2\nn,\\
 bv^s w^2,\quad v\in\Z_p^\times &\text{if }s\in H_2\text{ is odd},
 \end{cases}
 \qquad w\in\Z_p\setminus\{0\}.
\]
There is a solution if and only if one and the same $b$ passes
at every prime in $S$. In that event there are infinitely many
solutions with the square classes of both $m$ and $n$ fixed.
\end{proposition}

\begin{proof}
For necessity, take $b$ to be the product of the primes of $S$ at
which $n$ has odd order. In the even case $n/b$ is a global square.
In the other case, at each $p\in S$ write $n/b=p^{2a}u$ with
$a\ge0$ and $u$ a unit. Since $s$ is odd we have
\[
                         n=b u^s(p^a u^{-(s-1)/2})^2 .
\]
This gives the required local representation.

\stage{Producing a starting point}
Suppose a particular $b$ passes at every $p\in S$.
Put $s=0$ if $H_2=2\NN$. Consider the map
\[
 \Phi(v,z)=\bigl((Bbv^sz-C)/A,\ bv^sz\bigr),\qquad
 v\in\Zp^\times,\quad z\in\Zp .
\]
For each $p\in S$ the open set $\Phi^{-1}(\Uc_p)$ contains a point $(v,w^2)$
with $w\ne0$. Hence we can find integers $u_p,c_p$ with $p\nmid u_p$ and a common
precision $\mu\ge3$ such that
\[
 v\equiv u_p,\quad z\equiv c_p^2\pmod{p^\mu}
 \quad\Longrightarrow\quad \Phi(v,z)\in\Uc_p .
\]
Indeed, approximate $v,w$ by integers and use continuity. The congruences are computable
by enumerating residues and testing the displayed inclusion by first-order decision.
We prescribe a neighbourhood in $z=w^2$ because Lemma~\ref{seed} preserves the square.

If $s>0$, choose by the Chinese remainder theorem and Dirichlet's theorem a prime
$\ell\notin S$ with $\ell\equiv u_p\pmod{p^\mu}$ for all $p\in S$, and put $b'=b\ell^s$.
If $s=0$, put $b'=b$ and omit $\ell$ throughout. Set $B'=Bb'$ and let $S'$ be the
smallest initial segment of the primes containing $S$ and, when present, $\ell$.
Choose a positive integer $w_*$ satisfying $w_*\equiv c_p\pmod{p^\mu}$ at $p\in S$,
$v_\ell(w_*)=0$ when $\ell$ is present, and $v_p(w_*)=1$ at the remaining primes of
$S'\setminus S$. These congruences leave infinitely many choices, so we can ensure
$B'w_*^2\ne C$. All these requirements on the pair
$((B'w_*^2-C)/A,b'w_*^2)$ and on the orders at $S'\setminus S$ are preserved by
fixing $w_*^2$ modulo $p^\mu$ at every $p\in S'$.

At $\ell$, when present, the second entry $b'w_*^2$ has order $s$.
At every other new prime it has order two. In either case the
first entry is a unit, since the new prime does not divide $ABC$.
Thus we have already made both orders admissible there.

Apply Lemma~\ref{seed} with $B'$ in place of $B$ and require
$w_0^2\equiv w_*^2\bmod p^\mu$ at each $p\in S'$. The lemma gives
a positive nonsquare $D_0=(B'w_0)^2-B'C$ and a norm-one unit
$\lambda=L+T\sqrt{D_0}$ with $L,T>0$. Put
\[
               F=\frac{B'w_0^2-C}{A},\qquad D_0=AB'F .
\]
The local conditions at the primes dividing $A$ ensure that $F$
is integral, and $D_0>0$ gives $F>0$.

\stage{Moving along the orbit}
For $i\ge0$ define $w_i,Q_i$ by
\[
     (B'w_0+\sqrt{D_0})\lambda^i=B'w_i+Q_i\sqrt{D_0}.
\]
The rational coefficient remains divisible by $B'$ because
$B'\mid D_0$. Taking norms and dividing by $B'$ gives
\begin{equation}\label{eq:orbit}
             m_i=FQ_i^2,\qquad n_i=b'w_i^2,\qquad Bn_i-Am_i=C.
\end{equation}
Thus we have fixed the two square classes. It remains to choose
the exponent $i$ so that the primes in $S'$ keep their prescribed
conditions and the odd orders of $F$ outside $S'$ are adjusted.

Set $N'=\mu+\max_{p\in S'}v_p(B')$.
Let $\tau$ be the product, over $p\in S'$, of the orders of the groups of invertible two by two matrices
$\GL_2(\Z/p^{N'}\Z)$. Then the multiplication matrix of
$\lambda^\tau$ on $\Z[\sqrt{D_0}]$ is congruent to the identity modulo $p^{N'}$, and for
$i\equiv0\pmod\tau$ the pair $(B'w_i,Q_i)$ is congruent to $(B'w_0,1)$ modulo $p^{N'}$.
Thus $w_i^2\equiv w_0^2\equiv w_*^2\pmod{p^\mu}$ at every $p\in S'$, as required.
The important point is that every prime factor of $\tau$ lies
in $S'$. Indeed
\[
        |\GL_2(\Z/p^{N'}\Z)|=p^{4N'-3}(p-1)^2(p+1).
\]
For odd $p$ every prime factor of $p+1$ is smaller than $p$,
and for $p=2$ only $2$ and $3$ can occur in the group order.
Here we use that $S'$ is an initial segment containing $2,3$.

\stage{Prescribing the exact orders outside $S'$}
Let $p\notin S'$ be a prime for which $e_p=v_p(F)$ is odd. There are only
finitely many. Then $p\mid D_0$ and $p\ge5$, so $p\nmid T$ by Lemma~\ref{seed}.
Moreover $B'w_0^2\equiv C\not\equiv0\pmod p$, so $B'w_0$ is a unit, and $L$ is a unit
since $L^2\equiv1\pmod p$. Write $a_i=B'w_i$. The norm identity gives
$a_i^2\equiv B'C\not\equiv0\pmod p$, so $q_i=Q_i/a_i\in\Zp$. We claim that
\begin{equation}\label{eq:pell-isometry}
 v_p(q_i-q_j)=v_p(i-j)\qquad(i>j\ge0).
\end{equation}
To see this, write $\lambda^m=L_m+R_m\sqrt{D_0}$ for $m\ge1$. The binomial expansion gives
\[
 R_m=\sum_{0\le 2d+1\le m}
 \binom{m}{2d+1}L^{m-2d-1}T^{2d+1}D_0^d .
\]
The first term has order $v_p(m)$. Each term with $d\ge1$ has order at least
$v_p(m)-v_p(2d+1)+d>v_p(m)$, since
$\binom{m}{2d+1}=\frac{m}{2d+1}\binom{m-1}{2d}$ and $p^d>2d+1$ for $p\ge5$.
Thus $v_p(R_m)=v_p(m)$. Comparing second coefficients in
\[
 (a_i+Q_i\sqrt{D_0})(a_j-Q_j\sqrt{D_0})=B'C\lambda^{i-j}
\]
gives $a_i a_j(q_i-q_j)=B'C R_{i-j}$, proving \eqref{eq:pell-isometry}.

Consequently $i\mapsto q_i$ induces an injection, hence a bijection, on
$\Z/p^n\Z$ for every $n\ge0$. Exactly one class modulo $p^n$ has $p^n\mid Q_i$.
Of its $p$ lifts modulo $p^{n+1}$ exactly one has $p^{n+1}\mid Q_i$, and all
the others give $v_p(Q_i)=n$. These classes can be found one digit at a time,
starting modulo $1$ and testing the $p$ lifts at each step by modular exponentiation.

For each of these finitely many primes choose an odd multiple $h$
of $r$ with $h\ge e_p$ and prescribe $v_p(Q_i)=(h-e_p)/2$.
Then $v_p(m_i)=h$ is allowed by \eqref{multiples}. The moduli
used here are powers of distinct primes outside $S'$, so the
CRT combines these requirements with $i\equiv0\bmod\tau$.

At all other primes outside $S'$ both orders are even.
The conditions in $S'$ were preserved, and the coefficients
$w_i$ increase strictly with $i$. Thus the progression gives
infinitely many distinct pairs in \eqref{eq:orbit}.
\end{proof}

\subsection{The ratio problem and the mixed-square theorem}\label{mixedproof}

For the ratio problem take $A=B=1$, $m=T_1$ and $n=T_2$ in
Proposition~\ref{prescribed}. The local conditions are those at
the beginning of this section. The finitely many choices of $T_3$
give finitely many signed differences $C$. As soon as one passes,
the infinitely many pairs supplied by the proposition give distinct
ratios $-T_1/C$. If none passes there is no ratio. In the infinite
case we return to Section~\ref{pell} and let the squarefree pair
$a,b$ vary in order to describe every solution.

We now explain why the same argument gives the local-to-global
assertion of Theorem~\ref{mixed}. The key fact is that for a mixed
square the order at a prime determines local representability.

\begin{proof}[Proof of Theorem~\ref{mixed}]
For odd $r\ge3$ write $\HH_r=2\nn\cup(r+2\nn)$, and put
$\HH_0=2\nn$. A positive integer $m$ has the form $X^2U^r$
exactly when all its orders lie in $\HH_r$. In fact we may take
$U$ to be the product of the primes occurring in $m$ to odd order.
There are then at least $r$ copies of each such prime in $m$,
and $m/U^r$ is a square.

The corresponding statement for a nonzero $p$-adic integer also
holds when $r$ is odd. To absorb a unit $a$ use
$a=(a^{-(r-1)/2})^2a^r$. When $s=0$, however, the second value
$n=Y^2$ must actually be a square in $\Z_p$. This explains why the
two cases of Proposition~\ref{prescribed} have slightly different
local tests.

\stage{Passing from local solutions to open conditions}
Let $S$ contain $2,3$, the primes dividing $ABC$ and all primes
where an approximation is requested. For $p\in S$ we ask that
\[
                 m=X^2U^r,\qquad n=Y^2V^s,\qquad Bn-Am=C
\]
be locally realizable with the requested congruences on $m,n$.
In part~(b) require also that at least one of $m,n$ be a unit.
On nonzero values these conditions are open, since valuations are
locally constant and nonzero squares form an open subgroup of
$\Q_p^\times$.

The given local solution might have a zero value. Since $C\ne0$
at most one of $m,n$ can vanish. If $m=0$, then $n\ne0$.
Vary $Y$ slightly with $V$ fixed so that $BY^2V^s-C$ is nonzero
and has order at least $v_p(A)+r$. This is possible by continuity,
since the equation in $Y$ has only finitely many roots. The
resulting $m$ has order at least $r$, so it is representable.
If $n=0$, take nonzero $Y,V$ arbitrarily close to their given
values, keeping $V=1$ for $s=0$. Then $m=(Bn-C)/A$ stays in
its original open class. In either case the two new values can
be made as close as desired to the given ones. In particular any
unit condition and any prescribed congruences still hold.

\stage{Finding the global pair}
When $s=0$ the local squares allow us to choose $b=1$. For odd $s$
take $b$ to be the product of the primes $p\in S$ where the chosen
local $n$ has odd order. The unit identity above shows that this
single $b$ works at every $p\in S$. Apply Proposition~\ref{prescribed}
with $H_1=\HH_r$ and $H_2=\HH_s$. Outside $S$ no prime can divide
both $m$ and $n$ because it would divide $C$. Thus in part~(b)
the local requirements give $\gcd(m,n)=1$, equivalently
$\gcd(XU,YV)=1$. The square classes of $m,n$ stay fixed along
the infinite family, so their squarefree parts give the fixed
$U,V$ in the statement.

\stage{A finite local test}
If $p\nmid ABC$, take $Y=p$ and $V=1$. Then $(Bp^2-C)/A$ is
a unit and is locally representable as $X^2U^r$. This also
gives the stronger coprimality condition.

For $p\mid ABC$ put $a=v_p(A)$. Try $Y,V$ modulo $p^{a+r}$
with $V=1$ when $s=0$. For each pair compute
\[
             h=\min\{v_p(BY^2V^s-C),a+r\}-a.
\]
Accept if $h\in\HH_r$, and for part~(b) require also that
$h=0$ or $p\nmid YV$. Indeed a negative value of $h$ precludes
integrality. A value below $r$ is the exact order of $m$.
If $h=r$, all larger orders are allowed as well, including the
possibility $m=0$. Hence the truncation loses no information.
\end{proof}

\stage{Two local obstructions}
Consider $Y^2-2X^2U^3=4$. The solution $(X,Y,U)=(4,6,1)$ gives the local points in
part~\textup{(a)}. At $2$ the equation forces $Y$ even. If $XU$ were odd, reduction
modulo $4$ would then give $0-2\equiv0\pmod4$, a contradiction. Thus part~\textup{(b)}
fails, and every integer solution has $2\mid\gcd(XU,Y)$. The equation
$Y^2-4X^2U^3=2$ fails even the first test since squares are $0$ or $1$ modulo $4$.

\stage{An explicit orbit}
We can see the adjustment of a single odd order in the example
$w^2-u^3v^2=8$ from the introduction. The identity
$5^2-17=8$ gives a starting point on $w^2-17Q^2=8$.
Since $33^2-17\cdot8^2=1$, we may put
\[
              w_i+Q_i\sqrt{17}=(5+\sqrt{17})(33+8\sqrt{17})^i .
\]
To obtain $u=17$ we need $17\mid Q_i$, so that $Q_i=17v$ and
$17Q_i^2=17^3v^2$. The binomial expansion gives
\[
               Q_i\equiv(-1)^i(1-40i)\pmod{17}.
\]
It follows that $i=3+17j$, $j\ge0$, works. The first pair
$(w,v)$ is $(1310525,18697)$, and the pairs increase.
The recurrence keeps $w_i$ odd, while any prime common to
$w_i$ and $17v$ must divide eight. Hence $\gcd(w_i,17v)=1$.

\subsection{Constructing the Pell unit}\label{makeunit}

In the example we could read off a suitable unit and a starting
point from two small identities. In Lemma~\ref{seed} the radicand
$D_0$ itself must be chosen so that one unit works at every
prime dividing $D_0$ outside $S'$. We have the freedom to vary
$w_0$ subject only to congruences on its square.

We shall construct a unit as a quotient. Its numerator will be
a product of two elements whose norms we can arrange to have
square product. Two separate checks will be needed. We must
show that division by the square root of this norm leaves an
algebraic integer, and that its second coefficient stays nonzero
modulo the primes of interest. The second check leads to the
following elementary-looking pair of congruences. We isolate the
assertion now and prove it in Section~\ref{avoidance}.

\begin{lemma}[Avoidance]\label{avoid}
Fix integers $K,N,J$ with $|K|>1$, $NJ\ne0$ and $J^2\ne N$.
Let $S$ be a finite set of primes containing $2,3$ and every prime
factor of $KN$. Put $f(k)=N(k+1)^2-J^2k^2$, and let $L$ be a
positive integer such that no prime outside $S$ divides both $L$
and $f(1)$. Then there are arbitrarily large $k\equiv1\bmod L$
for which no $p\notin S$ satisfies both
\begin{equation}\label{bad}
             f(k)\equiv0\pmod p,\qquad k^2K^{k-1}\equiv1\pmod p .
\end{equation}
In fact the set of positive $n$ for which $k=1+Ln$ has this property
has positive lower density.
\end{lemma}

\begin{proof}[Proof of \lref{seed} using \lref{avoid}]
For this construction abbreviate $S'$ to $S$. The letter $L$
in Lemma~\ref{avoid} denotes a progression modulus, independently
of its use for the first coefficient in Lemma~\ref{seed}.

\stage{Removing a common square}
Put
\[
 R=\prod_{p\mid BC}p^{\min(v_p(Bw_*),\lfloor v_p(BC)/2\rfloor)},\qquad
 m_*=\frac{Bw_*}{R},\qquad N=\frac{BC}{R^2}.
\]
Take
$M=B\prod_{p\in S}p^{a_p}$ with $a_p$ positive and as large as required.
For $m\equiv m_*\bmod M$ put $w_0=|Rm/B|$ and $D=m^2-N$. Then $w_0$
is integral with the required square congruences and $D_0=R^2D$.
For large $|m|$, $D$ is positive nonsquare by the gaps between squares.

The purpose of removing $R^2$ is that any common prime of
$m_*$ and $N$ now occurs just once in $N$. Indeed, if both
quantities are still divisible by $p$, the minimum defining $R$
must have used $\lfloor v_p(BC)/2\rfloor$, with $v_p(BC)$ odd.
We first work with $D$ and will restore the factor $R^2$ at
the end.

\stage{A first element of controlled norm}
Let $e=2$ if $4\mid N$, and $e=1$ otherwise. Let $H$ be the product
of the distinct primes common to $N,m_*$, including also $2$ if
$v_2(N)=1$. Write
\[
 N=e^2HK,\quad h=H/\g(2,H),\quad
 \g(K,Hm_*)=1,\qquad h\mid m_*,\quad eH\mid 2m .
\]
Indeed $h$ is odd and divides $m$ by the congruence modulo $M$.
If $e=1$ then $K$ is odd. If $e=2$, $H,m$ are odd and $D\equiv1\bmod4$. Work in
$\mathcal O=\Z[(1+\sqrt D)/2]$ in this case and in $\Z[\sqrt D]$
otherwise. For $\alpha=(m+\sqrt D)/e\in\mathcal O$,
\[
 \Norm(\alpha)=HK,\qquad \alpha^2/H=\frac{2m}{eH}\alpha-K\in\mathcal O .
\]
If $|K|=1$ this last element is a norm-one unit for every sufficiently
large $m$ in our class. Its second coefficient $2m/(e^2H)$ is a unit
at $p\mid D$ outside $S$ since $m^2\equiv N\bmod p$.

\stage{Matching two norms}
If $|K|>1$ we must also remove the $K$-part of the norm.
Take an odd positive integer $k$ and seek a second element
$\gamma=(m-J+\sqrt D)/e$ of norm $HK^k$. This asks for
$(m-J)^2-D=NK^{k-1}$. Since $D=m^2-N$, the two quadratic
terms in $m$ cancel. Writing $J=2hj$ with a positive integer $j$ to be
chosen below, we find
\begin{equation}\label{matching}
 m=hj+\frac{N(1-K^{k-1})}{4hj},\qquad
                    (m-J)^2-D=NK^{k-1}.
\end{equation}
Consequently the norm of
$\gamma=\alpha-J/e$ is $HK^k$. Thus
$\Norm(\alpha^k\gamma)=(H^{(k+1)/2}K^k)^2$.
We must justify division by the indicated integer inside the
order $\mathcal O$. We arrange $m\equiv m_*\bmod M$ for all sufficiently large
$k\equiv1\bmod L$ and then use \lref{avoid} to control the second
coefficient of the product.

\stage{Choosing a progression for the exponent}
We first choose a positive $j$ coprime to $K$ and then a fixed
progression for $k$. At primes dividing $K$ the power $K^{k-1}$
tends to zero. At the other primes we shall make it close to one.
This explains the two different congruences below.

For each $p\in S$ prescribe $j$ modulo $p^{v_p(M)}$ by
\[
 hj\equiv m_*\quad(p\nmid K),\qquad
 hj+N/(4hj)\equiv m_*\quad(p\mid K).
\]
The first is possible since $h\mid m_*$. For the second,
$p\nmid hm_*$ and $N/(4h)\in p\Z_p$, also when $2\mid K$.
After multiplication by $j$ the root $m_*/h\bmod p$ is simple.
Use Hensel's lemma. In the first congruence we can choose the residue of $j$ by
dividing through by the common power of $p$ in $h$ and the modulus.
Fix nonzero representatives $j_p$, write
$t_p=v_p(j_p)$, and put $j_0=\prod_{p\in S}p^{t_p}$.
Take $j=j_0\ell$ with
$j_0\ell\equiv j_p\bmod p^{t_p+v_p(M)}$ for $p\in S$.
These are unit classes for $\ell$ after cancellation.

The number $N-h^2j_0^2$ is nonzero since $|K|>1$ and $\g(K,hj_0)=1$.
There is one more condition, needed to apply the avoidance lemma.
At every prime outside $S$ dividing this difference require also $\ell\equiv2\bmod p$.
Choose $\ell$ prime above $S$ and so large that $J^2\ne N$, by
Dirichlet's theorem. Let $W$ be the largest divisor of $4hjM$ coprime
to $K$ and set $L=2\varphi(W)$, where $\varphi$ is Euler's
totient function. Any prime outside $S$ dividing $L$
divides $\ell-1$, since $S$ is an initial segment and $\ell$ occurs
once. If it also divides $f(1)=4(N-h^2j_0^2\ell^2)$, it divides
$N-h^2j_0^2$, contradicting the choice of $\ell$.

For $k\equiv1\bmod L$, $K^{k-1}\equiv1\bmod W$ clears denominators
and enforces our congruences away from $K$. Indeed $W\mid K^{k-1}-1$,
so at every prime not dividing $K$ the fractional term of
\eqref{matching} is integral and divisible by the local part
of $M$. At $p\mid K$ the omitted
term $NK^{k-1}/(4hj)$ tends to zero $p$-adically. Therefore $m$ is
integral in the required class for large $k$ and $|m|\to\infty$.
Choose such a $k$ by \lref{avoid}.

\stage{Dividing out the norm}
We claim the following norm-one element is integral.
\[
                 \eta=\frac{\alpha^k\gamma}{H^{(k+1)/2}K^k}.
\]
The $H$-part cancels by integrality of $\alpha^2/H,\alpha\gamma/H$,
using $eH\mid J$. The identities
\[
 \bar\alpha^k(\alpha^k\gamma)=(HK)^k\gamma,\qquad
 \bar\gamma(\alpha^k\gamma)=HK^k\alpha^k
\]
show that both multipliers take the numerator into $K^k\mathcal O$.
Since $\bar\alpha^k-(J/e)^k$ is a multiple of $\bar\gamma$ in the
order, $(J/e)^k$ does too. Here $J/e$ is coprime to $K$ even when $K$ is even, since then
$e=2$. B\'ezout first gives $\alpha^k\gamma\in K^k\mathcal O$, and
$\g(H,K)=1$ now gives $\eta\in\mathcal O$. In the embedding with $\sqrt D$ of the sign of
$m$, both $|\alpha|,|\gamma|>|m|/(2e)$ for large $k$, so
$|\eta|\ge(|m|/(2e\sqrt H\,|K|))^{k+1}>1$ eventually.

\stage{Why the two forbidden congruences occur}
Fix $p\mid D$ outside $S$. All the rational denominators in
$\eta$ are units at $p$. In expanding the numerator modulo $p$
we have $(\sqrt D)^2=0$, so only the linear terms can contribute
to the coefficient of $\sqrt D$. That coefficient is
\[
 \frac{m^k+km^{k-1}(m-J)}{e^{k+1}}
       =\frac{m^{k-1}((k+1)m-kJ)}{e^{k+1}}\pmod p .
\]
Since $m^2\equiv N\not\equiv0\bmod p$, its vanishing would imply
$kJ\equiv(k+1)m$ and $k(m-J)\equiv-m$. Squaring the first
identity gives $N(k+1)^2-J^2k^2\equiv0$. Squaring the second
and using \eqref{matching} gives $k^2NK^{k-1}\equiv N$.
These are precisely the two simultaneous congruences excluded
by Lemma~\ref{avoid}.

\stage{Returning to the original order}
In both cases cube the unit if necessary. A half-integral unit $\xi$
outside $\Z[\sqrt D]$ has odd trace $t$, hence
$\xi^3=(t^2-1)\xi-t\in\Z[\sqrt D]$. Raise the integral unit to
$|\GLtwo(\Z/R\Z)|$ if $R>1$ to make its second coefficient divisible
by $R$. As in Section~\ref{prescribing}, we apply the group
order to the matrix of multiplication in the basis $1,\sqrt D$.
The same formula for the group order at each prime power shows
that neither exponent has a prime factor outside $S$.
At $p\mid D$ outside $S$ the second coefficient of $(u+v\sqrt D)^a$
is $au^{a-1}v\bmod p$, still a unit. The powers are nontrivial since only $\pm1$ are real roots of
unity. For $R>1$ the resulting multiplication matrix is the identity modulo $R$. Thus if the result is $a+b\sqrt D$, then
$R\mid b$ and $L=|a|,T=|b|/R$ work for $D_0=R^2D$. Every prime of
$D_0$ outside $S$ divides $D$ and is prime to $R$.
\end{proof}

\subsection{Avoiding the exceptional congruences}\label{avoidance}

It is helpful to see first what goes wrong with a direct count.
For each prime $p$ the two conditions in \eqref{bad} will exclude
at most two residue classes modulo a number which is usually
much larger than $p$. The sum of the resulting densities converges.
However, in an interval of length $X$ even a class of very small
density can contain one integer. Since the polynomial $f$ is
quadratic, its prime divisors can be as large as a constant
times $X^2$. An error of one per prime is then far too costly.
The use of smooth values below removes exactly this difficulty.

\begin{proof}[Proof of \lref{avoid}]
Write $k=1+Ln$ and $G(n)=\pm f(1+Ln)$, choosing the sign so that
the leading coefficient $L^2|N-J^2|$ is positive. Call $n$ bad at
$p\notin S$ if \eqref{bad} holds. We count the $n$ that avoid all bad primes.

\stage{Restricting the size of the prime divisors}
Write $P^+(a)$ for the largest prime factor of a positive integer, with
$P^+(1)=1$. We use the quadratic case of
Ter\"av\"ainen's smooth-value theorem
\cite[Definition~2.8 and Proposition~2.10]{Ter}.
For this fixed quadratic some $\eta_G>0$ satisfies
\begin{equation}\label{smooth}
 \liminf_{X\to\infty}\frac1X
  \#\{1\le n\le X:n\equiv b\bmod Q,\ G(n)>0,\ P^+(G(n))\le n\}
 \ \ge\ \frac{\eta_G}{Q}
\end{equation}
for every fixed $Q\ge1$ and every residue class $b$ modulo $Q$.
Only finitely many $G(n)$ are nonpositive.
We give a proof in Appendix~\ref{app:smooth}, including the
elementary reducible case. In particular when $s=0$ and $BC$ is a
square in Theorem~\ref{mixed}, the branch $b=1$ gives square $N$,
so the discriminant $4NJ^2$ is a square and only that elementary
case is needed. The same $\eta_G$ works for all $Q,b$, although the
threshold in $X$ may depend on them.

\stage{First remove the small primes}
For these primes we can afford to discard every root of $G$,
regardless of the second congruence.
Let $\rho(p)$ count the roots of $G$ modulo $p\notin S$.
If $p\mid L$ there are none by the assumption on $f(1)$.
Otherwise the change of variable is invertible and $f(0)=N$ is a
unit, so $\rho(p)\le2$. Fix $P\ge5$ and put $Q=\prod_{p\le P,\,p\notin S}p$.
Sum \eqref{smooth} over the finitely many classes with $\g(G(b),Q)=1$.
By superadditivity of the lower limit and the CRT, the resulting set
has lower density at least
\[
 \eta_G\prod_{p\mid Q}(1-\rho(p)/p)\ \ge\ c_G(\log P)^{-2}
\]
for a constant $c_G>0$ independent of $P$. Indeed, for $p\ge5$,
$(1-2/p)/(1-1/p)^2=1-1/(p-1)^2$ and we use Mertens' product theorem.

\stage{The remaining primes}
For a large prime it is important to use both congruences.
Once the polynomial congruence fixes a possible value of
$k$ modulo $p$, the exponential congruence gives a further
restriction modulo a divisor of $p-1$. These two moduli are coprime.
For $p\notin S$ let $o_p$ be the multiplicative order of $K\bmod p$.
Each root $k$ of $f\bmod p$ is nonzero, so $K^{k-1}\equiv k^{-2}$
fixes at most one class of $k-1\bmod o_p$. Since $o_p\mid p-1$,
the CRT gives at most two classes for $k$ modulo $po_p$. Each pulls
back to an empty set or one class for $n$ modulo $q_p$, where
\[
 q_p=\frac{po_p}{\g(L,po_p)},\qquad
 \sum_{p>P,\,p\notin S}1/q_p\ll_{K,L}P^{-1/3}.
\]
Here $\ll_{K,L}$ denotes an upper bound up to a constant
depending only on $K,L$. To prove the estimate, group the primes
into intervals $(H,2H]$ with $H=P,2P,4P,\ldots$. Those with $o_p\le H^{1/3}$ divide the nonzero
product $\prod_{1\le j\le H^{1/3}}|K^j-1|$, whose logarithm is $O_K(H^{2/3})$.
There are $O_K(H^{2/3})$ such primes. Use $q_p\ge H/L$ for these and
$q_p\ge H^{4/3}/L$ for the others, then sum over dyadic intervals.

\stage{Comparing the two estimates}
We now see the point of uniformity in \eqref{smooth}. We must
be free to increase $P$, and hence the modulus $Q$, without
losing control of $c_G$. For the retained $n\le X$, smoothness forces every bad $p$ to satisfy
$P<p\le n\le X$. The number lost is at most
\[
  2\sum_{\substack{P<p\le X\\p\notin S}}(X/q_p+1)
       \ll_{K,L} XP^{-1/3}+X/\log X .
\]
Subtract this loss, divide by $X$ and take the lower limit for fixed $P$.
The resulting lower bound $c_G(\log P)^{-2}-C_{K,L}P^{-1/3}$ is positive
for large $P$. Search the progression above any bound, skipping the at
most two zeros of $f$ and testing the primes of $|f(k)|$ outside $S$.
No effective threshold in \eqref{smooth} is needed.
\end{proof}

\par\ifdim\pagetotal>.64\textheight\clearpage\else\Needspace{15\baselineskip}\bigskip\fi

\section{Changing contact orders and the spherical cases}\label{three}

It remains to treat rows E and F. All three directions are active,
all three minima are at least two, and $\sigma\ge1$. We begin
with an argument common to both rows. It explains why the method
can handle a union such as $3\nn\cup4\nn$ even though the simplest
geometric constructions produce multiples of a single integer.

\subsection{Why enlarging an order set helps}

Return to $x^3u^4+y^3=z^3$ with pairwise coprime variables.
Suppose for a moment that we could ignore the restriction
$H_1=3\nn\cup4\nn$ at ordinary primes. It would then be easy
to find ratios, since the other two terms need only be cubes.
The question is whether a ratio obtained this way can be used
to find one satisfying the original restriction.

Take an order $h$ at the first marked point which fails that
restriction. If we could increase $h$ by $3j$ with $j\equiv h\bmod4$,
the result would be a multiple of four. For instance, order one
could become four, and order two could become eight. The real
difficulty is to do this at several primes at once, while keeping
all previously acceptable orders and controlling any new prime
factors. The next lemma states just the freedom we need.

Write
\[
             s_1(t)=t,\qquad s_2(t)=t-1,\qquad s_3(t)=1/t .
\]
Thus contact of order $h>0$ with the $i$-th marked point means
$v_p(s_i(t))=h$. We prove the lemma in Section~\ref{disc} for
spherical signatures and in Section~\ref{ellraise} for elliptic
signatures.

\begin{auxlemma}[Changing contacts]\label{contacts}
From the signature and $S$ one can compute a finite set
$S^*\supseteq S$ with the following property. Copy the ordinary
tests to the new exceptional primes $S^*\setminus S$. Suppose
$t\in\Q\setminus\{0,1\}$ lies in the given real interval and
passes the tests at $S^*$. Choose a nonempty finite set $V$ of
primes outside $S^*$ where $t$ has contacts. For each $p\in V$
let $i_p$ be its marked point, let $h_p$ be its order and choose
an integer $j_p\ge0$.

There are infinitely many rational numbers $t'$ in the same
interval, passing the tests at $S^*$ and arbitrarily close to $t$
at infinity and at the primes in $S$, with the following properties
outside $S^*$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $p\in V$ the contact is still with $i_p$ and its new
order is $h_p+m_{i_p}j_p$.
\item Every other contact of $t$ retains its marked point and order.
\item At any prime where $t$ had no contact, a new contact with
point $i$ has order divisible by $m_i$.
\end{enumerate}
\end{auxlemma}

Only the signature and $S$ enter the choice of $S^*$. This order
of choices is essential for an algorithm, since we must know
which local tests to keep before looking for a ratio.

\begin{proposition}[Raising orders]\label{raising}
Given a spherical or elliptic signature and a finite exceptional set
$S$, one can compute a finite $S^*\supseteq S$ before choosing any
ratio. Keep all tests at $S$ and copy the current ordinary tests at
$S^*\setminus S$. Suppose $H_i$ contains $e$ not divisible by $m=m_i$.
Only at primes outside $S^*$ replace $H_i$ by
\[
               H_i^+=H_i\cup d\nn,\qquad d=\g(e,m)<m .
\]
If even one ratio passing the enlarged tests fails an original test,
there are infinitely many ratios passing all original tests.
\end{proposition}

\begin{proof}
Let $t$ be a ratio which passes the enlarged tests and fails
some original test. Let $V$ consist of all the primes where it
fails. This set is finite because each such prime divides
$T_1T_2T_3$, and it is disjoint from $S^*$ by construction.
At each $p\in V$ the order $h_p$ belongs to $d\nn$ and the
marked point is $i$. Choose $j_p\ge0$ solving
\[
                           h_p+mj_p\equiv0\pmod e .
\]
Solvability follows from $d=\gcd(e,m)\mid h_p$.
Lemma~\ref{contacts} makes all the changes simultaneously.
The altered orders are multiples of $e$, which the original
$H_i$ allows by \eqref{multiples}. The new contacts are allowed
for the same reason, since their orders are multiples of the
corresponding minima. All other requirements are preserved.
\end{proof}

\subsection{Why the recursion terminates}\label{recursion}

Let $R$ and $R^+$ denote the sets of ratios before and after this
one enlargement. Certainly $R\subseteq R^+$. Proposition~\ref{raising}
shows that if the containment is strict, then $R$ is infinite.
In other words,
\[
          R=R^+\qquad\text{or}\qquad R\ \text{is infinite}.
\]
In particular, if the enlarged set is empty or finite it is the
exact answer. If it is infinite then so is the original set.
We need never search an infinite family for a ratio which violates
an old condition.

To repeat the step we use $S^*$ as the new exceptional set.
A direction with minimum $m$ is pure precisely when $m$ divides
all the generators of all its monoids. If it is impure, one of
the generators can serve as $e$. The enlarged set again satisfies
\eqref{multiples} and its minimum is $d$, a proper divisor of $m$.
Consequently each change at least halves the product $m_1m_2m_3$.
There can be at most $\lfloor\log_2(m_1m_2m_3)\rfloor$ changes,
where the minima in this bound are the original ones.

The process ends with a minimum one or with pure order sets.
As soon as any change has been made, $\sigma$ is strictly greater
than one. Thus even a problem which starts in row F ends in C or
pure E if it starts with an impure direction. To describe all
ratios we impose the original tests on the final families, including
the old tests at primes which became exceptional during the process.

\subsection{The geometry behind the change of orders}\label{sphere}

To increase an order by a multiple of $m_i$, we look for a map
$\pi$ to the projective line which locally has the form
\[
                          s_i\circ\pi=v^{m_i}.
\]
Changing the local parameter $v$ to $p^jv$ then increases the
order by exactly $m_i j$. The index $m_i$ is called the
\emph{ramification index} at the point in question. We want this
same index at every point above the $i$-th mark and no ramification
elsewhere.

Suppose the source is a smooth curve of genus $g$ and the map
has degree $D$. There are $D/m_i$ points over the $i$-th mark.
The Riemann--Hurwitz formula would give
\[
       2g-2=-2D+\sum_{i=1}^3(D/m_i)(m_i-1)=D(1-\sigma).
\]
This explains the division between E and F. When $\sigma>1$ we
must have $g=0$ and $D=2/(\sigma-1)$. When $\sigma=1$ we need
a curve of genus one. In the rest of this section we construct
the genus-zero maps and show how to use them.

\stage{The spherical maps}
Let $\Qbar$ be an algebraic closure of $\Q$. Write $\PP^1$ for the projective line, with affine coordinate $z$
and an additional point $\infty$. Table~\ref{tab:covers} gives
a rational function $\pi(z)$ over $\Q$ for each spherical signature.
In the table $S_n$ is the group of permutations of $n$ letters,
and $A_n$ is its subgroup of even permutations.
The deck transformations of $\pi$ are the fractional linear transformations
$g$ over $\Qbar$ with $\pi\circ g=\pi$. We denote their group by
$\Gamma$ and its order by $n_\Gamma$.
\begin{table}[ht]
\centering\small
\renewcommand\arraystretch{1.3}
\begin{tabular}{@{}cccl@{}}
\toprule
Signature & $\Gamma$ & $n_\Gamma$ & $\pi(z)$\\
\midrule
$(2,2,k)$ & dihedral & $2k$ & $\dfrac{(z^k+1)^2}{4z^k}$\\[1.2ex]
$(2,3,3)$ & $A_4$ & $12$ & $\dfrac{(z^6-20z^3-8)^2}{64(1-z^3)^3}$\\[1.2ex]
$(2,3,4)$ & $S_4$ & $24$ & $-\mathfrak t_4^2/(108\,\mathfrak f_4^4)$\\
$(2,3,5)$ & $A_5$ & $60$ & $\mathfrak t_5^2/(1728\,\mathfrak f_5^5)$\\
\bottomrule
\end{tabular}
\caption{Galois covers for the spherical signatures, in the order $0,1,\infty$. The last two
rows use Klein's invariant forms, dehomogenized at $(z:1)$.}\label{tab:covers}
\end{table}

For the classical covers see \cite{Klein} and \cite[Table~3]{Arango}. We use the sign
$1-z^3$ in the tetrahedral denominator to put the nonzero finite branch value at $1$.
For the third row, Klein's octahedral forms are
\[
 \mathfrak f_4=st(s^4-t^4),\qquad \mathfrak h_4=s^8+14s^4t^4+t^8,\qquad
 \mathfrak t_4=s^{12}-33s^8t^4-33s^4t^8+t^{12},
\]
with $\mathfrak h_4^3-\mathfrak t_4^2=108\,\mathfrak f_4^4$,
and his icosahedral forms are $\mathfrak f_5=st(s^{10}+11s^5t^5-t^{10})$ and
\[
\begin{aligned}
 \mathfrak h_5&=-(s^{20}+t^{20})+228(s^{15}t^5-s^5t^{15})-494s^{10}t^{10},\\
 \mathfrak t_5&=s^{30}+t^{30}+522(s^{25}t^5-s^5t^{25})-10005(s^{20}t^{10}+s^{10}t^{20}),
\end{aligned}
\]
with $\mathfrak t_5^2+\mathfrak h_5^3=1728\,\mathfrak f_5^5$. Thus in the third row
$\pi-1=-\mathfrak h_4^3/(108\mathfrak f_4^4)$, and in the fourth $\pi-1=-\mathfrak h_5^3/(1728\mathfrak f_5^5)$.
In the first two rows subtraction of $1$ gives, respectively,
\[
 \pi-1=\frac{(z^k-1)^2}{4z^k},\qquad
 \pi-1=\frac{[z(z^3+8)]^3}{64(1-z^3)^3}.
\]
There is no cancellation in the first two rows, including at infinity after homogenization.
For the last two it suffices by the identities to check that $\mathfrak f_j$ and
$\mathfrak h_j$ have no common zero. This is clear on the coordinate axes. Away from them,
$s^4=t^4$ gives $\mathfrak h_4=16t^8$, and at a zero of $\mathfrak f_5$ the ratio
$u=s^5/t^5$ satisfies $u-u^{-1}=-11$, giving
$\mathfrak h_5/(s^{10}t^{10})=-(u^2+u^{-2})+228(u-u^{-1})-494=-3125$.

Thus in each row the map has degree $D=2/(\sigma-1)$ and the three homogeneous fibre forms are
$m_i$-th powers up to scalars. Each fibre therefore has at most $D/m_i$ distinct
points. Their total contribution to Riemann--Hurwitz is at least
$D(3-\sigma)=2D-2$, so equality holds in every fibre. This proves the claimed
indices for all $k$ and all three exceptional signatures. The program
\texttt{covers.py} in the supplement~\cite{GrechukGoComputations}
also checks the polynomial identities.

It remains to see that the deck transformations act simply
transitively on every fibre away from the three marks.
Over $\C$, continuation around the three marks gives permutations
of the $D$ sheets of the cover. They have orders $m_1,m_2,m_3$,
their product is the identity and they act transitively because
the source is connected. The group they generate is a quotient of
the spherical triangle group of order $D$ \cite[Table~2]{Arango}.
A transitive group on $D$ letters has at least $D$ elements,
so its order is exactly $D$ and the action is regular. Thus the
cover is geometrically Galois and $n_\Gamma=D$.

For other orderings of a signature we compose with the fractional linear map that permutes
$\{0,1,\infty\}$ accordingly. In the dihedral case $\Gamma$ is generated by $z\mapsto\zeta z$ with
$\zeta$ a primitive $k$-th root of unity and by $z\mapsto1/z$. In general $\Gamma$ is computed by trying the possible images of
three distinct points of the marked fibres and checking the resulting fractional linear maps by
substitution.

\stage{Choosing the good primes}
Choose a finite Galois extension $K/\Q$ over which the deck
transformations and all the points over $0,1,\infty$ are defined.
Write $\pi=\Phi_0/\Phi_3$ with coprime binary forms $\Phi_0,\Phi_3\in\Z[s,t]$ and put
$\Phi_1=\Phi_0-\Phi_3$, so that $\Phi_0$, $\Phi_1$, $\Phi_3$ are the fibre forms over $0$, $1$,
$\infty$. Write the three forms in this order as $c_iD_i^{m_i}$ with $c_i\in\Z\setminus\{0\}$
and $D_i$ primitive squarefree binary forms. Let $S^*$ contain $S$, the primes ramified in
$K$, and all primes dividing
\[
 n_\Gamma\,c_1c_2c_3\,\operatorname{Res}(\Phi_0,\Phi_3)\,\disc(D_1D_2D_3).
\]
Here the discriminant is that of a binary form, so it detects collisions at infinity as well.
Also include the primes below any prime of $K$ where a chosen matrix for an element of
$\Gamma$ has a nonintegral entry or a nonunit determinant. These finite lists are computable
from the signature and $S$.

For any $p\notin S^*$ the resultant preserves the degree on reduction,
and the discriminant keeps the marked preimages distinct.
Since $p\nmid D$, the reduced map is separable and the indices
$m_i$ are prime to $p$. Their contributions to Riemann--Hurwitz
already sum to $2D-2$, leaving no other ramification. The matrix
conditions ensure that all deck transformations act on reduction
as well. In particular, above a ratio which has no contact at $p$,
all points of the fibre are defined over an unramified extension
of $\Q_p$, by Hensel's lemma.

\subsection{Putting a rational point above the given ratio}\label{twist}

The map in Table~\ref{tab:covers} need not have a rational point
above a prescribed rational $t$. We can nevertheless make a
rational point available. We keep the same map over $\Qbar$ and
change the way Galois acts on the source. The resulting curve
over $\Q$ is called a \emph{twist}. In genus zero it is a conic.

For a rational $t$ off the marks choose $P\in\pi^{-1}(t)$ over $\Qbar$.
A Galois element permutes the points of this fibre. Since $\Gamma$
acts simply transitively, exactly one deck transformation takes
the conjugate back to $P$. More explicitly, for each
Galois element $\tau$ there is a unique $g_\tau\in\Gamma$ with
$g_\tau\tau P=P$. Hence
\[
          g_{\tau\nu}=g_\tau\,\tau(g_\nu),\qquad \tau*Q=g_\tau\,\tau Q .
\]
Here $\tau(g_\nu)$ means that $\tau$ acts on the coefficients
of $g_\nu$. Indeed both $g_{\tau\nu}$ and $g_\tau\,\tau(g_\nu)$
take $\tau\nu P$ back to $P$, so uniqueness proves the first
identity. The field $L=K(P)$ contains
every conjugate of $P$, since each is a deck translate. It is Galois
over $\Q$ with $[L:\Q]\le D[K:\Q]$, and the cocycle factors through $\operatorname{Gal}(L/\Q)$.

The first identity is the \emph{cocycle law}. It says precisely
that $\tau*(\nu*Q)=(\tau\nu)*Q$. Because every $g_\tau$ preserves
$\pi$, this action is compatible with the usual Galois action on
the target. Its advantage is immediate from the definition,
since every $\tau$ now fixes $P$ under the new action.

\stage{Computing the conic}
We give an explicit descent so that the construction can be
performed for each cocycle on a finite list. Embed the source
line in the plane as the conic $xz=y^2$. The group of fractional
linear transformations, denoted by $\PGL_2$, now acts by ordinary
three by three matrices.
Represent a symmetric matrix $D_0=\left(\begin{smallmatrix}x&y\\y&z\end{smallmatrix}\right)$
by a column $(x,y,z)^{\mathsf T}$ and put $q=xz-y^2$. If
$B$ is an invertible two by two matrix, the action
$D_0\mapsto(\det B)^{-1}BD_0B^{\mathsf T}$ preserves $q$, factors
through $\PGL_2$ and on $q=0$ is equivariant for
$\nu(s:t)=(s^2:st:t^2)$. Let $A_\tau$ be the matrix of $g_\tau$
in this representation. For rows $v\in L^3$ put
\[
 w(v)=\sum_{\eta\in\Gal(L/\Q)}\eta(v) A_\eta^{-1}.
\]
The cocycle identity gives $\tau(w(v))=w(v)A_\tau$. These rows span
$L^3$ over $L$. Indeed, for a primitive element $\alpha$ of $L$
use $v=\alpha^j e_i$ with $e_i$ the standard rows and
$0\le j<[L:\Q]$. Vandermonde inversion recovers each row
$e_i A_\eta^{-1}$ in their span. Take a matrix $B_0$ of three
independent such rows. Then
\[
 C:\ q(B_0^{-1}x)=0,\qquad
 \varphi=B_0\circ\nu,\qquad \psi=\pi\circ\varphi^{-1}
\]
give a smooth conic and a map $\psi:C\to\PP^1$ over $\Q$.
Indeed $\tau(\varphi)=\varphi\circ g_\tau$ and $A_\tau$ preserves
$q$. The original coordinates of rational points of $C$ are precisely
the points fixed by the twisted action. In particular on the twist
through $P$ the point $\varphi(P)$ is rational.

\stage{Two twists of the same map}
Take $k=2$ in the first row of Table~\ref{tab:covers}, $L=\Q(i)$ and $\tau$ complex
conjugation. The cocycle $g_\tau(z)=1/z$ gives
\[
 \varphi(s:t)=(s^2-t^2:i(s^2+t^2):2ist),\qquad
 C_g:\ X^2+Y^2=Z^2,\qquad \psi=Y^2/Z^2 .
\]
Indeed $\tau(\varphi)=\varphi\circ g_\tau$ projectively and $\psi\circ\varphi=\pi$.
Parametrizing the conic gives the familiar ratios $4u^2/(1+u^2)^2$ of Pythagorean
triples. A second cocycle $g_\tau(z)=-1/z$ gives the conic $X^2+Y^2+Z^2=0$ via
$(s:t)\mapsto(s^2+t^2:i(s^2-t^2):2ist)$. This twist is discarded at the real place.

\subsection{Changing a contact on the conic}\label{disc}

We return to the twist through $P$. There are two things to
verify. We must be able to make the desired change at a specified
prime, and we must control all new prime divisors of the resulting
ratio.

\stage{A local parameter with the required power}
Let $p\notin S^*$ and fix an embedding into $\overline{\Q}_p$.
At a contact of order $h>0$ there is a unique preimage $R$ of the mark
with the same reduction as $P$. In an integral coordinate $z$ centred at $R$ we have
$s\circ\pi=z^{m_i}u(z)$, with $s=s_i$ and $u(0)$ a unit, by good reduction of
the fibre forms. After a finite unramified extension, Hensel's lemma
gives an $m_i$-th root of $u(0)$ and then a root $a(z)$ of $u(z)$
in integral power series, since $p\nmid m_i$. Thus
\[
                 v=z a(z),\qquad s\circ\pi=v^{m_i}.
\]
The series for $v$ and its inverse have integral coefficients and are
inverse bijections on the maximal ideal in every further finite extension.

\stage{Why the new point is rational on the twist}
On the twist through $P$, local Galois fixes $R$ under $\tau*$,
since it fixes $P$ and acts compatibly with reduction on the marked fibre.
On the disc of $\tau R$ the two series $v\circ g_\tau$ and $\tau(v)$
have equal $m_i$-th powers. Their quotient is a constant root of unity
$\zeta_\tau$, since a power series ring over a field is a domain. Thus
on the disc of $R$ we have
\[
   v(\tau*Q)=\zeta_\tau\,\tau(v(Q)).
\]
For $j\ge0$ define $P'$ there by $v(P')=p^j v(P)$. The inverse series
puts $P'$ in a finite extension. Since $\tau*P=P$, the transformation
rule gives $v(\tau*P')=p^j v(P)$. Uniqueness gives $\tau*P'=P'$.
Thus $P'$ is rational over $\Q_p$ on the twist, with order $h+m_i j$.

The significance of the factor $p^j$ is that it is fixed by the
local Galois group. We have changed the depth in the disc without
changing the transformation law of its parameter.

\stage{Controlling new contacts}
At a prime with no contact, every point of the fibre over $t$ is
unramified by \'{e}taleness and Hensel's lemma. The inertia group, which fixes every unramified extension, therefore fixes $P$
and has $g_\tau=1$. At such a prime a rational point on the twist has
unramified original coordinates, so any new contact has order divisible
by the corresponding $m_i$ by the local formula above.

Use $\varphi(P')$ as target on $C$ at every prime in $V$
from Lemma~\ref{contacts}. At $S^*$, the other
contacts and the real place, stay close to $\varphi(P)$. These are finitely many
open conditions. Since $C(\Q)$ contains $\varphi(P)$, weak approximation on
$\PP^1$ gives infinitely many points satisfying them. Here we identify $C$
with $\PP^1$ by projecting from its rational point and apply weak
approximation to the resulting parameter. We can avoid any given
finite list of points by shrinking the real interval. Fibres are finite,
so this proves the spherical part of Lemma~\ref{contacts}.

\subsection{Deciding a pure spherical problem}\label{pureSphere}

The construction so far used a ratio to choose a twist. For a
decision procedure we have to reverse this order. We shall list
finitely many twists before knowing whether any ratio exists.
The key is that the divisibility of all ordinary contact orders
forces a bound on the ramification of $L=K(P)$.

Copy the ordinary tests to $S^*\setminus S$. If $m_i\mid h$ at a
contact outside $S^*$, every $m_i$-th root of $s(t)$ is unramified
by Hensel's lemma after removing $p^h$. The inverse series then shows
that $P$ is unramified there too. Hence $L$ is unramified outside $S^*$.

\stage{A finite list of number fields}
For $n=[L:\Q]\le D[K:\Q]$, Serre's different bound
\cite[III, \S6, Remark 1 after Proposition 13]{Serre} gives
$v_p(\operatorname{disc}L)\le n(1+\lfloor\log_p n\rfloor)$
by summing $f(e-1+e v_p(e))$ over local factors of index $e$ and residue
degree $f$. Put $B_n=\prod_{p\in S^*}p^{n(1+\lfloor\log_p n\rfloor)}$.
By Pazuki--Widmer \cite[Lemma 7.1]{PW}, $L$ has an integral generator
$\alpha$ with $\prod_\sigma\max(1,|\sigma\alpha|)\le|\operatorname{disc}L|$,
over all embeddings. The elementary symmetric functions of its conjugates
are then bounded by $2^n B_n$. Enumerate monic irreducible integral
polynomials of degree $n$ within this bound and retain the Galois fields
containing $K$ with the required ramification. List maps
$\operatorname{Gal}(L/\Q)\to\Gamma$, check the cocycle law and descend.
This includes every twist needed above. Conversely, inertia outside
$S^*$ acts trivially on $L$, so rational points on these twists have
unramified original coordinates and pass the pure tests off the marks.

\stage{Testing each conic}
Decide each conic by Hasse--Minkowski \cite{SerreCourse}. For a diagonal integral form
only infinity and primes dividing twice the coefficient product need
testing. At any remaining prime the reduction is a smooth conic
over a finite field, hence has a point, which lifts by Hensel's lemma. If soluble, find a point by search and parametrise. Test the real interval and each open condition
at $S^*$ separately on the parameter line, omitting marked fibres.
Weak approximation gives infinitely many values exactly when all
tests succeed on one conic. The successful parametrisations with
these tests give every ratio.

Thus a pure spherical problem has either no ratios or infinitely
many. The same dichotomy holds for every nonpure problem in E or F
by the recursion, which ends in C or pure E.

The argument uses a special feature of the spherical case. Once
the conic has a rational point, its rational points approximate
independent local choices. On a curve of genus one the rational
points can be finite, and even an infinite group of rational points
can have a proper closure in a product of local groups. We address
both possibilities next.

\par\ifdim\pagetotal>.64\textheight\clearpage\else\Needspace{15\baselineskip}\bigskip\fi

\section{Elliptic curves and the decision procedure}\label{ell}

The signatures in row F call for two different uses of an elliptic
curve. If the order sets are pure, we need to find all rational
points satisfying the local tests on each of finitely many curves.
If an order set is impure, Lemma~\ref{contacts} starts us with a
point. In that situation we can do everything we need by taking
multiples of this one point. In particular, only the first use
requires the rank formula.

\subsection{One power class records all three orders}\label{models}

Consider first the signature $(3,3,3)$. The function $t(t-1)$ has
zeros of order one at $0$ and $1$ and a pole of order two at
$\infty$. Thus at a prime where $t$ has a contact of order $h$,
the valuation of this function is $h$ or $-2h$. Either valuation
is divisible by three exactly when $h$ is divisible by three.
Consequently one cube class records the three divisibility tests.

Similar choices work for the other signatures. In the following
table $c\in\Q^\times$ is a parameter, $E_c$ is the elliptic curve
with the indicated affine equation, and $O$ is the point at
infinity, used as the group identity. The fourth column gives the
rational map $\pi_c:E_c\to\PP^1$, written $t=\pi_c(X,Y)$, and
$k$ denotes its degree.
\[
\parray{1.25}
\begin{array}{c|c|c|c|c}
 (m_1,m_2,m_3)&k&E_c&t&F(t)\\ \hline
 (3,3,3)&3&Y^2=X^3+16c^2&(Y+4c)/(8c)&t(t-1)\\
 (2,4,4)&4&Y^2=X^3+cX&(X^2+c)/c&t^2(t-1)\\
 (2,3,6)&6&Y^2=X^3+c&Y^2/c&t^3(t-1)^2
\end{array}
\]

Here is how to read the table in both directions.
For $t\in\Q\setminus\{0,1\}$ take $c=F(t)$. A rational point
above $t$ in the respective rows is
\begin{equation}\label{points}
 (4c,4c(2t-1)),\qquad (c/t,c),\qquad (t(t-1),t^2(t-1)).
\end{equation}

Conversely, for a point on $E_c$ away from the marked fibres the
three rows give, respectively,
\[
  \frac{F(t)}c=\left(\frac{X}{4c}\right)^3,\qquad
  \frac{F(t)}c=\left(\frac Yc\right)^4,\qquad
  \frac{F(t)}c=\left(\frac{XY}c\right)^6 .
\]
For example, in the first row
$t(t-1)=(Y^2-16c^2)/(64c^2)=X^3/(64c^2)$.
In the second row use $t-1=X^2/c$ and $Y^2=cXt$,
and in the third use $Y^2=ct$ and $X^3=c(t-1)$.
Replacing $c$ by $a^kc$ for $a\in\Q^\times$ corresponds to
$(X,Y)\mapsto(a^2X,a^3Y)$ and preserves the ratio $t$.
Thus it is enough to keep one representative of each $k$-th
power class of $c$.

Write $F(t)=t^u(t-1)^v$ in the chosen row. The three multipliers
of the contact order $h$ in $v_p(F(t))$ are $u,v,-(u+v)$.
They are $(1,1,-2)$, $(2,1,-3)$ and $(3,2,-5)$ in the three rows.
In every case we obtain
\begin{equation}\label{eq:powercontact}
       k\mid v_p(F(t))\quad\Longleftrightarrow\quad m_i\mid h
       \quad\text{at a contact with point }i .
\end{equation}
For a pure problem all valuations of $F(t)$ outside $S$ must
therefore be multiples of $k$. Reducing the remaining valuations
modulo $k$ leaves the finite list
\[
                       c=\pm\prod_{p\in S}p^{e_p},
                        \qquad 0\le e_p<k .
\]
Every admissible pure ratio is obtained on one of these curves,
by \eqref{points} and scaling. Conversely, every rational point
of one of them away from the marks already meets all the ordinary
tests. We have only the real and exceptional conditions left to
impose.

\subsection{The points over the three marks}\label{ellram}

We record two facts for later use. The ramification indices on
these curves are exactly the required minima, and every point
above a mark is killed by multiplication by $k$. The second fact
will let us keep that point fixed while moving a nearby one.

After adjoining
$a$ with $a^k=c$, the change $(X,Y)\mapsto(X/a^2,Y/a^3)$ identifies
$E_c$ with $E_1$ and preserves this map and $O$. We record the local
calculation on $E_1$ both in characteristic zero and at $p>7$.
All three equations are smooth at these primes.

\begin{enumerate}[leftmargin=2em,label=\textup{(\roman*)}]
\item On $Y^2=X^3+16$ the points at $0,1$ are $(0,-4),(0,4)$.
At each, $X$ is a parameter. The identity $(Y-4)(Y+4)=X^3$ gives
order three for the corresponding function $t$ or $t-1$.
\item On $Y^2=X^3+X$ the points at $0$ have $X^2=-1$, $Y=0$.
There $Y$ is a parameter and $t=Y^2/X$. The point at $1$ is $(0,0)$,
where $Y$ is a parameter and $t-1=X^2=Y^4/(1+X^2)^2$.
\item On $Y^2=X^3+1$ the points at $0$ have $Y=0$, $X^3=-1$,
with parameter $Y$ and $t=Y^2$. At the points $(0,\pm1)$ above $1$
the parameter is $X$ and $t-1=X^3$.
\end{enumerate}
In each row $O$ is the only pole and has order $k$ for $\pi_1$,
since $X,Y$ have pole orders two and three. This proves the degrees,
the indices, and their preservation on reduction. In these coordinates
the remaining factors are units throughout the corresponding residue
discs. At $O$ this follows also from the expansions of $X,Y$ in the
parameter $-X/Y$, with leading coefficients $1,-1$.

Every marked preimage $R$ is killed by $k$. A finite point with $Y=0$
has order two. The other finite points have $X=0$ on a curve
$Y^2=X^3+B$ and their horizontal tangents meet the cubic with
multiplicity three, so $[3]R=O$. This proves the assertion directly
in each row.

\subsection{Finding generators in the pure case}\label{generators}\label{pureell}

Fix one curve $E=E_c$ from the finite list. By the Mordell--Weil
theorem $E(\Q)$ is finitely generated. We first determine its rank
and then find generators. There is an important distinction between
these two steps. A list of independent points of full rank may
generate a subgroup of finite index greater than one, and a missing
coset might contain all the solutions of our local tests.

\stage{Computing the rank}
We use the algorithm of \cite[Propositions~1.3 and~1.5]{Stein}.
The algebraic and analytic calculations give bounds from opposite
directions. A list of $r$ independent rational points gives a lower
bound of $r$ for the rank. A certified nonzero $j$-th derivative
of $L(E,s)$ at $s=1$ gives an upper bound of $j$ for its order
of vanishing, and therefore for the rank by the rank equality
in Section~\ref{results}.

For the lower bound, enumerate tuples of rational points and test
independence modulo torsion by computing the determinant of the
canonical height pairing to increasing precision. Write
$\widehat h$ for the canonical height and $h_x(P)$ for the
logarithmic height of the $x$-coordinate. Explicitly,
$h_x(P)=\log\max(|a|,b)$ for $x(P)=a/b$ in lowest terms with $b>0$,
and $h_x(O)=0$. Our normalization is
\[
         \widehat h(P)=\tfrac12\lim_{n\to\infty}
                         4^{-n}h_x([2^n]P).
\]
Thus a canonical height defined by the limit without the factor
$1/2$ is $2\widehat h$ in our notation. With this conversion the
effective comparison
$|h_x-2\widehat h|\le C_E$ \cite{Sil,CPS} gives
\[
 \left|4^{-n} h_x([2^n]P)-2\widehat h(P)\right|\le4^{-n}C_E .
\]
Polarization gives the entries of the pairing, and a strictly
positive lower bound for its determinant certifies independence.

For the upper bound, compute derivatives with rigorous errors by
the Mellin integral of the associated modular form \cite{BCDT}.
Split it at $1/\sqrt{N_E}$,
where $N_E$ is the conductor, and apply the Fricke involution on the
lower part. The resulting integrals over $[1/\sqrt{N_E},\infty)$
converge exponentially even after differentiation. The computable
coefficients satisfy $|a_n|\le\sqrt n\sum_{d\mid n}1\le2n$,
so truncation errors admit effective upper bounds.

Run the two searches concurrently, increasing the range of points,
the orders of derivatives and the numerical precision. In this way
a zero determinant or a vanishing derivative cannot hold up the
calculation. Independent points of full rank exist, and the
derivative whose order equals the rank is nonzero. Eventually the
bounds meet.

\stage{Passing from full rank to generators}
Let $P_1,\ldots,P_r$ be the independent points found in this way,
and put $\Lambda=\sum_i\Z P_i$. In $E(\Q)\otimes_\Z\R$ every point
can be written as a real combination of the $P_i$. Subtracting
integer multiples of them puts all coefficients in $[-1/2,1/2]$.
Since the square root of the canonical height is a norm on this
space, every coset modulo $\Lambda$ contains a representative
$R$ with
\[
             \sqrt{\widehat h(R)}
                \le \frac12\sum_{i=1}^r\sqrt{\widehat h(P_i)} .
\]
Use a rational upper estimate for the right side. The height
comparison now bounds $h_x(R)$, hence bounds both the numerator
and denominator of $x(R)$. Enumerate all possible rational points
within this bound, including $O$. The resulting finite list
$\mathcal B$ contains a representative of every coset, possibly
with repetitions of cosets. Together with the $P_i$ it generates
$E(\Q)$. When the rank is zero, the same argument lists every
rational point.

\subsection{Which rational points pass the local tests?}\label{ell-local}

When the rank is zero we can simply test the finite list.
Suppose from now on that the rank is positive. Our task is to
determine the closure of the diagonal image of $E(\Q)$ in
\[
                         E(\R)\times\prod_{p\in S}E(\Q_p).
\]
This suffices for existence because the required conditions are
open. We shall obtain the closure as a finite union of products
of local cosets.

\stage{Neighbourhoods of the identity}
After clearing denominators by scaling to an integral model, write $E_j(\Q_p)$ for the formal subgroup at
$O$ of depth $\ge j$, $j\ge2$. In the projective chart $Y=1$ require
both other coordinates to lie in $p^j\Z_p$. For a short
Weierstrass equation $y^2=x^3+Ax+B$, the equation in this
chart is $Z=X^3+AXZ^2+BZ^3$. Thus $Z$ is uniquely determined in the maximal
ideal by $X$ and the parameter is $-X$. The integral formal law at $O$
works even for a nonminimal equation \cite[IV, \S\S1--2]{AEC}.

By the formal logarithm theorem \cite[IV.6.4]{AEC}, $E_j(\Q_p)$ is
isomorphic to $p^j\Z_p$. More generally over a finite extension with
$v_p(p)=1$, the logarithm is an isomorphism onto the corresponding
additive ball at every depth $>1/(p-1)$. Applying this at successive
depths gives preservation of exact depth. Each $E_j(\Q_p)$ is open
of finite index by compactness. Find a positive integer $N$ with
$[N]E(\Q_p)\subset E_j(\Q_p)$ by testing the inclusion for successive
$N$ by field decision, using the algebraic group law on charts.

\stage{How one point supplies an open subgroup}
Choose one of the independent points, say $Q=P_1$.
Take an even $M$ with
$[M]Q\in E_2(\Q_p)$ at all $p\in S$. Read $d_p$ from the valuation of
its parameter. It is finite as $[M]Q\ne O$. The real identity component
$E(\R)^0$ is a circle of index at most two. The real image of $[M]Q$
is nontorsion there. By \lref{density}, in the product of the real
and these $p$-adic groups the closure of the cyclic subgroup generated
by $[M]Q$ is exactly
\[
                  U=E(\R)^0\times\prod_{p\in S}E_{d_p}(\Q_p).
\]

Indeed, in the formal logarithm at $p$, prescribing a sufficiently
small ball in $E_{d_p}(\Q_p)$ specifies the multiplier of $[M]Q$
modulo a power of $p$. The Chinese remainder theorem combines these
finite-place requirements into one arithmetic progression. Its
step is nonzero, so the corresponding step on the real circle is
still an irrational rotation. We can therefore reach any prescribed
real arc while staying in all the chosen balls.

Thus one point already supplies the whole product $U$ in the
closure. The other generators tell us which translates of $U$
are needed. Choose an even $N$ carrying each local group into the
corresponding factor of $U$, using the local computation just
described. Let $G_1,\ldots,G_l$ be the generators found above.
Form the finite set
$\mathcal T=\{\sum_i[n_i]G_i:0\le n_i<N\}$. Then
\[
               \overline{E(\Q)}=\bigcup_{T\in\mathcal T}(T+U).
\]
Indeed the right side is closed and contains every rational point by
coefficient reduction. Conversely each translate is in the closure
by the single cyclic subgroup just constructed.

For each $T$ separately test the real and $p$-adic conditions in the
corresponding local cosets. The real components are effectively
semialgebraic by the real roots of the cubic. Omit the three marked
fibres. The pullbacks are open, so simultaneous success for the same
$T$ gives infinitely many points $T+[jM]Q$ by \lref{density}, hence
infinitely many ratios. For the full description use
\[
               R+\sum_{i=1}^r[n_i]P_i,\qquad
                       R\in\mathcal B,\quad n_i\in\Z ,
\]
and retain precisely those points meeting the tests. Independence makes the parameter vector unique
within a translate. The maps $\pi_c$ have finite fibres.

\subsection{Changing orders by a single multiplication}\label{ellraise}

We now prove the elliptic part of Lemma~\ref{contacts}.
Unlike the pure decision above, here a ratio $t_0$ and a nonempty
set of primes at which to change it are already given. We shall
see that one such contact at a sufficiently large prime forces
the point over $t_0$ to have infinite order.

Take $c=F(t_0)$, with no restriction on the prime factors of $c$,
and take the point $P$ in \eqref{points}. For $n>0$ write
$t_n=\pi_c([n]P)$ whenever the image is off the marks.
The analogue of the substitution $v\mapsto p^jv$ on the sphere
is multiplication by $n$ on the elliptic curve. The exponent
$v_p(n)$ will play the role of $j$.

\stage{The local formula}
At any $p>7$ with a contact of order $h>0$ at mark $i$, choose the
isomorphism with $E_1$ of \sref{ellram} over a finite extension and
write $P_1$ for the image of $P$. There is a unique point $R$ over
the mark with the same reduction as $P_1$. This follows from the
explicit fibres of \sref{ellram}, whose points have distinct reductions.
Over a further finite extension we may take $R$ rational.

On the good model translation by $-R$ identifies this residue disc
with the one at $O$. Its formal coordinate $z$ differs from the
integral local parameter of \sref{ellram} by an invertible power
series with unit linear coefficient, because translation and its inverse
extend over the valuation ring. Hence for $s=s_i$ we have $s\circ\pi_1=z^{m_i}$ times a
unit there. With $v_p(p)=1$, the depth of $P_1-R$ is exactly
\[
                         h/m_i\ \ge\ 1/6\ >\ 1/(p-1).
\]
Its logarithm is nonzero, since $P_1\ne R$ and we are inside the
range of exact depth preservation in \sref{ell-local}. Thus $P$ is nontorsion because $R$
is torsion, and no positive multiple of $P$ maps to a mark.
If $n\equiv1\bmod k$, then $[n]P_1-R=[n](P_1-R)$ since $[k]R=O$.
The logarithm is multiplied by $n$. The result is still in the same
disc, with depth increased by $v_p(n)$, so
\begin{equation}\label{heightchange}
                v_p(s(t_n))=h+m_i v_p(n).
\end{equation}

At any prime without contact for $t_0$ we have $v_p(c)=0$.
Since $F(t_n)/c$ is a $k$-th power, a new contact there has order
divisible by the corresponding minimum.

\stage{Choosing the exceptional primes in advance}
The formula applies wherever $p>7$ and a contact already exists.
At the remaining primes we want $[n]P$ to be close to $P$. We must
choose the prime divisors of the necessary congruence moduli before
we know $c$. The finiteness of the local power classes makes this
possible.

Let $S_0$ be $S$ together with all primes up to $7$, copying ordinary
tests at the added primes. For $p\in S_0$, use a finite set of integral
representatives of $\Q_p^\times/\Q_p^{\times k}$. It suffices to take
valuation from $0$ to $k-1$ and represent units modulo $p^{2v_p(k)+1}$.
The quotient of two units agreeing to this precision is a $k$-th
power by Hensel's lemma at $1$.

Using the procedure of \sref{ell-local}, compute a common
positive integer $N_p$ carrying the local group
of every representative into its formal subgroup of depth two. Put
\[
    S_1=\{q\notin S_0:q\text{ prime},\ q\mid\prod_{p\in S_0}N_p\},
         \qquad S^*=S_0\cup S_1 .
\]
At $S_1$ copy the old ordinary tests. All of this is independent of
the initial ratio $t_0$. No iteration is needed at $S_1$, as \eqref{heightchange}
already applies to all its primes whenever there is a contact.

\stage{Combining the requirements}
Take $t_0$ and the nonempty set $V$ of Lemma~\ref{contacts}.
Every prime of $V$ is greater than seven, so $P$ is nontorsion.
At $p\in S_0$ identify $E_c$ over $\Q_p$ with a representative by scaling.
Then $[N_p]P$ has depth at least two on this model, so
$n\equiv1\bmod N_p p^{a_p}$ puts $[n]P-P$ at depth at least $2+a_p$.
As the tests are open, sufficiently large $a_p$ preserve them and also meet the prescribed neighbourhoods at $S$.

Take the $j_q$ of Lemma~\ref{contacts} and impose
\[
 \begin{aligned}
 n&\equiv1\pmod{\lcm(2,k,\{N_p p^{a_p}:p\in S_0\})},\\
 n&\equiv q^{j_q}\pmod{q^{j_q+1}} &&q\in V,\\
 n&\equiv1\pmod q &&\text{at every other contact outside }S_0.
 \end{aligned}
\]
The first modulus is supported on $S^*$ and the last line is compatible
where they overlap. Thus the CRT gives a progression. By \eqref{heightchange}, all old contacts outside $S_0$
change as prescribed or remain unchanged, including contacts in $S_1$. New contacts
are allowed by \eqref{multiples}. The progression has even step $M$
and odd residue, so $[M]P$ generates a dense subgroup of the real
identity circle. Infinitely many terms meet the open real test in the
component of $P$, even with the additional neighbourhood at infinity. Since $\pi_c$ has finite fibres, their images give
infinitely many ratios with precisely the required behaviour at
the old contacts. This proves the elliptic part of Lemma~\ref{contacts}
and completes the proof of Proposition~\ref{raising}.

\subsection{Completing the algorithm}\label{conclusion}

\begin{proof}[Proof of Theorem~\ref{main}]
Choose a sign and zero pattern as in Section~\ref{ratios}.
For a pattern with at most two surviving terms, the linear
calculation already gives the decision and the full description.
Three nonzero terms of the same sign cannot sum to zero. In the
remaining cases form the ratio problem and use the classification
of Section~\ref{shape}.

In rows A and B the algorithm gives a finite list of ratios.
In C it decides between the empty set and an infinite family.
In D the finite list of signed differences leads either to
finitely many square classes or to the local decision of
Proposition~\ref{prescribed}. In both cases Section~\ref{pell}
describes every ratio.

For E and F apply the recursion in Section~\ref{recursion} until
we have a free direction or pure tests. The changes preserve
emptiness and finiteness, and preserve the entire set whenever
it is finite. For pure E use the conics of Section~\ref{pureSphere}.
For pure F use the elliptic curves of this section. If a relaxation
was made, filter the resulting families by the original tests
as explained in Section~\ref{shape}.

Infinitely many distinct admissible ratios give infinitely many
solutions, because a tuple determines its ratio and every
admissible ratio has a lift. For a finite nonempty set of ratios
the kernel criterion in Section~\ref{lifting} decides whether the
set of lifts is finite. Formula~\eqref{lift} gives all of them.
Restoring the signs and zeros and taking the finite union over
patterns proves the theorem.
\end{proof}

\par\ifdim\pagetotal>.64\textheight\clearpage\else\Needspace{15\baselineskip}\bigskip\fi

\section{Pairwise coprimality and a fixed factor}\label{examples}

We first prove Corollary~\ref{coprime}, which allows all the
variables to vary. We then return to the equation $x^3u^4+y^3=z^3$
discussed immediately after the corollary and show how to obtain
infinitely many pairwise coprime positive solutions with $u=7$.

\subsection{How a greatest common divisor enters the problem}

At a prime $p$, a product $x^au^b$ of powers of coprime integers
can have order $a$ or $b$, but in general it cannot have order
$\gcd(a,b)$. Proposition~\ref{raising} gives us a way to use this
smaller order all the same. We may allow it temporarily, prove
infinitude for the enlarged problem, and then return to the
original one.

\begin{proof}[Proof of Corollary~\ref{coprime}]
Write $X,Y,Z$ for the positive values of $T_1,T_2,T_3$,
respectively. If the variables are pairwise coprime, any prime
divides at most one of them. Hence $X,Y,Z$ are pairwise coprime
and the set of orders allowed in direction $i$ is
\[
             H_i=\bigcup_{a\text{ an exponent in }T_i}a\nn .
\]
Conversely, suppose a reduced triple $X+Y=Z$ passes these tests.
For each $p$ dividing one of the three terms, write its order
there as $ah$ with $a$ an exponent in that term. Give the
corresponding variable the factor $p^h$ and give no other variable
a factor of $p$. This lifts the triple to a solution with the
required coprimality. It therefore suffices to find infinitely many
ratios $X/Z$.

Keep $m_i$ for the \emph{original} minimum in block $i$.
Choose a block with $g_i=1$. If its current minimum is $m>1$,
some original exponent $e$ in this block is not divisible by $m$.
It is still an allowed order, since we have only enlarged the
ordinary order sets. Apply Proposition~\ref{raising} to replace
the minimum by $\gcd(e,m)$. The sum of reciprocals was at least
one to start with and can only increase, so the proposition
continues to apply until the chosen minimum is one.

In the enlarged problem direction $i$ is now unrestricted at
ordinary primes. At every exceptional prime, each direction $j$
still allows all multiples of $m_j$, because at each step we
copied the tests in force at that stage. Let $N$ run through the
positive multiples of the product of all exceptional primes.
If $i=1$, put
\[
          Y=N^{m_2},\qquad Z=(Y+1)^{m_3},\qquad X=Z-Y .
\]
The three numbers are positive and pairwise coprime. At an exceptional
prime $p$, $Y$ is divisible by $p$ and $Z$ and $X$ are both congruent to
one modulo $p$. At any other prime the powers defining $Y$ and $Z$
give allowed orders, and $X$ may have any order. For $i=2$ interchange
$X$ and $Y$, starting with $X=N^{m_1}$. For $i=3$ use
$X=N^{m_1}$, $Y=1$ and $Z=X+1$.

In each case the reduced denominator $Z$ grows strictly with $N$.
To undo a single enlargement, either every ratio already passes
the preceding tests, or one fails them and
Proposition~\ref{raising} gives infinitely many which pass.
Repeating this argument in reverse order proves the corollary.
\end{proof}

When only the first term contains two variables, the conclusion
takes a particularly simple form.

\begin{proposition}[Four pairwise coprime coordinates]\label{example}
Let $2\le a<b$, $\g(a,b)=1$, $c,d\ge2$ and
$1/a+1/c+1/d\ge1$. Then
\[
                          x^a u^b+y^c=z^d
\]
has infinitely many pairwise coprime positive integral solutions.
This uses neither (A) nor (B).
\end{proposition}
\begin{proof}
Apply Corollary~\ref{coprime} to the blocks $(x,u)$, $(y)$ and $(z)$.
\end{proof}

More than two exponents can contribute to the argument. In
\[
                       x^6u^{10}w^{15}+y^3=z^2
\]
no two of $6,10,15$ are coprime. The first order set is
$6\nn\cup10\nn\cup15\nn$. Using $10$ together with $6$ adds
$2\nn$, and using $15$ together with $2$ then adds every order.
The successive signatures are $(6,3,2)$, $(2,3,2)$ and $(1,3,2)$.

\subsection{Keeping the fourth-power factor fixed}

For $x^3u^4+y^3=z^3$ we can ask for just one prime to account
for the extra freedom in the first term. If $u=7$ and the four
variables are pairwise coprime, the order of the first term at
$7$ must be exactly four. All its other prime orders must be
multiples of three. This suggests looking for a point on a single
plane cubic with a prescribed behaviour at $7$.

\begin{corollary}\label{fixedseven}
The equation $x^3u^4+y^3=z^3$ has infinitely many pairwise coprime
positive integer solutions with $u=7$.
\end{corollary}
\begin{proof}
Write the equation as
\[
                A^3+B^3=7C^3,\qquad (A,B,C)=(z,-y,7x).
\]
We seek a primitive integral triple with $A,C>0$, $B<0$,
$v_7(C)=1$ and $7\nmid AB$. The identity $2^3-1^3=7$ supplies
a point $(2:-1:1)$ with the right signs. Its last coordinate
does not yet have the required factor of seven.

To take multiples of this point, use the Weierstrass model
\[
             E\colon Y^2=X^3-432\cdot 7^2,\qquad
             X=\frac{84C}{A+B},\quad Y=\frac{252(A-B)}{A+B}.
\]
The point becomes $G=(84,756)$. On the return journey we use
\[
                   (A:B:C)=(252+Y:252-Y:6X).
\]
Thus we can try successive multiples of $G$, reducing the three
coordinates to coprime integers with $C>0$ each time. At $[14]G$
we obtain the required signs and orders. Substituting
$x=C/7$, $y=-B$, $z=A$ gives
\[
\begin{aligned}
 x&=8582934007540068240641585611855216731,\qquad u=7,\\
 y&=10195450036890114451003127635733250844,\\
 z&=114956672822032976123925263775509445115 .
\end{aligned}
\]

This one calculation can be checked independently of the group
law by substitution and the Euclidean algorithm.

For infinitude it is convenient to work directly on
$7^4x^3+y^3=z^3$ with origin $O=(0:1:1)$. Let $P=(x:y:z)$
be the point just displayed. This cubic has good reduction at
$13$, and $P$ reduces to $(0:10:10)=O$. The kernel of reduction
is torsion-free by the formal logarithm \cite[IV.6.4]{AEC}.
Since $P\ne O$, the point $P$ has infinite order.

It remains to preserve the signs and the conditions at seven.
The product of the real and $7$-adic point groups is compact.
Choose a convergent subsequence of multiples of $P$, thinning it
so that successive index gaps increase strictly. The differences
of successive terms tend to $O$ in both groups. Adding $P$ gives
infinitely many distinct rational points approaching $P$.

For all sufficiently close points the ratios $x/z$ and $y/z$
are positive and are $7$-adic units. Clear denominators and choose
primitive integral coordinates with $z>0$. The three coordinates
have the same order at seven, hence order zero. Any other prime
dividing two of them would divide the third by the equation.
We obtain pairwise coprime positive quadruples with $u=7$, as
claimed.
\end{proof}

\clearpage

\section{Small gaps and twelve equations}\label{sec:twelve}

Consider the equation
\[
                         x^3y^2=z^3-1.
\]
If neither $x$ nor $y$ vanishes, then $|z^3-1|$ is powerful.
Thus, except at the smallest values of $z$, we are looking for a
powerful number at distance one from a cube. For $z>0$ the
powerful number is the smaller of the two, whereas for $z<0$ it
is the larger. In fact, only the second possibility occurs
when $xyz\ne0$. The two gaps
\[
                 3^2-2^3=1,\qquad 2^3\cdot39^2-23^3=1
\]
will give all the solutions with three nonzero coordinates.

The equation is one of twelve three-monomial equations from
\cite{GrechukBook} appearing in Tables~9, 11 and~12 of
\cite{GrechukList}. A single result about small gaps will do
most of the work for nine of them. It even applies to equations
such as $y(x^3-z^2)=z$, where at first sight no two of the
terms are close.

\subsection{The gap theorem and the list of solutions}

Call a positive integer \emph{$k$-full} if every prime dividing
it occurs to order at least $k$. Thus $2$-full means powerful,
every positive cube is $3$-full, and $1$ is $k$-full for every
positive integer $k$.

\begin{theorem}[Small gaps]\label{thm:gaps}
Let $M$ be $3$-full and $N$ powerful. Then
\[
 0<|M-N|\le2\quad\Longleftrightarrow\quad
 (M,N)\in\{(8,9),(12167,12168),(27,25)\}.
\]
Moreover $Z^2+3$ is never $3$-full for $Z\in\Z$.
\end{theorem}

Notice the order of the two entries. The two pairs at distance
one both have $M<N$, and the only pair at distance two has $M>N$.
Thus the classification at distance one answers Erd\H{o}s
problem \#366, which asks whether a powerful integer can have a
$3$-full successor, in the negative.

\stage{The unit gap and the larger gaps}
Two earlier papers give the same unit-gap conclusion. DeLise
\cite{DeLise366} pairs frequencies at two and three to obtain
$M<2^{98.65}$ under the spectral and local hypotheses stated there.
For $g=|M-N|>0$, the author of \cite{Justin366} uses a cover of
degree $48$ and one embedding of $\Q(\sqrt3)$ to deduce
\[
        \max(M,N)<\min\{2^{88}g^{31.702},\,2^{84}g^{32.113}\}
\]
from the spectral inequality. At $g=1$ both bounds fall within
the range of earlier searches \cite{Jain366,Cameron366}.

Our interest is in extending the calculation to distance two
and to squares at distance three. We follow \cite{Justin366} in the
choice of cover and embedding. We keep the contributions of primes of
orders four and five separate throughout the height comparison.
The resulting weights restrict the part of the search above $2^{104}$
and make it possible to finish both calculations. Appendix~\ref{sec:gaps12}
gives the proof for all three distances, including its own search
at distance one.

We use the equation numbers of \cite[version 12, pp.~7--8]{GrechukList}
in the left column of Table~\ref{tab:twelve}. A number shared by
several equations is printed only once. The right column points
to the part of Appendix~\ref{app:searches} which establishes
the estimate needed in each case. We give the elementary
reductions from these estimates to the individual solutions below.

\begin{theorem}\label{thm:twelve}
Table~\ref{tab:twelve} gives all integer solutions of the
three-monomial equations in Tables~9, 11 and~12 of
\cite{GrechukList}. None of the twelve equations has a solution
in strictly positive integers.
\end{theorem}

In particular this answers Problem~7 of \cite[p.~8]{GrechukList}
for all four equations of length eight, numbered (8a), (8b),
(9) and (10). The other equation in Table~9 of that list,
$y(x^3-z^2)=x+1$, has four terms.

\begin{table}[!ht]
\centering
\caption{The twelve solution sets in the order $(x,y,z)$. Here $t$ runs
through $\Z$. Paired signs in one triple are linked and $\varnothing$
denotes the empty set.}\label{tab:twelve}
\small\renewcommand{\arraystretch}{1.29}
\newcommand{\toNote}[1]{\hyperref[sec:#1]{\textsf{\bfseries\ref*{sec:#1}}}}
\newcommand{\subrow}[1]{\rowcolor{teal!7}\multicolumn{4}{@{}l@{}}{\strut\quad\color{teal}\sffamily\bfseries #1}}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllc@{}}
\toprule
No. & Equation & All solutions & Proof\\
\midrule
\subrow{Table 9\quad Explicit descriptions}\\[2pt]
(8a) & $y(x^3-z^2)=z$ & $(t,0,0),\ (0,t,0),\ (0,\pm1,\mp1)$ & \toNote{gaps12}\\
 & & $(2,\pm3,\mp3),\ (46,\pm39,\mp312)$ &\\[3pt]
(8b) & $x^2y^2+x=z^3$ & $(t^3,0,t),\ (0,t,0),\ (-1,\pm1,0)$ & \toNote{gaps12}\\
 & & $(-1,\pm3,2),\ (-8,\pm39,46)$ &\\[3pt]
(9) & $y(x^3-z^2)=x$ & $(0,t,0),\ (0,0,t)$ & \toNote{gaps12}\\
 & & $(\pm1,1,0),\ (2,-2,\pm3)$ &\\[3pt]
(10) & $x^3y^2=z^3-1$ & $(t,0,1),\ (0,t,1),\ (-1,\pm1,0)$ & \toNote{gaps12}\\
 & & $(-1,\pm3,-2),\ (-2,\pm39,-23)$ &\\[4pt]
\subrow{Table 11\quad Finite nonempty sets}\\[2pt]
(19) & $x^3y^2=z^3+2$ & $(1,\pm1,-1),\ (-1,\pm5,-3)$ & \toNote{gaps12}\\
 & $x^3y^2=2z^3+1$ & $(1,\pm1,0),\ (-1,\pm1,-1)$ & \toNote{binomials}\\
 & $x^4y^3=z^2+1$ & $(\pm1,1,0)$ & \toNote{gaps12}\\
 & $x^3y^2=z^4+1$ & $(1,\pm1,0)$ & \toNote{gaps12}\\[4pt]
\subrow{Table 12\quad Nonexistence}\\[2pt]
(24) & $x^3y^2=z^3+6$ & $\varnothing$ & \toNote{binomials}\\
 & $x^4y^3=z^2+3$ & $\varnothing$ & \toNote{gaps12}\\
 & $x^3y^2=z^4+2$ & $\varnothing$ & \toNote{gaps12}\\
 & $x^3y^2=z^4-3$ & $\varnothing$ & \toNote{binomials}\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Recovering the triples from the gaps}

\begin{proof}[Proof of Theorem~\ref{thm:twelve}]
We first record how to recover the two variables in $x^3y^2=N$.
If $N=0$, either variable may vanish and the other is arbitrary.
For $N\ne0$ the equation is soluble precisely when $|N|$ is
powerful. Indeed, put each prime of odd order in $|N|$ into a
squarefree integer $X$. Since every such order is at least three,
$|N|/X^3$ is a square. This gives a unique expression
\[
           |N|=X^3Y^2,\qquad X,Y>0,\quad X\text{ squarefree}.
\]
The two factors can have common primes. In any other expression
the parity of $v_p(x)$ is still that of $v_p(N)$, so
$|x|=Xs^2$ for some positive integer $s$. Cancelling $X^3$ now
gives $s^3\lvert y\rvert=Y$. Thus the complete list is
\begin{equation}\label{eq:powerlift}
              x=\sgn(N)Xs^2,\qquad y=\pm Y/s^3,
                  \qquad s>0,\quad s^3\mid Y .
\end{equation}

\stage{The common source of (8a), (8b) and (10)}
To avoid confusing the coordinates in different rows, write
(10) as $u^3y^2=v^3-1$. For $|v|\ge2$ use
$M=|v|^3$ and $N=|v^3-1|$ in Theorem~\ref{thm:gaps}.
Both unit gaps have $M<N$, so the only possibilities are
$v=-2,-23$. The signed right sides are $-9$ and
$-12168=-2^3\cdot39^2$. Of the remaining values $v=-1,0,1$,
the first gives $-2$, the second gives $-1$, and the last gives
zero. Formula~\eqref{eq:powerlift} and the zero case give exactly
row (10).

Here is why this calculation also answers the first two questions
in the table. The maps of \cite[p.~3]{GrechukList} are
\[
 (u,y,v)\ \longmapsto\ (x,y,z)=
 \begin{cases}
 (uv,y,yu^3)&\text{for (8a)},\\
 (u^3,y,uv)&\text{for (8b)}.
 \end{cases}
\]
Substitution verifies both maps. To invert the first, put
$k=x^3-z^2$. Then $z=yk$ and $x^3=k(1+y^2k)$.
To invert the second, put $k=x$ and obtain $z^3=k(1+y^2k)$.
In each case the two factors are coprime, so they are cubes
$k=u^3$ and $1+y^2k=v^3$ of unique signed integers. This remains
true if one factor vanishes, since the other is then a unit.
The maps are therefore bijective even on the coordinate axes.
For example, the two triples $(46,39,-312)$ and $(-8,39,46)$
are the images of the same triple $(-2,39,-23)$.

\stage{A square next to a 3-full number}
In (9) the case $x=0$ gives $yz^2=0$, hence the two axes
in the table. For $x\ne0$ set $k=x^3-z^2$. Since $x=yk$,
\[
                   z^2=k(k^2y^3-1)=k(u-1),
                         \qquad u=k^2y^3 .
\]
The factors $k$ and $u-1$ are coprime, so their absolute values
are squares. In particular $k^2$ is a fourth power, making
$|u|$ a $3$-full number. If $u=1$ then $k=\pm1$, $y=1$ and
$z=0$. Otherwise $|u|$ and $|u-1|$ are positive and differ by
one. The pair $(12167,12168)$ is excluded since $12168$ is not
a square. The pair $(8,9)$ forces $u=-8$. Now $k^2$ is a fourth
power dividing $8$, and $-9k=z^2>0$, so $k=-1$, $y=-2$ and
$x=2$.

The same observation settles $x^4y^3=z^2+1$. For $z\ne0$ this
would give the impossible orientation $M=N+1$ with $M=x^4y^3$
and $N=z^2$. For $z=0$ we get $(x,y)=(\pm1,1)$.
The assertion about $Z^2+3$ in Theorem~\ref{thm:gaps} rules out
$x^4y^3=z^2+3$ altogether.

\stage{The six remaining binomials}
Suppose $|z|\ge2$ and $|z^3+2|$ is powerful. The unique gap of
two gives $(|z|^3,|z^3+2|)=(27,25)$, hence $z=-3$.
For $|z|\le1$ only $z=-1$ works. If $z\ne0$, neither $z^4+1$
nor $z^4+2$ can be powerful, since none of $8,12167,27$ is a
fourth power. At $z=0$ only the value $1$ is powerful.

There are three binomials left. For $2z^3+1$ the factor two
prevents us from treating $2|z|^3$ as a $3$-full number in
general. For $z^3+6$ and $z^4-3$ the gaps are too large for the
first assertion of Theorem~\ref{thm:gaps}. Appendix~\ref{sec:binomials}
establishes that the only powerful absolute values for $2z^3+1$
occur at $z=-1,0$ and that neither of the other two binomials
has a powerful absolute value. Applying \eqref{eq:powerlift}
completes the table.
\end{proof}

\subsection{What the general algorithm tells us}

The twelve examples illustrate the difference between a proof
of finiteness for the ratios and a feasible search. To locate
them in Section~\ref{classification}, first set aside the zero
coordinates. For $x^3y^2=az^j+b$ the ordinary order sets, up to
permutation, are $2\nn+3\nn$, $j\nn$ and $\{0\}$. For
$x^4y^3=z^2+b$ they are $3\nn+4\nn$, $2\nn$ and $\{0\}$.
In both cases the constant term accounts for the inactive
direction.

In the three equations with shared variables we must subtract
the common order before reading off the excesses. Let $i,j,k$ be
the orders of $x,y,z$ at an ordinary prime, respectively, and put
$H_{a,b}=a\nn+b\nn$. In each line of the following display the
middle column gives the three orders before subtraction and the
last column gives the possible excesses in the same order.
\[
\begin{array}{c@{\qquad}l@{\qquad}l}
 (8\mathrm a)&(3i+j,k,j+2k)&(3\NN,\{0\},H_{3,2})\\
 (8\mathrm b)&(i,2i+2j,3k)&(\{0\},H_{3,2},3\NN)\\
 (9)&(i,3i+j,j+2k)&(\{0\},H_{3,4},2\NN).
\end{array}
\]
For example, in (9) the equality $i=j+2k$ leaves an excess
$3j+4k$ in the second position. The equality $i=3i+j$ forces
$i=j=0$, leaving $2k$ in the third position. Finally $3i+j$
cannot be strictly below $i$, so no positive excess in the
first position is possible.

Thus $\sigma=5/6$ except for the binomials of degree four, where
$\sigma=3/4$. If the largest term is inactive, row A of the
classification applies. Otherwise we are in row B. For the six quartics
of \cite[Table~5]{GGW}, the corresponding calculation is given
in \texttt{six-quartics.md} in the supplement~\cite{GrechukGoComputations}.

To see the size of the resulting bound, take $x^3y^2=z^3+6$
with $z\ne0$. Write $N=|z^3+6|=X^3Y^2$ as above and let
$M=\max(|z|^3,6,N)$. A prime common to $6$ and $z$ would occur
just once in $N$, contradicting powerfulness. The terms are
therefore coprime, and
\[
       \rad(6|z|N)\le6|z|XY\le6M^{5/6}X^{-1/2}.
\]
Input \textup{(A)} of Section~\ref{results}, raised to the power
$492$, gives
\[
                         M^{77}X^{249}\le K_0^{492}6^{498}.
\]
This is enough to prove finiteness. For a calculation we need
much more. The bound $X^4Y<2^{148}$ proved in
Appendix~\ref{sec:binomials} leaves at most one candidate per
lifted residue class as soon as $X\ge2^{22}$.

\clearpage
\appendix

\section{Smooth quadratic values in progressions}\label{app:smooth}

The argument of Section~\ref{avoidance} first chooses a quadratic
$G$, then a modulus $Q$, and finally keeps several residue classes
modulo $Q$. This order of choices is important. In \eqref{smooth}
we need a positive proportion \emph{within each progression} that
does not deteriorate as $Q$ increases. We are free to wait as long
as necessary for the estimate to hold once $Q$ is fixed.

For $n^2+1$, work of Dartyge \cite{Dartyge} and Harman \cite{Harman}
gives positive proportions with smaller prime factors. In particular
Harman obtains the exponent $4/5+\varepsilon$.
Ter\"av\"ainen \cite[Definition~2.8 and Proposition~2.10]{Ter}
treats general quadratics and arithmetic progressions. Here the
exponent can be close to one. What matters is that the lower bound
for the proportion survives every fixed affine substitution.
We give the details using binary quadratic forms and a second moment,
as in \cite{Iwaniec,LO}.

There is a small distinction in the prime average in the sketch
in \cite[\S6]{Ter}. For an irreducible quadratic of discriminant
$D$, the number of roots modulo a prime away from the leading
coefficient and $2D$ is $1+(\frac Dp)$, where $(\frac Dp)$ is the
Legendre symbol. The primes admitting roots have density $1/2$,
but each of them has two roots. The mean root count is therefore one.

We write $A\ll B$ or $A=O(B)$ to mean
$|A|\le cB$ for a constant $c$, indicating permitted dependence
by subscripts. We write $A\asymp B$ when $A\ll B$ and $B\ll A$
for positive $A,B$, and $A\sim B$ when $A/B\to1$.

\subsection{Removing the progression}

Suppose first that $G$ is reducible. Factor it over $\Z$ into
a constant and two linear factors. If a prime $p>n$ divides a
nonzero factor $an+b$, then $|an+b|=jp$ for some integer
$1\le j\le |a|+|b|$. For each $j$ there are only
$O_G(X/\log X)$ possible $n\le X$, by the prime number theorem.
The constant factor and zeros of $G$ affect only finitely many
$n$. We have discarded $o(X)$ integers altogether, which is also
$o(X/Q)$ in each fixed progression. Thus $\eta_G=1$ works in this
case.

For an irreducible quadratic we shall use a slightly stronger
smoothness bound. The key feature of the following proposition
is the absolute constant in front of $x$.

\begin{proposition}\label{prop:quadratic-smooth}
Let $F(z)=Az^2+Bz+C\in\Z[z]$ be irreducible over $\Q$, with $A>0$.
For all sufficiently large $x$ in terms of $F$ there are at least
$10^{-12}x$ integers $1\le n\le x$ for which
\[
             F(n)>0,\qquad P^+(F(n))\le n^{1-1/2000}.
\]
\end{proposition}

Indeed, let $0\le b<Q$ and apply the proposition to
$F(z)=G(Qz+b)$ with $x=(X-b)/Q$. This polynomial is irreducible
because the substitution is invertible over $\Q$. For each $n$
counted by the proposition the integer $m=Qn+b$ satisfies
\[
             m\le X,\qquad P^+(G(m))\le n^{1-1/2000}\le m .
\]
Since $x/X\to1/Q$, we obtain \eqref{smooth} with
$\eta_G=10^{-12}$. The starting point of the estimate may depend
on $G,Q,b$. No error term uniform in a growing modulus is needed.

\subsection{Counting roots of quadratic congruences}

\begin{proof}[Proof of Proposition~\ref{prop:quadratic-smooth}]
We look for two distinct prime divisors $p,q$ of $F(n)$, both
somewhat smaller than $n$, whose product is somewhat larger than
$n$. For $n$ comparable to $x$ the size of $F(n)$ is comparable
to $x^2$. The remaining factor will then be small enough to give
the required smoothness.

We shall choose $p$ from an interval $(M,2M]$ and write
$n=v+\ell p$, where $v$ is a root of $F$ modulo $p$. For a
given $p,v$ there will be fewer choices of $\ell$ than there
are residues modulo $q$. To count the extra divisibility by $q$
we therefore average over the roots as well. We first establish
the distribution estimate that makes this possible.

\stage{Inverses in a residue class}
The connection with inverses will come from completing a primitive
column to a matrix of determinant one. In this appendix $(a,h)$
denotes the greatest common divisor, $\tau(a)$ counts the positive
divisors of $a$, and $\varphi(a)$ counts the units modulo $a$.
For $a\ge2$ put $e_a(t)=\exp(2\pi i t/a)$ and
$S(j,h)=\sum_{u\bmod a}^{*}e_a(ju+h\bar u)$, where the star denotes
units and $\bar u$ is its inverse modulo $a$.
We use the classical Weil--Estermann bound for Kloosterman sums
\cite[Corollary~11.12]{IK},
\[
       |S(j,h)|\le \tau(a)a^{1/2}\gcd(j,h,a)^{1/2}.
\]

Let $\mathbf1_I$ denote the indicator of an interval $I\subseteq[0,1)$
and $|I|$ its length. For an interval $J$ of at most $a$
consecutive integers and a residue $r\bmod L$ we obtain, uniformly
in $L$, the estimate
\begin{equation}\label{eq:inv-discrepancy}
 \sum_{\substack{u\in J,\ (u,a)=1\\ u\equiv r\bmod L}}
 \left({\bf1}_I(\bar u/a)-|I|\right)\ll_\varepsilon a^{1/2+\varepsilon},
\end{equation}
where $0\le\bar u<a$. Indeed, detect the residue by additive characters
modulo $L$. For each such character the normalized Fourier coefficients
modulo $a$ of its restriction to $J$ have absolute sum $O(\log(2a))$,
by the geometric sum bound
$\min(1,1/(2a\|\theta-j/a\|))$ for frequency $\theta$, where
$\|\cdot\|$ denotes distance to the nearest integer.
The indicator of $I$ on the grid modulo $a$ has mean $|I|+O(1/a)$
and coefficients $O(1/|h|)$ for $0<|h|\le a/2$. Complete both sums
using the bound for $S(j,h)$ and
\[
 \sum_{1\le h\le a}\frac{(a,h)^{1/2}}{h}
 \le\sum_{d\mid a}d^{-1/2}\sum_{k\le a/d}\frac1k
 \le \tau(a)(1+\log a).
\]

This proves \eqref{eq:inv-discrepancy}, since the divisor function
and the logarithmic factors are $O_\varepsilon(a^\varepsilon)$
for every $\varepsilon>0$. In particular, detecting the class
modulo $L$ by an \emph{average} of characters costs no factor $L$.

\stage{From roots to binary quadratic forms}
Put $D=B^2-4AC$ and let $R_m$ be the set of roots $0\le v<m$ of
$F$ modulo $m$, of size $\rho(m)$. For all $d\ge1$, $Y\ge2$ we claim
\begin{equation}\label{eq:quad-discrepancy}
 \sum_{\substack{Y<m\le2Y\\d\mid m}}\ \sum_{v\in R_m}
 \left({\bf1}_I(v/m)-|I|\right)\ll_F dY^{9/10},
 \qquad \sum_{Y<m\le2Y}\rho(m)\ll_F Y .
\end{equation}
Here we need a saving over $Y$ in the first estimate, even
after imposing $d\mid m$. To obtain it, associate to a root
the integral binary quadratic form
$[Am,2Av+B,F(v)/m]$ of discriminant $D$, in the convention
$[a,b,c]=aX^2+bXY+cY^2$. Translation of the first variable by an
integer multiple of the second corresponds to changing $v$ by a
multiple of $m$.

We regard two forms as properly equivalent if an integral
change of variables of determinant one carries one to the other.
Take representatives $Q=[a,b,c]$ for the classes of integral
forms of this discriminant that represent positive numbers.
There are finitely many, including imprimitive forms. Indeed,
in the definite case take a primitive first column minimizing $Q$,
complete to determinant one and translate to make $|b|\le a\le c$.
Then $3a^2\le|D|$. In the indefinite case, coprime rational
approximations $s/t$ within $t^{-2}$ of a root of $Q(X,1)$ give
$0<|Q(s,t)|\le\sqrt D+1$ for arbitrarily large $t$, by factorization.
Take $(s,t)$ as first column and again reduce the middle coefficient.
In either case all three new coefficients are bounded.

For each representative take primitive columns $(s,t)$ modulo the
determinant-one stabilizer of $Q$. Complete to a matrix with second
column $(u,w)$ and determinant one. The transformed leading and middle
coefficients are
\[
       E=Q(s,t),\qquad H=2asu+b(sw+tu)+2ctw.
\]
We require $AY<E\le2AY$, $Ad\mid E$, $H\equiv B\bmod 2A$.
The last two conditions depend only on $(s,t)\bmod 2Ad$ since
completions modulo $2A$ differ by a multiple of the first column and
this changes $H$ by a multiple of $2E$. These columns parametrize the
roots in the sum exactly, with $m=E/A$ and $v=(H-B)/(2A)\bmod m$.
Indeed the discriminant determines the last coefficient and the
choices of integral completion differ only by translations.

For $D<0$ take all columns and divide by the order of the finite
stabilizer, which acts freely. For $D>0$ put $L_\pm=2as+(b\pm\sqrt D)t$.
Then $L_+L_-=4aE$. The stabilizer scales the two forms by reciprocal
factors, since interchanging them has determinant $-1$. Its positive
multipliers form a discrete subgroup of $\R_{>0}$, nontrivial by
Pell's equation. Discreteness follows since bounding the multiplier
and its reciprocal bounds the entries of an integral matrix in this
fixed eigenbasis. Explicitly, $j^2-Dk^2=1$ gives the matrix
$\left(\begin{smallmatrix}j-bk&-2ck\\2ak&j+bk\end{smallmatrix}\right)$.
For the generator $\epsilon>1$ take $L_+>0$ and
$1\le |L_+/L_-|<\epsilon^2$, using also $-1$ in the stabilizer.
Thus in both cases $\max(|s|,|t|)\asymp_F\sqrt Y$, proving the
second bound in \eqref{eq:quad-discrepancy}. With either coordinate
fixed the region cuts out a bounded number of intervals.

It remains to locate the root within its period. The determinant
relation $sw-tu=1$ is useful here because it expresses the ratio
of two matrix entries in terms of an inverse.
We may assume $Y$ large, hence $\max(|s|,|t|)\ge2$.
If $|s|\ge|t|$ then
\[
   \frac vm\equiv \frac{H-B}{2E}
      =\frac us+\frac{(b-B)s+2ct}{2sE}
      \equiv-\frac{\bar t}s+O_F(Y^{-1})\pmod1 .
\]
For $|t|>|s|$ the corresponding expression is
$w/t-((b+B)t+2as)/(2tE)\equiv\bar s/t+O_F(Y^{-1})$.
Fix the larger coordinate in absolute value. The error moves at most
$O_F(1)$ inverses across the endpoints, since the inverse residues are
distinct on each interval of one period. Apply
\eqref{eq:inv-discrepancy} in at most $2Ad$ residue classes, reflecting
the interval if needed. Summing over the fixed coordinate gives
$O_{F,\varepsilon}(dY^{3/4+\varepsilon})$, proving the claim.

\stage{A second moment over all moduli}
We now allow $m$ to be composite. This lets us use
\eqref{eq:quad-discrepancy} directly. At the end we can restrict
the nonnegative second moment to prime moduli without paying for
the other moduli individually.

Fix $\delta=1/1000$. Take a power of two $M$ with
$x^{1-2\delta}\le M<2M\le x^{1-\delta}$ and put
$H=\lfloor x/(8M)\rfloor$. Let $\ell$ run over $H\le\ell<2H$
and $q$ over primes in $(x^{3\delta},x^{4\delta})$. For $M<m\le2M$,
$v\in R_m$, define
\[
 Z(m,v)=\sum_{q\nmid m}\sum_\ell
      \left({\bf1}_{q\mid F(v+\ell m)}-\frac{\rho(q)}q\right).
\]
The first term counts successes and the second is the proportion
we would expect from a complete set of residues modulo $q$.
Our claim is that
\[
 \sum_m\sum_{v\in R_m} Z(m,v)^2
          \ll_F MH^2 x^{-\delta}.
\]
Expand the square and separate the terms according as they use
the same prime twice or two distinct primes.
For large $x$ we have $q>H$ and $\rho(q)\le2$.
For fixed $m,v$ each $q\nmid m$ occurs in at most two divisibility
tests with positive answer, and each $\ell$ gives $O_\delta(1)$ such
answers since $x/16\le v+\ell m<x$ and $0<F(v+\ell m)\le x^3$.
Thus terms with the same prime in the square contribute
$O_\delta(H+H^2 x^{-3\delta})=O_\delta(H)$ per $m,v$.
This suffices by \eqref{eq:quad-discrepancy} and $H\gg x^\delta$.

For the other terms the two divisibility conditions need not
involve the same translate of the root.
Fix distinct $q_1,q_2$ and $\ell_1,\ell_2$. Write $W=q_1q_2$ and
restrict to $(m,W)=1$. For $J\subseteq\{1,2\}$ put
$D_J=\prod_{i\in J}q_i$ and take $0\le c<D_J$ with
$c\equiv\ell_i\bmod q_i$ for $i\in J$. Such a $c$ exists by the Chinese remainder theorem. We use
$D_\varnothing=1$ and $c=0$ for the empty subset. Since
$F(v+cm)\equiv F(v+\ell_i m)\bmod q_i$ for $i\in J$, requiring
the divisibilities
for $i\in J$ is equivalent to taking a root $z=v+cm$ modulo $mD_J$
with $z/(mD_J)\in[c/D_J,(c+1)/D_J)$. Conversely, the interval ensures $0\le z-cm<m$, so it
recovers the original representative $v$ without repetition.
Therefore the number of
admissible $(m,v)$ for these divisibilities is
\[
 \left(\prod_{i\in J}\frac{\rho(q_i)}{q_i}\right)
 \sum_{\substack{M<m\le2M\\(m,W)=1}}\rho(m)
       +O_F\bigl(W^2(WM)^{9/10}\bigr).
\]
To see this, insert the coprimality indicator
$\sum_{e\mid(m,W)}\mu(e)$, where $\mu$ is the M\"obius function, and use
\eqref{eq:quad-discrepancy} with $Y=D_JM$ and $d=eD_J$.
The main term follows from multiplicativity after restoring coprimality.
In fact, for $(m,W)=1$ there are $\rho(m)\prod_{i\in J}\rho(q_i)$
roots modulo $mD_J$, and the selected interval has length $1/D_J$.
When the two centred factors are multiplied out, the four main
terms have the same absolute value and signs $+,-,-,+$, so they
cancel. The errors sum to
$O_F(H^2 x^{9/10+32\delta})$ since $W\le x^{8\delta}$ and there
are at most $x^{8\delta}$ prime pairs. Since $9/10+32\delta<1-3\delta$ and
$M\ge x^{1-2\delta}$, this is within the claimed bound.

\stage{Returning to primes and counting distinct integers}
Restrict $m$ to primes $p$. The total error from $Z(p,v)$ is
$O_F(MH x^{-\delta/2})$ by Cauchy--Schwarz. Outside finitely many
primes $\rho(p)=1+\chi_D(p)$ with $\chi_D$ a nonprincipal quadratic
character. The prime number theorem in fixed progressions and partial
summation give
\[
 \sum_{M<p\le2M}\rho(p)\sim\frac M{\log M},
       \qquad \sum_q\frac{\rho(q)}q\longrightarrow\log(4/3).
\]
In the range under consideration $p>q$. Restoring the means
subtracted in $Z$ therefore gives a main term
$H(\sum_p\rho(p))(\sum_q\rho(q)/q)$. The error just obtained is
$o(MH/\log M)$. Thus for all sufficiently large $x$ the number of quadruples
$(p,v,\ell,q)$ with $v\in R_p$ and $q\mid F(v+\ell p)$ is at least
$MH/(16\log x)\ge x/(256\log x)$ per block. There are at least
$\delta\log x/2$ such blocks. Each $n=v+\ell p$ occurs at most
$\delta^{-2}$ times in all, since $F(n)\le x^3$, both primes exceed
$x^{3\delta}$, and $n,p$ determine $v,\ell$. It remains to check why the selected integers are smooth.
Both prime factors are at most $x^{1-\delta}$ and $pq>x^{1+\delta}$,
so $F(n)/(pq)\ll_F x^{1-\delta}$. Both primes and the cofactor are
at most $n^{1-\delta/2}$ for large $x$, since $n\ge x/16$.
We obtain at least $\delta^3x/512>10^{-12}x$ distinct $n$, as required.
\end{proof}

\clearpage

\section{Height bounds and finite searches}\label{app:searches}

Section~\ref{sec:twelve} reduced twelve questions to two finite
calculations. For the first, we must place an upper bound on
a $3$-full number $M$ close to a powerful number, or of the form
$Z^2+3$. For the second, we must bound the factors $X,Y$ of a
powerful value $|az^j+b|=X^3Y^2$. The shape of the bound matters.
For example, an upper bound on $X^4Y$ makes the range for $Y$
decrease rapidly as $X$ increases. This will allow us to replace
a long search in a residue class by a test of a single integer.

Both calculations use the same comparison of heights. The idea
is to construct algebraic numbers $U$ of controlled height which
are very close to twelfth roots of unity at primes of high
multiplicity. A lower bound for the contribution of these primes
will eventually exceed the upper bound coming from the height.
The two applications use different rational functions to produce
$U$. We develop the common estimate first, so that we need only
explain the choice of function and the local computations once
we reach each application.

We derive the two height bounds from the independent-orders inequality
\cite[Theorem~10.2]{Spectral}, its change of coefficients
\cite[Lemma~10.3]{Spectral} and the local calculations in
\cite[\S4.3]{Beal} and \cite[\S\S2, 15]{Progressions}.
We state precisely the form of the inequality needed here, including
its local terms, and derive the estimates for our two covers.
Inputs \textup{(A)} and \textup{(B)} play no role here, and the proof of
Theorem~\ref{main} is independent of this appendix.
All logarithms in this appendix are natural unless a base is
shown. Every terminating decimal in an inequality denotes the
indicated rational number. In particular, the multipliers $A$ in
the table of local gains are exact choices and the rates $r_i$ are
rounded \emph{down}. Section~\ref{cert} gives rational enclosures
for the constants and the margins in the final comparisons.

\stage{Reproducing the finite searches}
The finite searches in Sections~\ref{sec:gaps12} and~\ref{sec:binomials}
form part of the proofs of Theorems~\ref{thm:gaps} and~\ref{thm:twelve}.
The \href{https://github.com/II-eugene-II/three-monomial-equations/blob/aa94b6239a482f5b8878b8417973b2cacc4a02b8/Three-Monomial-Equations-Supplement-v1.0.zip}{computational supplement, version~1.0}~\cite{GrechukGoComputations}
contains the programs and their recorded outputs.
Start with \texttt{supplement/SEARCHES.md}, which lists the ranges
and the commands for each calculation. All file paths below are
relative to the \texttt{supplement} directory. The file
\texttt{MANIFEST.sha256} at the root of the archive gives a checksum
for each of the other files.

\stage{Putting the twelve reference points over a quadratic field}
A \emph{flag} here is a fixed line in a two-dimensional space,
viewed as a point of the projective line. A \emph{mark} is a
point whose height we wish to estimate. We want to compare the
mark corresponding to $U$ with the twelve flags corresponding
to the roots of $U^{12}=1$. The following change of coordinates
makes the flags rational over a small real field.
Put $F=\Q(\sqrt3)$, $\zeta=e^{\pi i/6}$ and
\[
 P_0=\begin{pmatrix}1&\zeta\\1&\zeta^{-1}\end{pmatrix},
 \qquad P(u)=[(u,1)P_0].
\]
Brackets around a nonzero row mean its projective class.
Work in a finite totally imaginary Galois extension $E/\Q$ containing
the data. The nontrivial automorphism of $F(\zeta)/F$ exchanges the rows
of $P_0$ and inverts each twelfth root of unity. Thus all twelve flags
$P(\omega)$, $\omega^{12}=1$, lie in $\PP^1(F)$.
In fact row exchange sends $(\omega^{-1},1)$ to
$(1,\omega^{-1})$, proportional to $(\omega,1)$.

At a complex embedding $\iota$ use the norm $\|r\,\iota(P_0)^{-1}\|_2$ on rows,
and at finite places use the sup norm. Since $\det P_0=-i$, the matrix
is unimodular at all finite places and the Hermitian metrics have
determinant one. They are compatible with complex conjugation.
Thus $h_U=h(P(U))$ is the height of $(U,1)$ with Euclidean norms at
infinity, and every flag has height $\tfrac12\log2$.
More explicitly, for a place $v$ of $E$ above a prime $p$ let
$v(p)=1$ and $n_v=[E_v:\Q_p]/[E:\Q]$. With the sum over all
complex embeddings, our convention is
\[
 h_U=\frac{1}{[E:\Q]}\sum_{\iota:E\hookrightarrow\C}
       \frac12\log(1+|\iota(U)|^2)
          +\sum_p\sum_{v\mid p} n_v\max(0,-v(U))\log p .
\]
When we use several marks we take the arithmetic mean of their
heights, counting the branches of the defining equations with
their multiplicities.

\stage{One evaluated point and two orders of evaluation}
We give the form of the independent-orders theorem used below.
One can think of the order as the number of coefficients of a
local expansion that are read at a given frequency. The first
coefficient after the value is needed only on part of the frequency
axis. This choice determines both the local tests and their cost
at infinity.

Write $d_E=[E:\Q]$, $H=\Gal(E/F)$ and fix $P\in\PP^1(E)$. For
any conjugation-compatible determinant-one Hermitian norms at
infinity the height of a line with nonzero row $r=(r_1,r_2)$ is
\[
 h([r])=d_E^{-1}\sum_\iota\log\|\iota(r)\|_\iota
    -\sum_{p,v\mid p} n_v\min_i v(r_i)\log p .
\]
The product formula makes this independent of the row.
At each finite place take a flag $\alpha_v\in\PP^1(F)$ and
a weight $w_v\ge0$, positive at only finitely many places.
For every $g\in H$ take the line $\Lambda_g=g^{-1}P$, so its
image under $g$, the point at which the test is evaluated, is
always $P$. Its \emph{order profile} is the step function
\[
 a=\mathbf1_{[1/2,1)}+2\mathbf1_{[1,5)},\qquad
 dR=\frac{du}{u^2},\qquad R=\int a\,dR=\frac{13}5,\quad
 R_2=\int a^2\,dR=\frac{21}5 .
\]
Use order zero for $g\notin H$. The stability condition is that
each line $L$ carry at most half of the total mass, where
\[
 M(L)=\sum_{v:\,\alpha_v=L}n_vw_v+
        \frac{R}{d_E}\#\{g\in H:g^{-1}P=L\}.
\]

\stage{The local test}
Fix an embedding $\iota_v:E\hookrightarrow\mathbb C_p$ inducing $v$,
where $\mathbb C_p$ is the completed algebraic closure of $\Q_p$.
We describe the test in valuation units $v(p)=1$, so a weight
expressed in logarithmic units must be divided by $\log p$.
Write $e_p,f_p$ for the ramification index and residue degree of
$F$ at the place below $v$, and $\delta_v$ for the valuation of
the local different of $F/\Q$.

Let $\mathcal O_{\mathbb C_p^\flat}$ be the tilt of the valuation ring.
Multiplicatively its elements are compatible sequences of $p$-power
roots in $\mathcal O_{\mathbb C_p}$. Write $z^\sharp$ for the first
entry and $[z]$ for the Teichm\"uller representative in the Witt ring
$A_{\inf}=W(\mathcal O_{\mathbb C_p^\flat})$.
The Frobenius $\varphi$ sends $[z]$ to $[z^p]$ and Fontaine's
evaluation $\theta$ sends it to $z^\sharp$. When starting with an
algebraic number $b$, we also write $[b]$ for a choice of this lift
with first entry $b$.

For each $u\in[1/2,p/2)$ the frequencies $p^ju$, $j\ge0$, form
one list. Position $j$ is called a \emph{slot}. Its order
$a_j=a(p^ju)$ tells us how many readings to make. The ring and
the evaluation at this slot are
\[
 S_F=A_{\inf}\otimes_{\Z}\mathcal O_F,\qquad
 \theta_j(x\otimes y)=\theta(\varphi^jx)\,\iota_v(y).
\]
The use of $[1/2,p/2)$ instead of $[1,p)$ merely reindexes each
list. A shift of the index acts by Frobenius on the inputs and
the accompanying factor in $du/u^2$ cancels the change in discount.

Here are explicit generators $\xi_j$ of the evaluation kernels.
The factors of $S_F$ are indexed by a place of $F$ above $p$ and
an embedding of its residue field. Use the place below $v$ and
the residue embedding of $\iota_v$ followed by inverse Frobenius
$j$ times. On that factor put
\[
      \xi_j=1\otimes\pi-\varphi^{-j}[\iota_v(\pi)]\otimes1 ,
\]
where $\pi=p$ at unramified primes, $\pi=\sqrt3-1$ at two and
$\pi=\sqrt3$ at three. Set $\xi_j=1$ on the other factors.
Thus two slots use the same factor precisely when their indices
agree modulo $f_p$. These are the local coordinates of
\cite[\S10.2]{Spectral}.

Take a basis matrix $B_v$ over $\mathcal O_F\otimes\Z_p$ whose
first row spans the flag in each factor. Choose a row $\lambda$
for $P$ integral at $v$ with one unit entry. At each slot with $a_j>0$ take the unique algebraic lift $\widetilde\lambda_j$
of this row to $S_F[1/p]/(\xi_j^{a_j})$. Indeed, after inverting
$p$, each entry is a simple root of its minimal polynomial and
lifts uniquely across the square-zero ideal. Write $T_x$ for
a Teichm\"uller element of valuation $x$ at slot zero and
$T_{-x}=T_x^{-1}$, initially for rational $x\ge0$. The inverse
is taken in the quotient with $p$ inverted at the slot being read.
It exists there because the evaluation of $T_x$ is nonzero.
Put $x=uw_v/(2\log p)$.

Start with all columns $y\in S_F^2$. The reading in layer
$i=0,\ldots,a_j-1$ of slot $j$ is
\[
 y\longmapsto\theta_j\left(
  \frac{\widetilde\lambda_j B_v^{-1}
         \operatorname{diag}(T_x,T_{-x})y}{\xi_j^i}\right).
\]
At each step restrict the columns to the common kernel of the
earlier readings. This makes the indicated division possible.
The \emph{pivot} is the minimum valuation of the resulting outputs.
Sum the pivots with weight $p^{-j}$ for slot $j$ and integrate the
sum against $dR$ on $[1/2,p/2)$ to obtain $V_v$. The sum is
independent of the interleaving of slots as long as the layers
within a slot are taken in order. Real shifts are obtained by
continuity \cite[Lemma~10.3 and its proof]{Spectral}.

The correction for contact between the evaluations, in the same
units, is
\[
 S_p=\int_{1/2}^{p/2}
 \sum_{\substack{i<j\\i\equiv j\bmod f_p}}
       \frac{a_i a_j}{2e_p}\,p^{-j}\,dR .
\]
Indeed on a common factor $v(\theta_j(\xi_i))=1/e_p$ for $i<j$,
by the two unequal valuations in the difference. On distinct
factors the kernel generator evaluates to a unit. This is half
the scalar contact in \cite[\S10.2]{Spectral}.

\stage{The inequality and its specialization}
In this notation the one-point case we use of
\cite[Theorem~10.2 and Lemma~10.3]{Spectral} is
\begin{equation}\label{eq:relative-height}
 \sum_{p,v\mid p} n_v\big(G_v^F-w_v h(\alpha_v)\big)
 \le \frac{R}{d_E}\sum_{g\in H} h(g^{-1}P)+\frac{C+D}{4},
 \quad
 G_v^F=\frac{\log p}{2}\left(V_v-S_p-\frac{\delta_vR_2}{4}\right).
\end{equation}
Here $C,D$ are the two explicit integrals evaluated below.
We justify the coefficients, since the fixed-field version of
the theorem in \cite[\S10.5]{Spectral} uses a common real metric.

First, the orders and the evaluated point depend only on $g|_F$.
The change of coefficients in Lemma~10.3 of \cite{Spectral} thus
computes the gain over $F$, with the factor $1/[F:\Q]=1/2$.
Only the identity embedding of $F$ has positive orders, so the
different term involves just one copy of $R_2$.

For the archimedean term an envelope is a step function majorizing
the order at each automorphism and invariant under left multiplication
by products of two complex conjugations. Every complex conjugation
fixes $F$. The orders themselves are therefore admissible envelopes,
and the correction for the difference of order-to-envelope ratios
is zero. Group all intervals at each active $g$ into one class.
This is allowed because they use the same line $\Lambda_g$.
The diagonal terms and the interactions within that class give $C$.
For each conjugation $c$, the reflected pair $g,cg$ is in distinct
classes. Hence the upper bound in the theorem takes the positive
sign on the reflected kernel. In reciprocal coordinates $s,t$
that kernel is $1/(2(s+t))$. Each unordered pair is counted twice
by the arrows $g\mapsto cg$, so the reflection contribution per
active automorphism is
\[
                  D=\frac14\iint_{(0,\infty)^2}
                     \frac{a(1/s)a(1/t)}{s+t}\,ds\,dt .
\]
The count is unchanged by averaging over embeddings. Multiplication
by $|H|/(2d_E)=1/4$ gives the last term in \eqref{eq:relative-height}.

Now specialize to $P=P(U)$, the twelve flags and the norms defined
above. For $g\in H$, $g^{-1}P_0$ equals $P_0$ or its row swap.
Thus $h(g^{-1}P)=h_U$, since conjugation permutes the places and
coordinate exchange preserves the norms on $(U,1)$. Also
$\sum_{p,v\mid p}n_v\delta_v\log p=\tfrac12\log12$ by the discriminant
of $F$. Substituting the flag height $\tfrac12\log2$ gives, under
stability,
\[
 \frac12\sum_{p,v\mid p}n_v\big((V_v-S_p)\log p-w_v\log2\big)
 -\frac{R_2}{16}\log12\ \le\ \frac R2h_U+\frac{C+D}{4}.
\]
Multiplying by $2/R$ gives
\begin{equation}\label{eq:spectral12}
 \sum_{p,v\mid p}n_v
 \frac{(V_v-S_p)\log p-w_v\log2}{R}
 \le h_U+\Phi,\qquad
 \Phi=\frac{5(C+D)}{26}+\frac{21\log12}{104}<-.18158 .
\end{equation}

The constants $C$ and $D$ are respectively the same-side and
reflection terms for our profile. For ease of checking the
numerical margin, put $l=1/5$, $m=1$, $n=2$, $f(t)=t\log t$
for $t>0$ and $f(0)=0$. Write $\Gamma=\gamma+\log(2\pi)$, where
$\gamma$ is Euler's constant. For $C$ an interval $[a_0,b_0]$
of constant order $q$ contributes
\[
 \tfrac{q^2}{2}
 \big(f(b_0)-f(a_0)-f(b_0-a_0)-(b_0-a_0)\Gamma\big).
\]
For each unordered pair of distinct intervals of orders $q,q'$
subtract $qq'/2$ times the integral of $1/|s-t|$ over their product
\cite[\S2]{Spectral}. On $[l,m]$ and $[m,n]$ the orders are two
and one. Using $f''(t)=1/t$ in both kernels yields
\[
\begin{aligned}
 C={}&2\big[f(m)-f(l)-f(m-l)-(m-l)\Gamma\big]\\
     &+\tfrac12\big[f(n)-f(m)-f(n-m)-(n-m)\Gamma\big]\\
     &-f(n-l)+f(m-l)+f(n-m),\\
 D={}&f(2m)-2f(l+m)+f(2l)\\
     &+\tfrac14\big[f(2n)-2f(n+m)+f(2m)\big]\\
     &+f(n+m)-f(n+l)-f(2m)+f(m+l).
\end{aligned}
\]
Thus $C<-4.6142735$ and $D<1.0608781$, giving the stated upper
bound for $\Phi$.

\stage{Checking the stability hypothesis}
We must check that no line carries more than half the total mass
assigned by the comparison. It is enough to check this separately
for the flags and for the marks. For a flag $P(\omega)$ the
contact at $v$ has depth
\[
              e=v(U-\omega)-\min(0,v(U)).
\]
At a place where we assign weight, we select one flag and give it
weight $w_v=Ae\log p$, for a multiplier $A>0$ to be specified.
Its contribution to the flag mass is $n_v w_v$. Other places
have weight zero.
The product formula and the determinant inequality bound each flag mass
by $A_{\max}(h_U+\tfrac12\log2)$, where $A_{\max}$ is the largest
multiplier of contact used below. The sum of the finite contacts in
logarithmic units is $12h_U$ less the archimedean mean of
$\log((1+|U|^2)^6/|U^{12}-1|)$, by factoring $U^{12}-1$.
We check in each application that the total assigned flag mass exceeds
twice the single-flag bound. The marks have $|U|\ne1$, so $P(U)$ is
nonreal and its orbit over $F$ has at least two points, disjoint from
the flags. The mark mass is uniform on this orbit. Thus no line carries
more than half the combined mass.

\stage{The first coefficient at a finite place}
For a large contact to give a useful local term, we need to
control the second reading as well as the first. We record the
rules that will be used for this purpose. The coefficient below
belongs to a first-order expansion in a local ring. In particular
its behaviour at a ramified prime must be computed in that ring.
Use the notation above for slot zero and first work over
$\Z_p$, with kernel generator $\xi=p-[p]$, as in \cite[\S4.3]{Beal}.
In the quotient by
$\xi^2$ with $p$ inverted, write the canonical algebraic lift as
$\widetilde b=[b]+\xi\partial b$. Here $\partial b$ denotes the
evaluated first coefficient. Extend the notation to nonintegral
elements by quotients. For the analogous expansion over the integers of $F$ we use
the symbols $\partial_F$ and $\xi_F$. We specify the relation
between the two generators at the ramified primes below. Compatible choices give
the product rule and make $\partial\log b=(\partial b)/b$ additive
on products. Changing the root system changes $\partial b$ by
a term of order at least $v(b)$. A polynomial relation over $\Z$
on integral elements differentiates modulo integral error, since the
same polynomial on brackets belongs to the integral evaluation kernel.
Unramified integers have integral first coefficient. In particular, a rational unit has integral
logarithmic coefficient, and for $b\in\Q_p^\times$ the latter
coefficient has valuation at least $-1$ by writing $b=p^k b_0$
with $b_0$ a unit. On a tame field
$v(\partial b)\ge v(b)-1$ by expansion over the unramified part
in a prime-to-$p$ root of $p$.

We will use a slightly more precise sum rule. If algebraic terms
$b_i$ sum to zero and all have valuation at least $a\ge0$, then
\[
                        v\Big(\sum_i\partial b_i\Big)\ge a .
\]
Indeed, take $a$ to be the minimum of the valuations. The sum
of the brackets has evaluation zero and is divisible by a
bracket of valuation $a$. After removing that common factor the
sum still has evaluation zero, so it is divisible by $\xi$.
Dividing the original sum by $\xi$ and evaluating proves the rule.
This also justifies logarithmic differentiation of an equality
of nonzero products modulo integral error, after taking account of
the common valuation.

For a selected flag use an integral chart taking the flag
to $(1:0)$. In this chart the primitive row for the mark is
$(1,b')$ with $v(b')=e$. The relevant extra information is a
lower bound for $v(\partial_F b')$.

\stage{How much one contact contributes}
Suppose, for instance, that $e$ is an integer at least three and
$v(\partial_F b')\ge e-1$. We can use the fraction $d=2/3$
of the depth throughout, but if $e\ge4$ we can use $3/4$ instead.
Keeping this improvement is the source of the extra factor in
the bound for $3$-full numbers.

At contact $e$ assign $w_v=eA\log p$ if the relative first
coefficient $\partial_F b'$ has valuation at least $ed$.
Let $u$ now denote the actual frequency of a single slot, and put
$x=u w_v/\log p$, twice the shift at that frequency.
Dropping the conditions from other slots can only decrease the
pivot minima. In the flag chart, write $T$ for a bracket of valuation
$x/2$. The input has coordinates $Ty_1,T^{-1}y_2$. The first
pivot is $\min(x,e)-x/2$. On its kernel,
$T^2y_1+[b']y_2$ is divisible by the kernel generator.
As in the sum rule, the quotient is still divisible by a bracket
of valuation $\min(x,e)$. Also $y_2$ evaluates to valuation at
least $(x-e)_+=\max(0,x-e)$. The second pivot is therefore at least
\[
              \min\{\min(x,e),ed+(x-e)_+\}-x/2 .
\]
Adding, we obtain the lower bound $\min(x,ed,2e-x)$ for a double
slot. With $s=d/A$,
$t=(2-d)/A$, the lower bound per $e\log p$
before scalar charge is
\[
 \begin{aligned}
 &\frac1R\left(\int_{1/2}^1\!\frac{uA}2\,dR+
 \int_1^5\!\min(uA,d,2-uA)\,dR-A\log2\right)\\
 &\hspace{6em}=\frac{A\log(st/5)+2A-2/5-(A/2)\log2}{R}
\end{aligned}
\]
by integrating in turn on $[1,s]$, $[s,t]$ and $[t,5]$.
The following choices have $1<s\le t<5$. The second row consists
of exact rational multipliers, and the last row gives strict
lower bounds for the resulting gains.
\[
\begin{array}{c|ccccc}
d&1/2&2/3&3/4&4/5&1\\ \hline
 A&.3257&.3546&.364&.368&.376\\
 \text{lower bound}& r_2=.096675&r_3=.118886&r_4=.12624&r_5=.12958&r_*=.1354 .
\end{array}
\]

\stage{Changing coefficients at two and three}
The preceding calculation treats a single frequency at a time.
To control the places where no flag is selected we also need an
estimate for a possibly nonintegral first coefficient.
In an integral chart with primitive mark row $(1,b')$ put
$L=\max(0,-v(\partial_F b'))$. In a primitive chart this equals its value on the integral
choice of $U,1/U$, since $P_0$ is unimodular and $F(\zeta)/F$ is
unramified at finite primes. At a flag put $U=\omega r$. A chart
vanishing there has coordinate $\lambda(r-1)/(1+\delta(r-1))$
with $\lambda$ a unit and $\delta$ integral over the same base.
Its relative first coefficient thus has valuation at least
$\min\{v(r-1),v(\partial_F(r-1))\}$ by the product rule.
We spell out the change of first coefficient at the ramified primes
following \cite[\S2]{Progressions}. Take $\pi=\sqrt3-1$ at two and $\pi=\sqrt3$
at three, with polynomial $f=T^2+2T-2$ or $T^2-3$, respectively.
Writing brackets for compatible lifts, the absolute and relative
kernel generators are $\xi=p-[p]$ and $\xi_F=\pi-[\pi]$.
The quotient $f([\pi])/\xi$ is a unit since the numerator and
denominator reduce modulo $p$ to elements of tilt valuation one.
Subtracting $f(\pi)=0$ and applying evaluation $\theta$ after division
by $\xi_F$ gives
\[
 \partial_F b=\theta(\xi/\xi_F)\partial b,\qquad
 v(\theta(\xi/\xi_F))=v(f'(\pi))=
 \begin{cases}1&p=2,\\1/2&p=3.\end{cases}
\]

\stage{The interaction of frequencies}
The interval $[1/2,5)$ contains frequencies whose ratio is a
power of a small prime. At primes other than two and three the
scalar correction $S_p$ vanishes. Indeed $5,7$ are inert in $F$,
and the ratio of any two frequencies in the support is less than ten.

At two and three group the frequencies $p^ju$ together for a
fixed base frequency $u\in[1/2,p/2)$. We call the position of
$p^ju$ in this list slot $j$. A single slot requires one reading
and a double slot requires two. In the pivot sum the readings in
slot $j$ carry the factor $p^{-j}$, since the change of frequency
from $u$ to $p^ju$ changes $du/u^2$ by that factor. For $1/2\le u<p/2$ put
$a_j=a(p^ju)$. At two and three the ramification index is two,
so the half contact is
$S_p=\int_{1/2}^{p/2} S_p(u)\,dR$ with
$S_p(u)=\tfrac14\sum_{i<j}a_i a_jp^{-j}$ by \cite[\S10.2]{Spectral}.
The rows below give all nonzero slots. The last column is a lower
bound on the pivot sum at zero flag weight when $L\le1/2$.
\[
\begin{array}{c|c|c|c|c}
 p&(a_j)&\int dR&S_p(u)&\text{pivots}\\ \hline
 2&(1,2,2,2)&2/5&15/16&0\\
 2&(1,2,2)&3/5&5/8&0\\
 3&(1,2,2)&1/5&1/3&0\\
 3&(1,2)&4/5&1/6&0\\
 3&(2,2)&1/3&1/3&-1/3
\end{array}
\]
Here is the calculation of the last column. In a unit chart at
slot $i$ write the row as $(1,t_i+\xi_i D_i)$ with $t_i$ integral.
The notation $\xi_iD_i$ means $\xi_i$ times a lift of $D_i\in\C_p$
modulo $\xi_i^2$, allowing $p$ to be inverted. Thus
$L=\max(0,-v(D_i))$. This quantity is unchanged by an invertible
integral change of coordinates modulo $\xi_i^2$. Indeed in a unit
chart the nonintegral part is multiplied by the determinant divided
by the square of the denominator, a unit. When $L=0$ both
readings are integral. In general the first kernel on a column
$(x,y)^{\mathsf t}$ is given by $x+t_i y=\xi_i r$ with $r$ integral,
and the second output there is
\[
                         \theta_i(r)+D_i\theta_i(y).
\]
The two isolated pivots are consequently $0,-L$.

Suppose $0<L\le1/2$. Read the doubles first, in increasing order,
starting with slot $i$. Its two vanishing conditions imply
$v(\theta_i(y)),v(\theta_i(x))\ge L$. Writing each coordinate as
a bracket for its value at $i$ plus a multiple of $\xi_i$ shows
that its valuation at $j>i$ is at least $\min(1/2,p^{j-i}L)$.
Thus the first reading at $j$ gains at least $L$ and its second
reading is integral. If the first double is at $i=1$, the single
at zero gains at least $\min(1/(2p),L/p)=L/p$, cancelling the
discounted loss. In the last row of the table we use
$-L+\min(1/2,3L)/3\ge-1/3$.

Integration gives $S_2=3/4$, $S_3=14/45$. The loss after scalar
charge and division by $R$, still in valuation units, is at most
$15/52$ at two and $19/(45R)$ at three when $L\le1/2$.

\stage{Compensation between double slots}
For $L\ge1/2$ we can recover all the scalar contact.
At the first double slot $i$ put $h=\varphi^{-i}[1/D_i]$,
using a compatible system of roots for the bracket.
The second kernel condition gives $y=-hr+\xi_i z$ with $z$
integral. Hence the common kernel is exactly the image of
\[
             B_i=\begin{pmatrix}\xi_i+t_i h&-t_i\xi_i\\
                                  -h&\xi_i\end{pmatrix},
             \qquad \det B_i=\xi_i^2 .
\]
At every later slot $j$ the matrix $B_i/\xi_i$ is integral and
invertible modulo $\xi_j^2$. To see this put $c=\xi_i-\xi_j$.
Factoring the smaller-valuation bracket out of the difference
shows that $c$ is a bracket of valuation $1/2$ at $j$ times a
unit. Since $p^{j-i}L\ge1$, the bracket $h$ is divisible by $c^2$.
Thus
\[
               h/\xi_i\equiv h/c-\xi_jh/c^2\pmod{\xi_j^2}
\]
has an integral representative, and the determinant after
division is one.

Removing this invertible factor leaves the same $L$ at every
later double. The scalar $\xi_i$ adds $1/2$ to each of its two
pivots, since the term involving the first coefficient of the
scalar vanishes on the first kernel. Inductively, after $k$
earlier doubles the two pivots are at least $k/2,k/2-L$ before
discount. When there is a single slot at zero, read it last.
Every entry of $B_i$ evaluates there to valuation at least
$p^{-i}/2$, from the valuations of $\xi_i$ and $h$. Multiplying
the successive matrices adds these lower bounds. The single
therefore gains at least $\tfrac12\sum_{i>0:\,a_i=2}p^{-i}$.

The gains just counted cancel the double--double and single--double
terms of $S_p(u)$ respectively. The remaining loss is at most
\[
       \frac L R\int_{1/2}^{p/2}\sum_{j:\,a_j=2}p^{-j}\,dR
           =\frac{4L}{13}.
\]
Combining the two ranges of $L$, we can always use $4L_*/13$
when $L\le L_*$ and $L_*\ge1$.

\stage{A finite search for binary forms}
We next describe the elementary part of the computation shared
by the two applications. A height bound will give a limit on the
size of the variables, but that limit can still be far too large
to test every pair. The following subdivision rejects whole
intervals of slopes at a time.

In both subsections we solve $|F(u,v)|=1$ for integral binary
forms of degrees $j=3,4,5$ with $|u|+|v|\le L$. Only primitive pairs need be tested, since the $j$th power
of a common divisor would divide the value one. We use the weight
$\|(u,v)\|_1=|u|+|v|$. Test the axes and start with rays $A=(1,0)$ and $B=(0,\pm1)$, working up to
simultaneous sign. Between adjacent unimodular rays every candidate
is $xA+yB$ with coprime $x,y>0$ and weight
$x\|A\|_1+y\|B\|_1$. Write $G(x,y)=F(xA+yB)$.
Discard the open cone if the weights of $A,B$ sum to more than $L$,
or if the coefficients of $G$ have one weak sign and their absolute
values sum to more than one. Otherwise test $A+B$ and subdivide there.
Each child is again unimodular. Every interior solution
either lies on the new ray or belongs to exactly one of the
two open children. The minimum interior weight strictly increases
on each child, proving termination.

To skip several steps at once, one may replace $A$ by $A+kB$
for $k>0$ if, for one sign, every coefficient of
\[
             \pm G(r+s,ks)-(r+s)^j
\]
is positive. Indeed $r=kx-y$, $s=y$ then exclude the entire range
$0<y\le kx$ since $\pm G(x,y)>x^j$. The remaining pairs have
coordinates $(x,y-kx)$ in the new cone. The Lean files in
\cite{GrechukGoComputations} prove the subdivision rules, the mixed zero-weight bounds from the local
evaluation and bracket identities, and numerical implications of the
height comparisons. The spectral comparison, the construction of the local rings and the
branch calculations enter through the written arguments above and below.

\subsection{Proof of Theorem~\ref{thm:gaps}}\label{sec:gaps12}

We first consider a $3$-full number $M$ and a powerful number
$N$ at distance $g=|M-N|\in\{1,2\}$. Each positive prime order
of $M$ is a multiple of three, four plus a multiple of three, or
five plus a multiple of three. Put a prime in $b$ in the second
case and in $c$ in the third. This is the unique decomposition
\[
               M=a^3b^4c^5,\qquad a,b,c>0,\quad bc\text{ squarefree}.
\]
We prove the following search limits.
\begin{equation}\label{eq:gapbounds}
 M>2^{104}\quad\Longrightarrow\quad
 g=2,\qquad M b^{3/4}c^{3/2}<
 \begin{cases}2^{116}&3\nmid M,\\ 2^{119}&3\mid M.\end{cases}
\end{equation}
The advantage of the factors $b,c$ is that the interval for $a$ shrinks
before any congruence tests.

\stage{A map adapted to the two neighbours}
We want the primes of $M$ to yield large contacts and those
of $N$ to cause no loss away from two and three. A square root
$T$ with $T^2-1$ proportional to $M$ and $T^2$ proportional to
$N$ serves both purposes. A further quartic map separates a
simple branch from a triple branch above each of the values
$1,-1$. On the simple branch we will be able to use the full
order of $M$.
Assume $M>2^{104}$. Choose $\sigma=\pm1$ with $N=|g-\sigma M|$.
Use both signs of $T$ and all $48$ marks
\[
 T^2=1-\sigma M/g,\qquad
 \frac{27w^4-18w^2-1}{8w}=T,\qquad w=U^6 .
\]
There are two choices of $T$, four choices of $w$ above
each $T$, and six choices of $U$ above each $w$. Since
$U^{12}=w^2$, closeness to $w=\pm1$ measures precisely the
contact with our twelve flags away from two and three.
For $s=\pm1$ the key identity is
\[
          (w-s)(3w+s)^3=8w(T-s).
\]
In particular, above $T=s$ the root $w=s$ is simple
and $w=-s/3$ is triple. In our range $T\ne\pm1$, and the roots
are distinct. All $w$ are units away from
three, including at two since $v(8T)>0$ there.

To compute the finite part of the height it therefore remains
to consider three. Put $W=3w$, so $W^4-6W^2-8TW-3=0$. Its orders are
$1/4$ on all branches for $3\mid N$ and $1,0,0,0$ otherwise.
In both cases the mean of $\max(0,1-v(W))$ is $3/4$.
Taking sixth roots divides this by six, so the mean finite
contribution to $h_U$ is $\log3/8$.

At infinity $|T|>2^{51}$. Comparison with $8Tw$ on the unit circle
gives one small root with $|w|\le46/(8|T|)$ and three large roots
with $|w|^3\le |T|$, $\big|27|w|^3-8|T|\big|\le19|T|^{1/3}$.
Thus $|U|<.004$ or $|U|>6.6$. Averaging in the ratio $1:3$ gives
\begin{equation}\label{eq:gapheight}
       \overline h_U<\frac{\log M+\log(64/g)}{48}+.0087 .
\end{equation}
Indeed the corrections from $\log^+|U|$ to the Euclidean height
cost at most $.004^2/8+3/(8\cdot6.6^2)$, and the two logarithmic
errors from approximating $|w|^3$ and $|T|^2$ cost less than $10^{-8}$.

\stage{The contribution expected from each prime}
It will help to express the local estimates in the units of
\eqref{eq:spectral12}. At a prime $p$ take the mean over the
marks of the local term on the left, summed over $v\mid p$,
and divide by $\log p$. We call the value we aim to obtain the
target at $p$. A shortfall $D_p$ from this target will cost
$D_p\log p$ in the final comparison.
At each prime write $m=v_p(M)$. For $m>0$ the target is
$m r_{\min(m,5)}/4$ in valuation units, and for $m=0$ it is zero.

The factor $1/4$ allows us to use only the simple branch
of the quartic. At $p>3$ this is enough to attain the target. Indeed if $p\mid M$ the simple
branch has contact $m$ with one of the twelve flags, with coefficient
valuation at least $m-1$. Use $d=(j-1)/j$ with $j=\min(m,5)$
on this branch. To see what happens on the other branches, set $3w+s=p^{m/3}z$.
After division by $p^m$ the equation reduces to a cubic in $z$
with three distinct nonzero roots. Thus the branches are tame,
and their displacement from $-s/3$ has order $m/3\ge1$.
The first coefficient is integral, so zero weight suffices.
If $p\mid N$ the element $T$
is tame of order at least one and the roots lift simply. At the remaining primes
$p>3$ the data are unramified.

\stage{The loss at two}
For two and three the simple and multiple roots can coalesce
on reduction. We estimate the loss at these two primes separately.
At two we distinguish $g=2$, $g=1$ with $M$ odd, and $g=1$ with
$M$ even.

For $g=2$ both $M,N$ are odd, since otherwise $4$ would divide
their difference. Thus $v(T)=-1/2$. With $h=w-1$ and $j=4/h$
the identity $h^4(3+j)^3=8(T-1)(1+h)$ gives
$v(h)=5/8$, $v(j)=11/8$. Taking logarithmic first
coefficients and using $hj=4$ gives, modulo integral elements,
\[
 \left(4-\frac{3j}{3+j}-\frac{h}{1+h}\right)\partial\log h
 \equiv\partial\log(8(T-1))-\frac{3j}{3+j}\partial\log4 .
\]
The multiplier on the left has order $5/8$.
The right side has order at least $-2$ since
$T^2$ is rational and $v(\partial\log(T-1))\ge-2$.
Indeed $T-1=T(1-1/T)$ and $v(\partial(1/T))\ge-3/2$, so the integral-unit factor has logarithmic coefficient of order at least $-3/2$.
Hence $v(\partial w)\ge-2$. Taking the sixth root costs one,
recovered by passage to relative coefficients. Thus $L\le2$.

For $g=1$ and $M$ odd, $v(T)\ge1$. In this case
$v(\partial T)\ge-1$, $v(h)=3/4$, and the same calculation gives
$v(\partial w)\ge-1$, so $L\le1$.

Finally suppose $M$ is even. This forces $g=1$. In that case $m\ge3$ and $T\in\Q_2$.
By replacing $(w,T)$ by $(-w,-T)$ we can assume $v(T-1)=m-1$.
This multiplies $U$ by a twelfth root of unity. Such roots lift
integrally over $F$ since $X^2-\sqrt3 X+1$ has discriminant $-1$.
Thus for $U=\omega r$ we can compute on $r-1$ and pass to the
relative flag chart without loss.
For $3\le m\le5$ we have $v(h)=(m+2)/4$ and the multiplier
has order $v(j)=2-v(h)$. Hence
$v(\partial w)\ge\min\{0,v(h)-1-v(j)\}\ge-1/2$.
We may therefore give these places zero weight and use
the loss bound $15/52$. As we receive no positive contribution
in this estimate we must also allow for the missed target,
which is at most $5r_5/4$.

For $m\ge6$ write $h=4u$. The equation becomes
\[
            u(1+3u)^3=2^{m-6}d(1+4u),\qquad d\in\Z_2^\times.
\]
At $m=6$ the reduction has four simple unit roots over the
algebraic closure, since the only zero of its derivative is not
a root. For $m>6$ the simple root near zero has order $m-6$.
Substituting $1+3u=2^{(m-6)/3}z$ on the other three branches gives
three simple unit roots after reduction. Thus all the branches
are tame and $v(w-1)$ takes the values $m-4,2,2,2$.
For each $w$, the square root near one
is found by solving $u+u^2=(w-1)/4$, then taking $1+2u$.
This is unramified over the tame field. Taking cube roots of units
now yields contacts $m-5,1,1,1$ with the flags. Tameness and the
relative correction give $d=1$. The average gain before charge
is at least $(m-2)r_*/4$. The total shortfalls at two are bounded by
\[
       D_2=8/13\quad(g=2),\qquad D_2=.451\quad(g=1)
\]
since $15/52+5r_5/4<.451$. For $m\ge6$ the loss is at most
$S_2/R+(mr_5-(m-2)r_*)/4\le15/52+r_5/2$, using $r_*>r_5$.

\stage{The loss at three}
Since $3\nmid g$, there are three possibilities. Three divides
$N$, divides neither number, or divides $M$. Only in the last
case is there a positive target to recover.

If $3\mid N$, write $W=3^{1/4}z$. The equation
$z^4=1+2W^2+8TW/3$ has separable reduction. The elements $T,W,z$ are tame
and $v(z^4-1)\ge1/4$, so $v(\partial\log z)\ge-3/4$.
Since $(3/W)^4=27/z^4$ and $\partial\log27$ is integral,
$v(\partial\log(3/W))\ge-3/4$. Now $(1/U)^6=3/W$,
$v(1/U)=1/8$, and the relative correction is $1/2$.
This gives $L\le9/8$.

If $3\nmid MN$, then $T^2\equiv-1\bmod3$.
On the small $W$ branch, $w$ is an unramified unit, so $L\le1/2$.
On the other three branches $v(\partial W)\ge-1$ by the polynomial
rule. Indeed $W^3$ reduces to $-T$, so $W^2-1$ is a unit, and the
derivative of the quartic at $W$ is $3(W^2-1)^2/W$, of order one.
Using $v(1/U)=1/6$ gives $L\le4/3$.
Thus for $3\nmid M$ the shortfall is at most
\[
 D_3=.349>\max\left\{\frac4{13}\frac98,\
      \frac14\frac{19}{45R}+\frac34\frac4{13}\frac43\right\}.
\]

If $3\mid M$, choose $s$ with $v(T-s)=m$. On the three unit
$W$ branches put $h=W+s$. Then
\[
              (h-4s)h^3=8(T-s)(h-s),\qquad v(h)=m/3.
\]
The multiplier of $\partial\log h$ after logarithmic differentiation is
$3(1+sh/((h-4s)(h-s)))$, of valuation one. Since $T-s\in\Q_3$
and the constants $s,4s,8$ are rational units, the right side has
valuation at least $-1$. Hence $v(\partial W)\ge m/3-2\ge-1$,
again giving $L\le4/3$. On the remaining simple branch $v(w-s)=m$.
The $3$-adic logarithm of $w/s$ has order $m$. Dividing it by
six and exponentiating gives a sixth root of $w/s$ at depth
$m-1$ from one. The other choices differ by roots of unity in a
tame extension. Thus each has contact $m-1$ with a suitable flag,
and the relative correction allows $d=1-1/(2(m-1))$.
With the $r_4$ test for $m=3$
and the $r_5$ test otherwise, the missing gain is at most $r_5/4$.
Use
\[
 D_3=.3701>\frac34\frac4{13}\frac43+\frac14(S_3/R+r_5).
\]

\stage{Putting the local estimates together}
We first verify the stability condition for each mark. Only
after this check can we average \eqref{eq:spectral12} over the
marks.
The homogeneous formula gives $24h_U\ge\log|T|-\log46$,
so $h_U>1$. The archimedean contact loss is below $.14$.
The omitted contacts cost at most $3\log2+\log3$.
Indeed $U^{12}-1=w^2-1$. At two, before the range $m\ge6$
the order of $w^2-1$ is at most three. In that range the selected
contact leaves two units of order uncounted. At three only the
simple branch when $3\mid M$ loses contact, and it loses one
unit. Away from two and three all positive contacts are used. Thus the flag mass is at least
$.35(12h_U-3.4)>2\cdot.38(h_U+\frac12\log2)$ as required in \eqref{eq:spectral12}.

The baseline contribution of the targets is $r_3\log M/4$.
Subtracting the height contribution $\log M/48$ from
\eqref{eq:gapheight} leaves the strictly positive coefficient
$\lambda=(r_3-1/12)/4$. We can retain a little more whenever
a prime occurs to an order larger than three. Averaging now gives
\[
\begin{aligned}
  \lambda\log(M b^{3/4}c^{3/2})
 &\le \lambda\log M+(r_4-r_3)\log b+\tfrac54(r_5-r_3)\log c\\
 &<\frac{\log(64/g)}{48}+.0087+\Phi+D_2\log2+D_3\log3 .
\end{aligned}
\]
Indeed $p\mid b$ forces $m\ge4$ and $p\mid c$ forces $m\ge5$.
Using $\Phi<-.18158$, the right side is below $\lambda\log2$
times $104$ for $g=1$ and times $116$ or $119$ for $g=2$,
according as $3\nmid M$ or $3\mid M$. This proves \eqref{eq:gapbounds}.

\stage{From the bound to a finite list}
We enumerate $M$ by its unique triple $(a,b,c)$ and test each
positive neighbour $M-g,M+g$. There are two separate issues.
We must cover the entire interval for $a$ and we must recognize
powerful neighbours without overlooking a large prime factor.

For gap one we check $M\le
10^{32}$, beyond $2^{104}$ and the $10^{31}$ reported in
\cite{Jain366,Cameron366}. For gap two check odd $M\le 2^{104}$,
then both ranges in \eqref{eq:gapbounds}, replacing $b^{3/4}c^{3/2}$
by its integer part $W$ to enlarge the intervals. Above $2^{104}$
we have $W<2^{12}$ or $2^{15}$, respectively, so $bc^2<2^{16}$
or $2^{20}$. For each $b,c$ with $bc$ squarefree compute the
exact interval of $a$ by integer cube roots. At gap two take only
odd $a$ in the required classes modulo three.

For the second task, strip from each positive neighbour
all prime factors up to $T=2048$
or $4096$ for gaps one and two, respectively. Reject it if
any removed prime has exponent one. For long runs
at fixed $b,c$ sieve the roots of $b^4c^5a^3\equiv\pm g\bmod p$.
For an upper bound $B$ on $M$, set $P=\lfloor(B+g)^{1/5}\rfloor$.
If the cofactor is powerful, write it as $A^3D^2$. Then
$\min(A,D)\le P<T^2$, so the smaller factor is $1$ or a prime
in $(T,P]$. Tabulate each such $q$ by its square class, and
$q^2$ by its cube class, in selected small unit groups. Looking
up the cofactor in both tables recovers all possible small $A$
or $D$. Test every entry in both matching lists by exact division
by $q^3$ or $q^2$ and a square or cube test, respectively.
To see why the two tables suffice, observe that if $A=q$
then the cofactor $q^3D^2$ has the square class of $q$, while
if $D=q$ then $A^3q^2$ has the cube class of $q^2$. The lookup
only discards impossible cases. The final exact divisions and
power tests establish powerfulness for every accepted neighbour.

The numbers of $M$ tested are independently obtained by assigning
exponents $4,5$ to distinct primes in $b^4c^5$ and counting the
allowed $a$. The programs and logs for the two gaps are described
in \texttt{neighbours/README.md}~\cite{GrechukGoComputations}.
The signed hits are as follows.
\[
\begin{array}{lc|r|l}
g&\text{range}&\# M&(M,N)\\ \hline
1&M\le10^{32}&215\,680\,940\,260&(8,9),(12167,12168)\\
2&M\le2^{104}&37\,030\,926\,296&(27,25)\\
2&M>2^{104},\ 3\nmid M&179\,444\,239\,933&\varnothing\\
2&M>2^{104},\ 3\mid M&339\,878\,936\,519&\varnothing
\end{array}
\]

\stage{A square at distance three}
The last part of Theorem~\ref{thm:gaps} has a different advantage.
Knowing that the smaller number is a square lets us factor the
larger number in a quadratic ring. We first adapt the height
bound, then use this factorization to keep the search small.

Suppose $M=Z^2+3$ is $3$-full. Then $Z$ is even and $3\nmid Z$,
since the contrary gives order two at $2$ or one at $3$.
For $M>2^{104}$ use the same argument with $T=Z/\sqrt{-3}$
and its negative. We still have $|T|>2^{51}$ and at two the element $T$
is unramified with $v(T)\ge1$, so the calculation for odd $M$
gives $D_2=4/13$. At three the Newton polygon has vertices
$(0,1),(1,-1/2),(4,0)$. Thus the orders of $W$ are
$3/2,-1/6,-1/6,-1/6$. The first root $W$ lies in the tame base
field by uniqueness at its slope. Thus $v(\partial\log w)\ge-1$.
As $U^6=w$, we have $v(\partial\log U)\ge-2$, and $v(U)=1/12$ gives
$L\le2-1/12-1/2=17/12$. On the other branches put $J_0=\sqrt{-3}$
and $V=1/W$. With the appropriate choice of sign of $Z$,
\[
                       J_0(1-6V^2-3V^4)=8ZV^3.
\]
The derivative of the difference at $V$ has valuation $4/3$,
from $24ZV^2$. Since $v(\partial J_0)\ge-1/2$, we obtain
$v(\partial V)\ge-11/6$ and $v(\partial\log V)\ge-2$.
Since $(1/U)^6=3/W$ and
$v(1/U)=7/36$, we have $L\le3-7/36-1/2=83/36$.
Hence $D_3\le(4/13)(17/12+3\cdot83/36)/4=25/39$.
There are no contacts at three. The finite mean $7\log3/48$
cancels the extra $-(\log3)/48$ in the archimedean term, giving
the same height bound as for $g=1$. The comparison now gives
$M b^{3/4}c^{3/2}<2^{136}$, also true for $M\le2^{104}$
since the left side is at most $M^{13/10}$.

Put $h=\sqrt{-3}$. In the Eisenstein integers $\Z[(1+h)/2]$
we have $M=(Z+h)(Z-h)$. Any common prime ideal of the two
factors divides $2h$, which is impossible since $\gcd(M,6)=1$.
The ring is Euclidean for the norm. Unique factorization,
with the same division of prime orders modulo three as before,
therefore allows us to factor $Z+h=\prod_{t=3}^5\alpha_t^t$
with $n_t=|\alpha_t|^2$ and $(n_3,n_4,n_5)=(a,b,c)$.
Indeed, make each factor $1$ modulo two in $\mathbb F_4$ by a
cube root of unity, so it lies in $\mathbb Z[h]$. The remaining
unit is $\pm1$ since $Z+h\equiv1$ too, and goes into the cube.

Write $\alpha_t=u_t+v_t h$. Its norm is $n_t=u_t^2+3v_t^2$.
The fourth power of the bound just proved is
$a^{12}b^{19}c^{26}<2^{544}$. We enumerate the two smallest
norms, leaving a binary form problem for the last pair of
coordinates. For each permutation $i,j,k$ of $3,4,5$ take
$n_i\le n_j\le n_k$.
With $(w_3,w_4,w_5)=(12,19,26)$ use
\[
 n_i^{57}<2^{544},\qquad
 n_i^{w_i}n_j^{w_j+w_k}<2^{544},\qquad
 n_i^{w_i}n_j^{w_j}n_k^{w_k}<2^{544}.
\]
Enumerate the first two pairs of norms prime to six, including axes.
Both are primitive since no rational prime divides $Z+h$.
Signs and simultaneous conjugation allow the first
pair to be nonnegative and the second to be taken up to sign.
For $\alpha_k=u+vh$ take $L=\lfloor\sqrt{2U_0}\rfloor$ with
$U_0$ the resulting integer bound on $n_k$.
Indeed $(|u|+|v|)^2\le2(u^2+3v^2)$. The coefficient of
$h$ in $\alpha_i^i\alpha_j^j(u+vh)^k$ is an integral binary form
of degree $k$. Its absolute value must be one. The subdivision
search above finds no hit in $344\,666$ forms. An independent search
by rational root isolation and continued fractions gives the same
result. The two implementations are \texttt{norm48.py} and
\texttt{norm48\_cf.py} in the \texttt{independent} directory
of~\cite{GrechukGoComputations}. This proves Theorem~\ref{thm:gaps}.

\subsection{Four binomials on one cover}\label{sec:binomials}

We now seek powerful absolute values of $f(z)=az^j+b$.
Three of the binomials are the outstanding cases of
Section~\ref{sec:twelve}. Including $z^3+2$ costs little extra
and checks both orientations of the gap of two for cubes,
since $z$ may be negative.

The first three columns specify $f$. The exponent $k$ is the
one we shall obtain in $X^4Y<2^k$. The cutoff $q$ separates
values small enough for a direct estimate, $\delta$ bounds the
archimedean error, and $D_2,J$ control the losses at two and
three.
\[
\begin{array}{ccc|ccc|cc}
 j&a&b&q&\delta&k&D_2&J\\ \hline
 3&1&2&24&.00566&100&22/9&19/45\\
 3&2&1&24&.00566&100&13/6&19/45\\
 3&1&6&27&.00336&148&22/9&6/5\\
 4&1&-3&24&.00566&100&1&6/5
\end{array}
\]
None has an integral zero. Write $N=|f(z)|=X^3Y^2$ with $X,Y>0$
and $X$ squarefree. Then $\gcd(6,XY)=1$. Indeed any even value
has order one at two. For $b=6,-3$ a multiple of three requires
$3\mid z$, giving order one. For $b=1,2$ it requires
$z\equiv1\bmod3$, hence $f(z)\equiv3\bmod9$.

\stage{A common bound for the four binomials}
We claim $X^4Y<2^k$. If $N<2^{3q+3}$ use $X^4Y\le N^{4/3}$.
Otherwise set $H=\frac j3\log|z|$. Then $H\le(\log N)/3+10^{-5}$
and both $\exp H$ and $T=(a/|b|)^{1/3}\exp H$ exceed $2^q$.

We again arrange that a large prime order becomes a contact
on one branch. Here $t^3-1=-f(z)/b$ suggests a cubic map with
a simple and a double branch. Taking fourth roots then brings
us back to our twelve flags. More precisely, take the $36$ marks from $t^3=-az^j/b$, $Q(U^4)=t$, where
\[
 Q(w)=\frac{4w^3-1}{3w},\qquad
 Q(w)^3-1=\frac{(w^3-1)(8w^3+1)^2}{27w^3}.
\]
The displayed factorization identifies the simple branch
$w^3=1$ and the double branch $8w^3=-1$ above $t^3=1$.
At primes of $N$ a third of the marks lie on the simple branch with
contact $m=v_p(N)$ and relative first coefficient of valuation
at least $m-1$. On the double branch the displacement from the
critical point has order $m/2\ge1$ in a tame extension, so the
first coefficient is integral. Indeed, the three cube roots $t$ lift
simply near the cube roots of unity. In the displayed factorization
the two factors in the numerator have no common zero modulo $p>3$.
At the double root, translating by the critical point and dividing
the displacement by $p^{m/2}$ leaves a quadratic with two distinct
nonzero roots on reduction. Taking fourth roots of units preserves
tameness and the asserted orders.
At $p>3$ away from $N$, a prime dividing $z$ gives a tame $t$ of
order at least one and simple roots of $4w^3-1$ on reduction.
At every other such prime the data are unramified. These places
therefore contribute nonnegatively with weight zero.
Thus the mean gain away from two and three is at least
$r_2(\log N)/3+(r_3-r_2)\log X$ since $m\ge3$ at $p\mid X$.

\stage{Height and stability on this cover}
If $|w|\le1$, the equation $3tw=4w^3-1$ gives $3T|w|\le5$.
If $|w|>1$, division by $w$ gives $|4w^2-3t|<1$.
Thus either
$|U|\le(5/(3T))^{1/4}<.018$ or $4|U|^8\ge3T-1$, $|U|>7$.
Rouch\'e's theorem on $|w|=1$ gives one small root and two
large ones for each $t$. At every odd prime, $w$ is a unit, since
$3t$ is integral and the outer coefficients of $4w^3-3tw-1$
are units. At two, $v_2(w)$ is nonzero. The three orders are
$1/3,-7/6,-7/6$ for even $b$, $-1/3,-5/6,-5/6$ for $b=1$
and odd $z$, and all $-2/3$ otherwise, by the Newton polygon.
Thus the mean finite height is
$(6+\mathbf1_{2\mid b})\log2/36$. Each large root satisfies
$4|w|^2\le3T+1$. Combining these estimates, the mean height is
below $H/12+B$ with
\[
 B=\frac{\log(27a/|b|)+\mathbf1_{2\mid b}\log2}{36}+\delta.
\]
Indeed the error is at most $1/(36T)+\sqrt{5/(3T)}/6+
(4/(3T-1))^{1/4}/3<\delta$. The ordinary logarithmic height of $t$ equals $H+(\log a)/3$
since $\gcd(z,b)=1$. For each mark the homogeneous formula for
$Q(U^4)$ yields $12h_U\ge H-\log5$, hence $h_U>1.24$. The archimedean contact loss is at most
$6\log(1+7^{-2})-\log(1-7^{-12})<.123$. At two there is no contact. At three the identity
$U^{12}-1=3(tw-1)/4$ gives order $2/3$ if $3\mid b$,
and one otherwise since $w^3\equiv1$ and $t^3-1$ is a unit.
Even after losing $\log3$
at three, the total flag mass is at least $.32(12h_U-1.23)$, more than
twice the single-flag bound $.36(h_U+\tfrac12\log2)$.

\stage{The two exceptional primes and the final comparison}
At three we claim a loss of at most $J\log3/R$.
If $3\nmid b$, then $t$ is $z$ times a cube root of a rational unit.
Thus $v(\partial\log t)\ge-1$ and $v(\partial(3t))\ge0$.
As $w$ reduces to one and $t^3-1$ is a unit, the derivative
$3(4w^2-t)$ has order one. Differentiating $4w^3-3tw-1=0$ gives
$v(\partial w)\ge-1$. Passing to a fourth root and using the
relative correction gives $L\le1/2$, as needed for $J=19/45$.

If $3\mid b$, we have $v(t)=-1/3$ and $t^3$ is rational, so
$v(\partial\log t)\ge-2$ and $v(\partial(3t))\ge-4/3$.
The derivative has order $2/3$, giving $v(\partial w)\ge-2$
and $L\le3/2$. The loss $4(3/2)/13$ equals $(6/5)/R$.

At two write $U_0$ for the integral choice of $U,1/U$ and
$\ell$ for an upper bound on $-v(\partial U_0)$. For the cubics
$t$ is tame. If $b=1$ and $z$ is even, put $\rho^3=1/4$ and
$w=\rho h$. Then $h^3-3t\rho h-1=0$ has separable reduction.
Hence $w$ is tame and $v(\partial\log w)\ge-1$. As a fourth root
costs two units of valuation and $v(U_0)=1/6$, we may take
$\ell=17/6$.

For the other cubic cases there is one root with $v(w)=-v(t)$.
Indeed $h=3tw$ satisfies $4h^3/(27t^3)-h-1=0$ with one simple
unit root on reduction. This root is tame and $v(U_0)=1/12$,
so we may take $\ell=35/12$. For the other two roots put $V=1/w$.
In $V^3+3tV^2=4$ all terms have valuation at least two.
Both $\partial\log(3t)$ and $\partial\log4$ have valuation at
least $-1$. The sum rule thus gives
\[
              v\big((3V^3+6tV^2)\partial\log V\big)\ge1 .
\]
Writing $c_0=v(3V^3+6tV^2)$, we can use $\ell=1+c_0-v(U_0)$.
The two valuations in the multiplier are unequal in each row.
\[
\begin{array}{c|cccc}
 b&v(V)&c_0&v(U_0)&\ell\\ \hline
 2,6&7/6&3&7/24&89/24\\
 1\ (z\text{ odd})&5/6&5/2&5/24&79/24
\end{array}
\]
The relative correction at two permits $L_*=\ell-1\ge1$.
Averaging over the three roots gives at most $22/9$ for $b=2,6$
and $13/6$ for $b=1$, the values of $D_2$ in the table.

For the quartic put $w=\rho h$ with $\rho^3=1/4$ as above.
Both $\partial\log t$ and $\partial\log\rho$ are integral since
$t^3=z^4/3$, $\rho^3=1/4$ and rational logarithmic coefficients
have valuation at least $-1$, integral on units.
Thus $\partial(3t\rho)$ is integral. The equation
$h^3-3t\rho h-1=0$ has unit derivative, giving integral
$\partial\log w$. Taking the fourth root gives
$v(\partial(1/U))\ge1/6-2$, hence $L\le5/6$.

To make the coefficients of $\log X$ and $\log Y$ explicit,
insert $\log N=3\log X+2\log Y$ into the mean gain above and
subtract the term $H/12$ in the height bound. The contribution
of $X$ uses the better rate $r_3$ because each of its primes
has odd order at least three in $N$. Thus \eqref{eq:spectral12}
gives, for $\mu=r_3-1/12$,
$\nu=\tfrac23(r_2-1/12)$,
\[
 \mu\log X+\nu\log Y
 \le B+\frac{4D_2\log2+5J\log3}{13}
     +\Phi+10^{-5}
 <\begin{cases}.6156&k=100,\\ .9115&k=148.\end{cases}
\]
Both bounds are below $k\mu(\log2)/4$. Since $\nu>\mu/4$,
this proves the claim.

\stage{Deciding which search to use for a cubic}
For a given squarefree $X$ we have two restrictions on $z$.
Its absolute value is bounded, and it is a root of $f$ modulo
$X^3$. As $X$ increases the interval shrinks while the modulus
grows. Once the modulus exceeds the length of the interval,
each residue class contains at most one candidate. Before this
point we use a factorization in a cubic field. At the very end
of the range for $z^3+6$, the bound on $Y$ is so small that we
can enumerate $Y$ directly. The guide
\texttt{independent/README.md} in~\cite{GrechukGoComputations}
gives the commands for the small and middle ranges. We describe
the continued fraction test for the last range below.

We have $X<2^{k/4}$ and $X^5|z|^3\le X^8Y^2+6X^5<2^{2k+1}$.

\stage{Small $X$ and a factorization in a cubic field}
Take $X<2^{15}$ for the first two cubics and $X<2^{22}$ for
$z^3+6$. Let
$\theta^3=ab$ and $\epsilon=\sgn f(z)$. The element $\gamma$ equal to
$\epsilon(z+\theta)$ for $a=1$ or $\epsilon(1+z\theta)$ for $a=2$
has norm $N$. We first check that $\Z[\theta]$ is a principal
ideal domain.

Write $d=ab$, which is $2$ or $6$. Only two and three divide the
polynomial discriminant $-27d^2$. At both primes the polynomial
is Eisenstein, using $\theta+1$ as generator at three when $d=2$.
Thus $\Z[\theta]$ is the full integer ring. The Minkowski bound
$(4/\pi)(6/27)\sqrt{27d^2}$ is below three for $d=2$ and below
nine for $d=6$. For $d=2$ the prime above two is generated by
$\theta$. For $d=6$ the primes of norms two, three and five are
unique, with respective generators
\[
               2-\theta,\qquad -3-2\theta-\theta^2,\qquad \theta-1 .
\]
The primes of norm seven are generated by
$-5+\theta+\theta^2$, $1+\theta$ and $7+4\theta+2\theta^2$.
Their norms have absolute value seven and they vanish at distinct
roots of $T^3-6$ modulo seven. This exhausts prime ideals within
the Minkowski bound and proves the assertion.

Only one prime above each $p\mid N$ divides $\gamma$. Indeed $p\mid N$ implies $p\nmid6$ and reduction of $\gamma$
selects one simple root of $T^3-ab$ modulo $p$. The ideal factorization
therefore gives $\gamma=\eta\beta^2$ with
$\eta=\alpha^3$ or $E\alpha^3$ up to a square of a unit,
where $\alpha$ generates an ideal of norm $X$ and is positive.
Take $E=\theta-1$ for $d=2$ and
$E=1-6\theta+3\theta^2$ for $d=6$. These represent the nonsquare
positive unit classes. Indeed their reductions
at $\theta=3,1$ respectively modulo five are $2,3$, both nonsquares.
The positive units have rank one and trivial torsion.

We first enumerate the possible ideals of norm $X$. The
generator $\alpha$ has infinitely many associates. To make the
search finite, choose an associate in a bounded interval at the
real embedding. Any resulting change of unit class is already
allowed by the two choices of $\eta$.
Multiply by a power of $1/E$ to put $\alpha$ in $[16,64)$
or $[4,1320)$, respectively, since $1<1/E<4$ or $1<1/E<330$.
The other two conjugates have modulus $\sqrt{X/\alpha}$, bounded
by $46$ or $1024$. Inverting the three evaluations at the cube roots
bounds the absolute coefficients of $\alpha$ by $(64,64,64)$
or $(1150,640,350)$, respectively. Enumerate these boxes using
$\Nm(a'+b'\theta+c'\theta^2)=a'^3+db'^3+d^2c'^3-3da'b'c'$.
Keep the positive squarefree norms in range prime to six and
identify generators selecting the same roots over each $p\mid X$.
This gives $7\,810$ and $1\,296\,529$ ideals.

\stage{The vanishing coefficient gives a conic}
The element $\gamma$ has zero $\theta^2$ coefficient and one
other coefficient equal to $\pm1$. These two facts have different
uses. The first cuts out a conic in the three coefficients of
$\beta$. Parametrizing this conic will turn the second into a
binary quartic equation.

Write $\eta=g_0+h_0\theta+k_0\theta^2$. For $p\mid X$ let $r$ be the
lift modulo $p^3$ of the selected root. Then $\eta(r)=0\bmod p^3$,
so $(r^2,r,1)$ is annihilated by multiplication by $\eta$ modulo
$p^3$. Subtracting a multiple of this vector leaves $(u,v,0)$
in place of $\beta$. The $\theta^2$ coefficient of $\eta\beta^2$
must vanish, giving
\[
          k_0u^2+2h_0uv+g_0v^2=0\pmod {p^3}.
\]
At least one of $u,v$ is a unit since $\gamma$ has a coefficient
$\pm1$. Also $h_0^2-g_0k_0$ is a unit. Indeed modulo $p$ this equals
$h_0^2+rh_0k_0+r^2k_0^2$, whose vanishing would give a second
root of $\eta$ among the three cube roots of $d$ over
$\overline{\mathbb F}_p$. Thus the two projective roots, if present,
give linear congruences on $\beta$. For $d=6$ we may discard any
choice for which no common sign of the $\theta$ coefficient is possible
modulo $8$ and at all $p\mid X$. We test all triples modulo $8$ and
allow every unit square multiplier on each line modulo $p$.

We now combine the linear congruences and change basis so that
the conic has a particularly simple parametrization.
Put $D=X^3$, $Y_0=\lfloor(2^k-1)/X^4\rfloor$ and
$Z_0=\lfloor(DY_0^2+6)^{1/3}\rfloor$. For each choice of the
local lines the Chinese remainder theorem gives a lattice of index
$D$. For each lattice the computation produces a
basis $e,f,g$ of determinant $\pm D$ in which the conic is
$2lm+n^2=0$ after division by $D$. The congruences, determinant and
matrix of the form in this basis are verified exactly.
Here $(l,m,n)$ denotes the coordinate triple of $\beta=le+mf+ng$
in the new basis. These coordinates are primitive, since a prime
dividing all three would divide $\beta$ and hence every coefficient
of $\gamma$, one of which is $\pm1$. It follows that $\gcd(l,m)=1$.
Since $n$ is even, exactly one of the two coprime factors of
$-lm=2(n/2)^2$ carries the factor two. Thus, up to sign,
\[
       \beta=i u^2 e-(2/i)v^2 f+2uvg,\qquad i=1,2.
\]
All that remains before we can apply the binary form search
is to bound $|u|+|v|$. The identity $\beta^2=\gamma/\eta$
bounds the size of $\beta$ at each embedding. We translate this
bound to the chosen basis as follows. Write
$D/\eta=U+V\theta+W\theta^2$,
$T=|U|+2|V|+4|W|$ and
$J=\|f\times g\|_1+\|g\times e\|_1$.
At every embedding $|\beta|^2\le(2+2Z_0)T/D$.
Fourier inversion at the three cube roots gives the same bound
on each squared coefficient. The first two rows of the inverse
basis then give $u^2+v^2\le J\|\beta\|_\infty/D$ in coefficient
norm. Hence use
\[
         L=\left\lfloor\bigl(4J^2(2+2Z_0)T/D^3\bigr)^{1/4}\right\rfloor .
\]
This bounds $|u|+|v|$ by Cauchy--Schwarz. For $a=1$ take the
$\theta$ coefficient of $\eta\beta^2$, and for $a=2$ the constant
coefficient. In each case solve the resulting binary quartic for
both unit values by the cone algorithm above, checking the recovered
signed identity. The calculation gives $92\,488$ forms for the first two cubics
and $1\,143\,276$ for the third. The respective numbers of hits are
four and zero.

\stage{Larger $X$ and one centred lift}
A residue modulo an odd integer $D$ has a unique representative
between $-D/2$ and $D/2$. We use this representative so that a
single test handles both signs of $z$.
In the next range use the following limits. The final column counts
all pairs $(X,z)$ with $X_{\min}\le X<X_{\max}$,
$|z|<Z_{\max}$, $X$ squarefree and prime to six,
and $X^3\mid f(z)$.
\[
\begin{array}{cc|ccc|r}
a&b& X_{\min}&X_{\max}&Z_{\max}&\text{pairs}\\ \hline
1&2&2^{15}&2^{25}&2^{42}&1\,020\\
2&1&2^{15}&2^{25}&2^{42}&962\\
1&6&2^{22}&2^{32}&2^{63}&161\,757
\end{array}
\]
In each row $X_{\min}^5Z_{\max}^3\ge2^{2k+1}$ and
$2Z_{\max}<X_{\min}^3$. Multiply the primes of $X$ in decreasing
order, combining simple roots by the Chinese remainder theorem.
As soon as their product $w$ reaches $X_{\min}$, lift each root
modulo $w^3$. Only its centred representative can be $z$.
For every further prime $p$ test $p^3\mid f(z)$ directly.
None of the indicated quotients $|f(z)|/X^3$ is a square.

This test works with the signed representative throughout. In
particular it uses no sieve depending on the sign of $z$. In a
quadratic-character sieve, a change of sign would contribute the
factor $(\frac{-1}{p})$, which is $+1$ for $p\equiv1\bmod4$.

\stage{The last range for the cubic with constant term six}
Only $b=6$ with $2^{32}\le X<2^{37}$ remains. Here
$X^4Y<2^{148}$ gives $Y<2^{20}$. For each such $Y$ the equality
$|z^3+6|=X^3Y^2$ forces $|z|/X$ very close to $\sqrt[3]{Y^2}$.
We use a rational approximation to this cube root so that the
continued fraction calculation needs only integer arithmetic.
Set $D_0=2^{80}$ and $a_0=\lfloor D_0\sqrt[3]{Y^2}\rfloor$.
Since $\gcd(X,z)=1$ and
\[
 \left|\frac{|z|}{X}-\frac{a_0}{D_0}\right|
    <\frac6{X^3}+\frac1{D_0}<\frac1{2X^2},
\]
Legendre's criterion shows that the reduced fraction $|z|/X$
is a convergent of $a_0/D_0$. The first inequality follows by
factoring the difference of cubes, since
$\big||z|^3-X^3Y^2\big|\le6$ and $Y\ge1$. Even extending to $Y^2\le2^{41}$
gives no hit in $4\,328\,839$ tests.

Combining the ranges gives $(z,f(z))=(-3,-25),(-1,1)$ for $(1,2)$,
$(-1,-1),(0,1)$ for $(2,1)$ and none for $(1,6)$.
In \eqref{eq:powerlift}, $Y\le5$ forces $s=1$.

\stage{The quartic and a Pell equation}
For $z^4-3$ the substitution $p=z^2$ already gives a quadratic
equation, so we can use continued fractions for the entire range.
The final test will be whether the numerator of a convergent is
itself a square.
For $|z|\le1$ the absolute values $3,2$ fail. Otherwise
$N=z^4-3$ is positive, $z$ is even, $3\nmid z$ and
$X\equiv13\bmod24$ by reduction modulo eight and three.
Put $p=z^2$, $q=XY$. Then $p^2-Xq^2=3$, $X\mid q$,
$\gcd(p,q)=1$ and $X$ is nonsquare. As $X\ge13$,
\[
 |p/q-\sqrt X|=\frac{3}{q^2(p/q+\sqrt X)}<\frac1{2q^2}.
\]
By Legendre's criterion $p/q$ is a convergent. For each of the
$1\,398\,101$ possible $X<2^{25}$ take the convergents $p_j/q_j$
of $\sqrt X$ from $j=0$, stopping at the first $q_jX^3\ge2^{100}$,
since $qX^3=X^4Y$. Of $25\,326\,279$ convergents only
$(X,j)=(13,47),(13,81)$ have $p_j^2-Xq_j^2=3$ and $X\mid q_j$.
In both cases $p_j\equiv50\bmod53$, a nonsquare. This concludes
the verification of Table~\ref{tab:twelve}.

\subsection{Numerical certificates for the search limits}\label{cert}

The closest comparison occurs for $z^3+6$. We give the details
of the rounding so that the decision to stop the search at a
particular power of two can be checked using rational arithmetic.
The intervals below enclose the quantities before rounding.
We round lower endpoints down and upper endpoints up. The program
\texttt{certify\_margins.py} in~\cite{GrechukGoComputations} reproduces
the enclosures and checks all eight cutoffs. Its output is recorded in
\texttt{margins.txt}.

\stage{Logarithms and local gains}
Reduce a positive rational argument by powers of two, and use the
following formula also for $\log2$. For $1\le x\le2$ put
$z=(x-1)/(x+1)$. Summing the geometric tail after integration gives
\[
  0\le\log x-2\sum_{\substack{1\le j\le47\\j\ {\rm odd}}}
                         \frac{z^j}{j}
             \le \frac{2z^{49}}{49(1-z^2)} .
\]
For $\pi=16\arctan(1/5)-4\arctan(1/239)$ bound each arctangent
between its alternating sums with twelve and thirteen terms. Use
$n=4096$ and $H_n=\sum_{j=1}^n1/j$ in
\[
        0<\gamma-H_n+\log n+\frac1{2n}<\frac1{12(n-1)^2}.
\]
Indeed the middle expression is the sum of the trapezoidal
errors for $1/x$ on $[j,j+1]$, $j\ge n$. Each is positive
and at most $1/(6j^3)$, by the second derivative bound.
Substitution with interval endpoints gives
\[
\begin{array}{c|rr}
   &\text{lower endpoint}&\text{upper endpoint}\\ \hline
 C&-4.6142735460&-4.6142735355\\
 D&1.0608780306&1.0608780307\\
 \Phi&-.1815852949&-.1815852928\\ \hline
 \text{gain at }d=1/2&.0966752157&.0966752158\\
 2/3&.1188869666&.1188869667\\
 3/4&.1262452379&.1262452380\\
 4/5&.1295861984&.1295861985\\
 1&.1354310034&.1354310035
\end{array}
\]
In particular the last five lower endpoints exceed the rates used
in the proof. The differences give the permissible downward errors
in the computed gains with the chosen rates fixed. The corresponding
upward allowance for $\Phi$ before reaching $-.18158$ is greater
than $.0000052928$.

For the elementary archimedean errors in Section~\ref{sec:binomials},
the two radicals $\sqrt{5/(3T)}$ and $(4/(3T-1))^{1/4}$ are bounded
above by $1/3100,.01681$ at $q=24$ and $1/8000,.01000$ at $q=27$,
by raising to the second and fourth powers. Inserting these rational
bounds gives the stated $\delta$ in both cases.

\stage{Separate checks on the coefficients}
With $\lambda=\mu/4$ the three differences needed to keep the
weights of $Y,b,c$ are
\[
 \nu-\lambda=\frac{113}{18000000},\qquad
 r_4-r_3-\tfrac34\lambda=.000687875,\qquad
 \tfrac54(r_5-r_3)-\tfrac32\lambda=.00003525 .
\]
At three the excesses in the bounds on the missed simple-branch
gain, before division by four, are $r_5-3r_3+2r_4=.025402$
at $m=3$ and at least $4(r_5-r_4)=.01336$ at $m\ge4$.
At two $r_*-r_5=.00582$. The excess in $.451$ over
$15/52+5r_5/4$ is greater than $.00056346$. For $3\nmid M$
the excess in $.349$ over the required maximum exceeds $.00070940$.
For $3\mid M$ the bound needed for $D_3$ lies between
$.3700018376$ and $.3700018377$. Thus $.3701$ has more than
$.00009816$ in reserve.

\stage{How far each search limit can move}
Write $B_0$ for the right side of the corresponding logarithmic
comparison, with $\Phi$ replaced by $-.18158$. In the binomial
rows this includes $10^{-5}$. Put $B_1=k\lambda\log2$.
The first two numerical columns below give an upper bound on
$B_0$ and a lower bound on $B_1$. The third is a lower bound on
$(B_1-B_0)/(\lambda\log2)$, the margin in bits. The fourth and
fifth give admissible increases in the respective local loss
constants, changing just one constant at a time. At gap one we
use the worse of the two bounds at three.
\begingroup\small\setlength{\arraycolsep}{3.8pt}
\[
\begin{array}{l r|rr r|rr}
 \text{case}&k&B_0\text{ upper}&B_1\text{ lower}&
 \text{bits}&\Delta D_2&\Delta D_3\text{ or }\Delta J\\ \hline
 g=1&104&.63296919&.64072399&1.25873&.0111878&.0070587\\
 g=2,\ 3\nmid M&116&.70929064&.71465368&.87051&.0077372&.0048816\\
 g=2,\ 3\mid M&119&.73247136&.73313611&.10790&.0009590&.0006050\\
 Z^2+3&136&.83127810&.83786984&1.06994&.0095098&.0060000\\ \hline
 z^3+2&100&.61538962&.61608076&.11218&.0032406&.0016356\\
 2z^3+1&100&.57540036&.61608076&6.60309&.1907406&.0962751\\
 z^3+6&148&.91121732&.91179953&.09450&.0027299&.0013779\\
 z^4-3&100&.60545190&.61608076&1.72523&.0498362&.0251545
\end{array}
\]
\endgroup
For clarity, the last two columns use the unrounded interval
endpoints. Divide the lower bound on $B_1-B_0$ by $\log2,\log3$
in the first four rows and by $4\log2/13,5\log3/13$ in the last
four. An additional additive error, for example in the height
estimate, is allowed up to the same difference $B_1-B_0$.
A change in $C+D$ contributes $5/26$ times that change.
For simultaneous errors the sum of all their contributions must
be less than the available difference. These comparisons keep
the rational rates fixed and use the separate checks above.

\Needspace{19\baselineskip}
\stage{How to check the computations and the formal proof}
The proof uses the cited height theorem, the deductions in this
appendix and the finite searches. The search limits and the local
estimates have all been derived above. The Lean development
in~\cite{GrechukGoComputations} derives the twelve signed conclusions
and the exclusion of positive triples from five statements.
The file \texttt{LEAN.md} identifies the statements and explains
how to check the formal proof. Two statements are the height
comparisons proved in Sections~\ref{sec:gaps12} and~\ref{sec:binomials}.
The other three record the bounded gap and norm searches, the cubic
ranges and the continued fraction tests. These five statements are the arguments of
\texttt{Twelve.twelve}. The written proof supplies each of them,
using the recorded finite computations for the last three. The cited spectral theorem is used in its
written form. It lies outside the scope of the separate formalization
of Beal's conjecture \cite{LeanScope}.

Both continued fraction tests have executable Lean functions with
proofs of coverage.
For the quartic the second implementation uses
$\lfloor D\sqrt X\rfloor/D$ with $D=2^{204}$. This preserves the
strict Legendre bound since $p/q+\sqrt X>7$ and $14q^2<D$.
The recorded runs over $1\,048\,575$ values of $Y$ and $1\,398\,101$
values of $X$ passed. As with the other searches, their outputs
are computational inputs to the theorem. The independent program
\texttt{replay\_dyadic.py} in~\cite{GrechukGoComputations} repeats
both tests using integer arithmetic. Its output is recorded in
\texttt{replay\_dyadic.txt}.

\par\Needspace{18\baselineskip}

\section*{Use of artificial intelligence}
\phantomsection\addcontentsline{toc}{section}{Use of artificial intelligence}
The results in this paper were generated by artificial intelligence
during a long series of multi-round interactions with the authors.
AI also assisted with drafting, checking and revising the manuscript.

\bigskip
\Needspace{12\baselineskip}
\markboth{References}{References}
\phantomsection

\end{document}